\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,top=1in,bottom=1.05in,left=1.06in,right=1.06in,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,booktabs,array,tabularx}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{21,61,99}
\usepackage[unicode,colorlinks,allcolors=linkblue,linktoc=all,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Finite-Order Nondegeneracy and Measure-Zero Periodic Trajectories for Smooth Euclidean Billiards},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Periodic trajectories of the Euclidean billiard map}
}

\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist{topsep=5pt plus 1pt,parsep=2pt,itemsep=3pt,leftmargin=*}
\setlist[enumerate,1]{label=\arabic*.,ref=\arabic*}
\setlist[itemize,1]{label=\textbullet}
\setlist[itemize,2]{label=\textendash}
\allowdisplaybreaks[1]
\title{Finite-Order Nondegeneracy and Measure-Zero\\Periodic Trajectories for Smooth Euclidean Billiards}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(B\) be the collision map of a bounded \(C^\infty\) domain in
\(\mathbb R^d\), \(d\ge2\). At every regular fixed point of every positive
iterate \(B^q\), some positive-order derivative of \(B^q-\mathrm{id}\) is
nonzero. This proves the collision-map form of the Safarov--Vassiliev
conjecture and implies Ivrii's measure-zero conjecture. The regular periodic
sets on the section and in the unit interior phase space lie in countable
unions of smooth hypersurfaces. The resulting dimension bounds \(2d-3\)
and \(2d-2\) are sharp.

The obstruction is local. A formal identity on oriented lines obtained from
transverse reflections in real formal graphs and a final isometry has zero
optical action. A periodic polygon has positive action. We prove the
obstruction by tracking the choice of orientation in the field generated
by the unoriented lines and the individual mirror jets.

For fixed \(d,q\) the least uniform positive order bound is computable. It
equals one for two collisions and two for three. For a two-bounce
orbit traversed twice the largest possible order is seven in dimension
two, five in dimension three and three in higher dimensions. On compact subsets of the
regular domain the fixed set has a tube of volume \(O(\epsilon)\) at radius
\(\epsilon\). We also bound the volume of approximate returns and treat
exterior rays returning to their original oriented lines. The main formal,
dynamical, and uniform finite-order theorems are machine-checked in Lean~4.
\end{abstract}

\phantomsection
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

\subsection*{Statement and scope}

In the two-term spectral asymptotics of Ivrii~\cite{Ivrii}, the dynamical
hypothesis concerns the measure of periodic billiard trajectories.
Can a regular trajectory
close in such a way that every Taylor coefficient of the return map agrees
with that of the identity? In the terminology of Safarov and
Vassiliev~\cite{SV}, this is the question of absolute periodicity of infinite
order. We use the collision-map formulation of \cite[Conjecture~3]{Callis}.

\begin{mainthm}[Finite-order nondegeneracy and the periodic set]\label{thm:periodic}
Let \(d\ge 2\), and let \(\Omega\) be a bounded domain in \(\mathbb R^d\)
with \(C^\infty\) boundary. Write \(B\) for its specular billiard collision map.
For every regular periodic state \(z\) on the collision section and every
integer \(q\ge 1\) with \(B^q(z)=z\), some derivative of \(B^q-\mathrm{id}\)
at \(z\) of finite positive order is nonzero.

\pagebreak
Here a regular periodic flow trajectory means a periodic billiard trajectory
having a finite itinerary of transverse boundary collisions in a period, with
no intervening boundary contact. The regular periodic states have Liouville
measure zero, both on the collision section and for the interior billiard flow
(for the full flow, states with grazing or finite-time collision accumulation
form an additional null exceptional set). The regular periodic states lie in a
countable union of smooth hypersurfaces in each space. Their Hausdorff
dimensions are at most \(2d-3\) on the collision section and \(2d-2\) in the
unit interior phase space, and both bounds are sharp.
\end{mainthm}

No convexity, analyticity, curvature-sign or genericity hypothesis is imposed.
The period is unrestricted. The assertion applies to every multiple of the
least period. In dimension one every regular trajectory in an interval is
periodic.

For period three, Rychlik~\cite{Rychlik} proved nullity for smooth strictly
convex planar tables. Wojtkowski~\cite[\S4]{Wojtkowski} used Jacobi fields to
exclude interior. Vorobets~\cite{Vorobets} proved nullity in every dimension
for piecewise \(C^1\) boundaries. In the plane Merenkov and
Zharnitsky~\cite[Theorem~1.1]{MZ} obtained the sharp dimension bound one for
\(C^3\) boundaries. For planar quadrilaterals Glutsyuk and
Kudryashov~\cite[Theorems~2--4]{GK} proved nullity for piecewise \(C^4\)
boundaries by reducing to the exclusion of an open analytic family.
Fierobe~\cite[Theorem~3.40]{Fierobe} gives a local smooth-to-analytic
reduction for pseudo-reflective billiards. Jandhyala's
preprint~\cite[Theorem~1.2 and Corollaries~1.3--1.4]{Jandhyala} excludes
complex analytic five-reflective planar billiards and reports the resulting
period-five measure theorem, using that reduction in the smooth case.

A different way of allowing arbitrary periods is to restrict the table.
Weinreich~\cite{Weinreich} proves the measure assertion for bounded components
cut out by a planar polynomial with algebraically independent coefficients
over \(\mathbb Q\). For strictly convex rational images of the disk of
degree at least two, under the univalence hypothesis of
Shmalo~\cite[Theorem~1]{Shmalo}, the conclusion is finiteness for
each period. No such finiteness is possible in general, as the ball
shows. Here even the Taylor series at distinct impacts may have
unrelated algebraic properties. Moreover, a single return can be flat without
giving an open family for a general smooth map. Callis~\cite[Theorem~1]{Callis}
constructs smooth strictly convex planar billiards with arbitrarily high finite
orders of agreement. Our bound fixes the iterate before varying the table.

The only specialized billiard theorem used as an external input is
Glutsyuk's polynomial integrability theorem for complex
billiards~\cite[Definition~1.30 and Theorem~1.36]{GlutsyukIntegral}.
We state the form needed in Section~\ref{sub:5:1}. We use standard results
in algebraic geometry, formal series and field theory, including separability
in characteristic zero, normalization, the implicit function theorem for
formal series, Puiseux expansions in one parameter over an algebraically
closed coefficient field and the elementary theory of algebraic curves.

\subsection*{The formal statement behind the measure assertion}

Throughout, a line permits either sign of travel unless a unit vector is
chosen. Intersections in an auxiliary path need not be first hits, and the
path may use a different mirror germ at every step.

\begin{mainthm}[Formal path theorem]\label{thm:formal}
Let \(d\ge 2\). Consider any finite list of real formal hypersurface graphs. Start with the full \(2d-2\)
parameters of a line near a prescribed oriented line, and choose transverse contacts on the
graphs successively, using the implicit function theorem and reflecting the oriented line at
each step. The reference contacts and lines must agree at the centers of substitution. Each occurrence
uses the jet at its own contact, even on repeated visits to a graph. We allow an affine
Euclidean isometry after the last reflection.

If the resulting map on oriented lines is the identity as a formal series, its action is zero.

\pagebreak
For contact positions \(P_i\), incoming and outgoing unit vectors \(u_{i-1},u_i\), and final
isometry \(X\mapsto OX+t\) the action in this statement is
\[
\mathcal A=\sum_{i=1}^q (u_{i-1}-u_i)\cdot P_i
                 -(Ou_q)\cdot t .
\]
The assertion includes coincident marks and signed travel along the lines. No analyticity of the
formal series is required.
\end{mainthm}

Sections~\ref{sec:1} and~\ref{sec:18} give the passage to and from this theorem.
For a regular periodic orbit, take the starting line just before the first chosen collision,
count one complete cycle of reflections and use the identity final isometry. The initial line
and its orientation are local coordinates on the section. If the Taylor return is the identity,
the hypothesis of this theorem holds. At the center the action is the perimeter, so this would
be impossible.

The same calculation applies to the line-return condition in Plakhov's
invisibility problem (Section~\ref{sub:18:5}). The flow and dimension
statements are proved in Sections~\ref{sub:18:3} and~\ref{sub:18:4}.
Appendix~\ref{sec:A} gives a terminating procedure for the least uniform
positive bound \(N_*(d,q)\) on the order of the first nonzero derivative.
On compact subsets of the regular domain it distinguishes the
\(O(\epsilon^{1/N_*(d,q)})\) measure of approximate returns from the
\(O(\epsilon)\) volume bound for the \(\epsilon\)-neighborhood of the
exact fixed set. The latter bound concerns one iterate. In the disk the
union over all periods is dense, since the rotation angle varies
continuously and strictly with the angle of incidence.

\subsection*{Two kinds of dimension}

Information about an impact includes its position and \emph{all} derivatives of the graph there.
For example in the plane \(y=e^x\) these data generate the field \(\mathbb C(x,e^x)\) of
transcendence degree two. An actual motion on that graph has only one parameter, with velocity
proportional to \((1,e^x)\). Its Zariski closure in position space has two independent
coordinates. The proof uses both facts. Rank of a motion always means differential rank along
the indicated graph or rays. Dimension of a field means transcendence degree over the specified
base. No finite bound on the latter is assumed for arbitrary graph jets.

Here are the fields for one letter, with a vertical bar indicating a cut in the path.
\[
      \cdots\ \big|_{L_0}\ M(P)\ \big|_{L_1}\ \cdots ,
\qquad
      K_{L_0}\ \subset\ H_M\ \supset\ K_{L_1},\qquad
      H_M=K_{L_0}J_P=K_{L_1}J_P .
\]
The field \(K_L\) is rational in the coordinates of the unoriented line. The field \(J_P\)
contains only the individual graph data. The whole itinerary field is the compositum along its
cuts. For an algebraic mirror the mark is a root of an intersection polynomial. Its splitting
field is used to measure the available choices, but only the chosen root enters the itinerary
field. For a nonalgebraic mirror we will prove that a mark at a reduced end joins the remaining
field freely over their cut, even though every mark is a formal function of the initial ray
variables.

\subsection*{Why keep the action?}

An identity on lines is possible. For instance, two reflections at the very same contact compose
to the identity. There are also identities obtained by commuting distinct confocal quadric
reflections and taking inverses. All these examples have zero signed action. A genuine periodic
polygon gives strictly positive action. This distinction will turn the question into one about a
quadratic extension of a field of \emph{unoriented} paths. The sign of a unit direction can be
recovered on any identity of nonzero action. We prove it cannot be recovered on a reduced path.

Two difficulties intervene. Successive intersections with algebraic mirrors need not give
independent choices. For example, when two distinct intersections of one cubic have been marked,
its third intersection is already known, as is the sign of its discriminant. And a smooth mirror
need not have any algebraic equation, even when its formal series is considered only at one
point. Its position can be transcendental over a single line and still be algebraic over the
field of a long path. The argument addresses these two problems in one induction.

\subsection*{Outline of the proof}

Call a word \emph{reduced} if adjacent reversible interchanges can no
longer bring together two contacts that cancel or two powers of the same
quadric that merge. The key result is Theorem~\ref{thm:reduced}. It concerns
open paths. For example, if both lines bounding the first reflection were
already known from the remaining path, their intersection would determine
its contact. The theorem leaves a genuine choice at a reduced end. A
quadric power requires a separate check because its bounding lines need
not meet.

\begin{enumerate}
\item Sections~\ref{sec:1}--\ref{sec:4} distinguish a free contact from one
algebraic over the preceding path. For a nonalgebraic mirror the latter
contact is already rational over that path. The proof moves to tangency,
where two near roots of one incidence equation can be compared.
\item Sections~\ref{sec:5}--\ref{sec:13} treat algebraic choices. Two end
splitting fields can meet only if their sign characters agree over the
middle. We follow this equality one letter at a time. The geometric tests
force the first end past each intervening reflection. Repeated cubics and
quartics require separate sign tests.
\item In Sections~\ref{sec:14}--\ref{sec:17} a shortest failure of freeness
gives two descriptions of the same field by its two nonalgebraic ends.
Change the first intervening choice while fixing the right remainder.
Near grazing the comparison is a power of one unipotent map. The resulting
condition on a single reflection again allows an interchange. A closed
one-form excludes the exceptional logarithmic spiral.
\item Section~\ref{sec:18} orders these arguments by word length and
recovers the dynamical results. Appendix~\ref{sec:A} passes from a formal
obstruction to a computable bound, then tests which finite jets occur on
actual tables.
\end{enumerate}

\paragraph{Conventions.} Subsections and equations are numbered within each section. Positions,
normal vectors and coordinates are renamed locally. In particular \(m=d-1\) unless an individual
algebraic calculation explicitly denotes a degree or a normal by that letter. The word
\emph{generic} means a function-field point of the indicated irreducible space, with independent
transcendence bases in free products. Conditions on finitely many jets are interpreted in their
finite-dimensional Zariski closures. A graph at such a jet is always the series of its own
derivatives. The original smooth boundary is never evaluated at a complex point.

\clearpage
\tableofcontents
\clearpage

\section{Rays, action and the incidence field}\label{sec:1}

\subsection{Target and local variables}\label{sub:1:1}

Let \(\Omega\subset\mathbb R^d\) be a bounded open connected set with smooth boundary and
\(d\ge 2\). A state consists of a boundary point and an inward unit vector with nonzero normal
component. Its tangential covector is in the open unit coball. We use the canonical Liouville
measure on this section. On the regular set the map is the first subsequent collision followed
by specular reflection. The target is measure zero for the union of its fixed sets for all
positive iterates. Rays meeting a tangency can be omitted. Tangent oriented lines are
parametrized by a point and a unit tangent of dimension in total \(2d-3\), so have measure zero
in line space by a countable collection of smooth charts. A regular collision identifies its
section locally with open line space. The same null assertion holds for a first tangency at any
later step by pulling back through the preceding regular maps.

Near a given regular finite periodic trajectory, each hit and each outgoing vector depend
smoothly on the initial state. At the two ends of a flight the derivative of a boundary defining
function in the flight direction is nonzero. The implicit function theorem controls the two ends
and the remaining compact subsegment is a positive distance from the boundary. This gives the
first-hit assertion for nearby rays. At a regular fixed point the incoming
line before the chosen reflection is a coordinate on the section, by
transversality and reversal of reflection. Thus an identity of Taylor
series for the return would give an identity on the full space of oriented
lines near this one. All subsequent arguments take place at this single
orbit.

\subsection{The optical action}\label{sub:1:2}

Use cyclic indices. Write \(P_i\) for the impact points, \(u_i\) for the outgoing unit
directions and \(P_{i+1}-P_i=\ell_i u_i\). The physical signs are \(\ell_i>0\). The reflection
law says that \(u_{i-1}-u_i\) is normal to the mirror at \(P_i\). On a differentiable family the
signed length \(L\) satisfies
\[
L=\sum_i\ell_i=\sum_i (u_{i-1}-u_i)\cdot P_i,\qquad
dL=\sum_i(u_{i-1}-u_i)\cdot dP_i=0.
\]
The differential identity uses \(u_i\cdot du_i=0\). It also holds for a formal family and over
the complex numbers with the complex bilinear Euclidean product and specified
unit vectors. For a Taylor identity the closing point and direction agree
to all orders, so the formal length is a constant, strictly positive at a
physical orbit. The smooth return need not close at any nearby state.

\subsection{Fields, orientation and individual data}\label{sub:1:3}

Take complex coefficients and regard all real series in the fraction field of the ring of formal
series in the initial ray parameters. It is equipped with conjugation. Every regular change of
ray variables can be performed at a generic center. This means Taylor expansion over the
fraction field in fresh increments using the commuting phase derivatives. In particular a
formally nonzero determinant or denominator is invertible at the new center. The Taylor
substitution commutes with composition at the prescribed centers and implicit solution at simple
roots, by formal uniqueness.

\begin{definition}[Marked contacts and path fields]\label{def:path}
We call a transverse intersection of a line with a local mirror a marked contact even though the
line is not tangent to that mirror. A finite sequence of such choices, with the intervening
reflected lines, will be called a word or path. Write \(K_L\) for the rational function field of
the line at a cut and \(J_P\) for the field generated by the position \(P\) at a contact and the
partial derivatives of all orders of its own graph function evaluated there. Derivatives of the
position in the common ray parameters are different data. The path field is generated by a
bounding line and all the individual fields. It is the same viewed from either end, since
reflection is an involution and its direction matrix is
\[
R_P=1-\frac{2N_P N_P^{\mathsf T}}{N_P^{\mathsf T}N_P}
\]
for any nonzero graph normal \(N_P\). All scalar products after complexification are bilinear.
\end{definition}

On a line choose a rational nonzero vector \(v\) in its direction. Its squared length defines a
class \(\iota\) in \(K_L^*/K_L^{*2}\) independent of this choice. We write square classes
additively, so zero means a square. If a closed path has nonzero constant action, propagate
\(v\) by the reflection matrices and compute the action using these vectors. The result belongs
to the path field, and equals the original action multiplied by the scalar relating \(v\) to the
initial unit vector. Division recovers this scalar, a square root of \(v^2\). Thus \(\iota\)
becomes zero. This argument works also in the presence of a final fixed affine isometry, using
its action defined below.

For two consecutive distinct contacts, the two sets of individual graph coordinates are
independent formal local parameters on the full ray space. The inverse map takes the chord of
two positions, and transversality gives the converse implicit intersection. Hence their
collections of individual jets have exactly the product of their two individual Zariski
closures, using the Taylor independence criterion proved below. For separated variable blocks
this follows by expanding a finite sum of products in a linearly independent list of the first
factors and comparing coefficients. Denominators can be cleared first.

At an individual contact the \(d-1\) graph parameters are algebraically independent. The
position therefore has Zariski closure either an irreducible algebraic hypersurface or the
entire affine space. In the former case implicit differentiation of its irreducible equation
recovers all individual derivatives in the position field. The needed partial derivative is
generically nonzero by separability. We call the mirror algebraic in this case, including when
the actual smooth graph only has this formal expansion. Its equation can be taken real by
conjugation. Its smooth real points are dense. Indeed the real formal fraction field embeds into
an ordered iterated Laurent series field. Nonempty open conditions on its real generic point,
including smoothness and nonisotropy, have real solutions by transfer for real closed fields. In
the latter case we call the marking nonalgebraic. This designation concerns the individual
position over the constants and says nothing yet about its dependence on a path.

\subsection{How a new impact can enlarge the field}\label{sub:1:4}

The following argument uses derivations on the formal series field. It applies to an arbitrary
regular open optical chain before imposing a closing condition. Use all individual mirror
derivatives now, each field element still involving only finitely many. Represent a line without
choosing its unit direction, using coordinates
\[
X=b+a z,\qquad (X,z)\in\mathbb C^{m}\times\mathbb C,
\qquad m=d-1 .
\]
Here \(a,b\) are vectors. The last coordinate axis can be chosen so the flight is in this chart
and the next mirror is a graph \(z=f(X)\) near the hit. A generic axis satisfies both
conditions. Either direction of the same line gives the same chart coordinates.

Let \(F\) be a subfield of the fraction field of the formal phase series, containing
\(\mathbb C(a,b)\) and stable under all \(\partial_{a_j},\partial_{b_j}\). The coordinates
\((a,b)\) at each regular flight are local coordinates by reversibility and transversality. Such
a field is obtained by starting with a ray and adjoining the positions and individual graph
derivatives of all previous impacts in the chain. Indeed, if \(y=f(b+ay)\), then
\[
\partial_{b_j} y=\frac{f_j}{1-\nabla f\cdot a},\qquad
\partial_{a_j}y=y\,\partial_{b_j}y ,
\]
where the derivatives on the right are evaluated at the hit. Further graph jets differentiate by
the chain rule. The reflected line is a rational function of the line, the hit and the normal.
Changing the independent ray coordinates uses the inverse of a nonsingular Jacobian over the
enlarged field. Changes of graph axes are also rational at the jet level by implicit
differentiation.

\begin{proposition}[Dichotomy for a new impact]\label{prop:incidence}
Let \(E\) be obtained from \(F\) by adjoining the next hit and all the individual derivatives
of its mirror. The two possibilities are as follows.

\begin{enumerate}
\item If \(y\) is algebraic over \(F\), then \(E=F(y)\) is finite over \(F\).
\item If \(y\) is transcendental over \(F\), then \(E\) is linearly disjoint from every finite
algebraic extension of \(F\) over \(F\). In particular no new element algebraic over \(F\) is
obtained.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first case, derivations preserve the finite extension in characteristic zero.
Conversely, they recover the mirror jets there. In fact
\(f_j=\partial_{b_j}y/(1+a\cdot\nabla_b y)\), with nonzero denominator by transversality. The
derivative in \(b\) of \(b+ay\) is invertible, so repeated differentiation recovers higher jets
as well.

The second case uses a rational first-integral calculation. Here and below constants of several
derivations mean their common kernel.

\subsubsection*{A first-integral calculation}

\begin{lemma}[Rational first integrals]\label{lem:first}
Let \(B\) be any differential field of characteristic zero with commuting derivations
\(\partial_{a_j},\partial_{b_j}\), common constants \(\mathbb C\), and elements \(a_j,b_j\) on
which these act as coordinate derivatives. Let \(Z\) be an indeterminate held fixed by these
derivations. Put
\[
D_j=\partial_{a_j}-Z\partial_{b_j}.
\]
Then the constants of \(B(Z)\) under all \(D_j\) are exactly
\[
k=\mathbb C(Z,b+aZ).
\]
\end{lemma}

\begin{proof}
To prove this let \(R\in B(Z)\) be annihilated by the \(D_j\). Write \(R(a+A,b+B',Z+U)\) for the
formal Taylor operator, using the indicated commuting derivations and \(\partial_Z\). This
notation does not presume that the coefficient field consists of analytic functions. Invariance
gives
\[
R(a+A,b+B',Z+U)
  =R(a,b+B'+(Z+U)A,Z+U).
\]
Indeed before shifting \(Z\), each \(a\)-derivative of \(R\) may be replaced by \(Z\) times the
corresponding \(b\)-derivative.

First prove that \(R(a,b+V,Z+U)\) is rational in the increments \((V,U)\) over \(B(Z)\). For a
fresh vector \(c\) of indeterminates and a scalar \(w\), invariance gives
\[
R(a,b+cw,Z+w)=R(a+c,b-Zc,Z+w).
\]
The right side is rational in \(w\) over the fraction field of \(B(Z)[[c]]\), with degrees
bounded by those of a numerator and denominator of \(R\) in \(Z\). The shifts of their
coefficients are independent of \(w\). The left side has coefficients in \(B(Z)[c]\) as a series
in \(w\). The same degree bounds for rationality descend to \(B(Z,c)\). To see the descent,
multiply by a denominator with constant coefficient 1 and set the high coefficients to zero.
This is a linear system in finitely many unknowns. Solvability over an extension implies
solvability over the ground field, since the augmented rows span a finite-dimensional space. The
denominator of the displayed right side has nonzero constant term in \(w\) in the indicated
fraction field.

Substituting \((V,U)=(cw,w)\) is injective on power series in the increments and extends to
their fraction field. Its inverse on rational functions replaces \(c\) by \(V/U\) and \(w\) by
\(U\). This proves rationality in \((V,U)\). By the first Taylor identity the full Taylor series
is rational in \((A,B',U)\) as well. The substitution there is injective on the smaller series
ring since setting \(A=0\) gives the original increments.

Replace the increments in this rational function by \((\tilde a-a,\tilde b-b,\tilde Z-Z)\),
using new independent variables. The coefficients of the resulting rational function can be
taken in \(\mathbb C\). Indeed the Taylor series is killed by each coefficient derivation minus
the derivative in its matching increment. Thus with the new variables fixed all coefficient
derivations, including \(\partial_Z\), kill the rational function. For a reduced numerator and
denominator with one denominator coefficient normalized to 1 this forces each coefficient to be
constant by coprimality. Evaluating back at zero increments gives \(R\in\mathbb C(a,b,Z)\),
because \(a,b,Z\) are algebraically independent over the constants. Replacing \(b\) by the
invariant coordinates \(b+aZ\) now proves the claim.
\end{proof}

\subsubsection*{Application to a transcendental hit}

The ambient phase field has common constants \(\mathbb C\) by ordinary formal differentiation,
for instance by embedding into an iterated Laurent series field. Algebraic extensions preserve
this property since derivations extend uniquely and differentiating a monic minimal polynomial
of a constant makes all of its coefficients constant.

When \(y\) is transcendental, use \(Z=y\) in the preceding calculation. In the ambient field the
derivations \(D_j=\partial_{a_j}-y\partial_{b_j}\) kill \(y\), \(b+ay\) and each individual
mirror jet at that hit. Thus \(E=F(y)C'\) for a field \(C'\) of \(D_j\)-constants containing
\(k=\mathbb C(y,b+ay)\). In a common algebraic closure take any finite extension \(L/F\). The
element \(y\) remains transcendental over \(L\). The computation applied to \(B=L\) shows that
\(L(y)\) has exactly the same \(D_j\)-constants \(k\) as \(F(y)\).

A differential field and a field of constants in a common extension are linearly disjoint over
the constants of the former field, when those constants are contained in the latter. For
otherwise choose a shortest dependence among constant elements independent over the smaller
constants, normalize one coefficient to 1 and differentiate. Minimality forces every coefficient
to be constant. Applied here, a \(k\)-basis of \(C'\) remains independent over \(L(y)\). After
clearing denominators and expanding in this basis, any \(F(y)\)-independent elements of \(L(y)\)
remain independent over \(E\). Since \(y\) is transcendental this gives the stated disjointness
over \(F\).
\end{proof}

\subsection{The precise free product}\label{sub:1:5}

Let \(J\) be the new individual jet field at the marking just considered. The single-mark
incidence field is \(H=J(a)\), with \(a\) an independent pencil of directions. Indeed the formal
parameters of the position on its graph and the slopes are free, by transversality. On reversing
the ray map the pencil is changed by an invertible projectivity over \(J\). Put
\(K=\mathbb C(a,b)\) at the same ray, with \(b=X-ay\). If the position is nonalgebraic, the
transcendence degree of \(J\) is at least \(m+1\), hence the height \(y\) is transcendental over
\(K\) by the finite case of the dichotomy. In particular \(H/K\) is regular.

More generally, when \(y\) is transcendental over the path field \(F\) the multiplication map
\[
F\otimes_K H\longrightarrow FH
\]
is injective. In fact the first adjunction to \(F\) is the independent indeterminate \(y\). Then
\(J\) is linearly disjoint from \(F(y)\) over \(k=\mathbb C(y,b+ay)\) by the constants argument.
On the other side \(H\) is the compositum of \(K(y)\) and \(J\) over \(k\). Expanding finite
expressions in a \(k\)-basis of \(J\) after clearing denominators proves the injection. This is
what we mean by a \emph{free marking over a path field}. Regularity in characteristic zero
implies geometric integrality, including after arbitrary extensions of the base. We use this
criterion for a field by testing finitely many elements at a time.

For two markings joined to a common path field \(E\), possibly at different rays in it, suppose
each separately is free. If either is free after the other is adjoined, the three fields have
injective multiplication on the corresponding iterated tensor product. By associativity and
localization the other is then free in the reverse order too. Thus, in the original differential
setting, if an end is finite over the path with the other adjoined, the joint field is finite
over \emph{both} individual free products. Later, when forming new abstract composita, we will
either retain the original common constants or give the two separate tensor injections and the
finite extensions explicitly.

\subsection{A Taylor independence criterion}\label{sub:1:6}

\begin{lemma}[Taylor independence]\label{lem:taylor}
In a differential field with commuting derivations and constants \(\mathbb C\), a finite list
independent over \(\mathbb C\) has full column rank in the matrix of all mixed derivatives
including order zero. \end{lemma}
\begin{proof}
Otherwise, normalize a dependence of minimal support among columns to have one coefficient 1.
Differentiating every row and subtracting the shifted row forces all coefficients constant by
minimality. Consequently for such a list the recentered series remain linearly independent over
every extension of the coefficient field. Applied to lists of monomials this preserves the ideal
of polynomial relations after extending constants. This criterion applies to an individual jet
field using its graph derivations, whose constants are checked in the next section.
\end{proof}

\subsection{Conventions for specialization}\label{sub:1:7}

We will make substitutions at generic tangencies, where the initial marked map on lines is no
longer invertible. The fields in the proofs will be embedded in series fields. The reduction of
a regular series to its constant coefficient in a transverse variable will be called its
residue. The following elementary facts spell out how we control such substitutions.

\begin{itemize}
\item For a finitely generated domain over a field, any nonzero prime quotient has strictly
smaller transcendence degree. Thus, to check an embedding given by values for generators of a
free incidence product, one can first impose the individual polynomial relations and the line
equalities, then check that the image has the full transcendence degree. More explicitly, take
affine rings of finitely many jets and localize at nonzero elements of the individual fields
before forming the tensor product over the common line field. The individual embeddings make
this localization legitimate. The tensor injection or geometric integrality hypothesis ensures
this ring is a domain. A nonzero kernel would already meet a finitely generated subdomain of
full dimension. With infinitely many jets, do the check at each sufficiently large finite
truncation containing the particular expression. A free incidence of an individual field of
dimension \(h\) on a ray in a background of dimension \(e\) has dimension \(h+m+e-2m\), since
its own incidence has dimension \(h+m\) and the common ray has dimension \(2m\).
\item Algebraically independent residues lift to independent elements. If an additional element
has positive order, it also is independent of the lifts. In a polynomial relation, take the
least power of the positive-order element that occurs, divide by it and reduce. Likewise for two
transverse parameters of a smooth formal chart one can take the lowest homogeneous term,
provided the two leading linear forms are independent. When we specify a generic incidence in a
residue field, choose the transcendence bases independently over the common field first. Finite
or algebraic sheet choices are then made in a common algebraic closure. If the tensor product
before specialization is integral, full dimension after restoring the transverse parameter gives
the prescribed embedding, without requiring geometric integrality of the special fiber.
\item We use another independence test when the first contact is replaced by the two nearby
roots of a fold. Let \(k_0\) be the field of the chosen initial data of that fold. Suppose
series for some additional variables have independent constant values over \(k_0\). They remain
independent over the fraction field of series with coefficients in \(k_0\), and also over
algebraic extensions of that fraction field in the common overfield. Indeed after clearing
denominators take a least total degree of the coefficients of a polynomial relation. A nonzero
coefficient at that degree gives a nonzero relation on the initial values. For Laurent or
Puiseux series in a distinguished variable over the fraction field in the other variables, first
take least order in that variable and then clear denominators in the others. We use this test
only when the series in the coefficient field are generated without the extra initial data. If
necessary, take the generic point of the residue chart first.
\item A marked position of full rank on a ray and the partial derivatives of its graph determine
its formal change under a change of the ray. In a Taylor embedding the graph identities imply
precisely the phase chain rule. Away from a ramification divisor the phase derivations can
therefore be computed by the inverse ray Jacobian. In an algebraic extension the lift of each
derivation is unique by separability. In particular the needed derivatives of an algebraic
Laurent or Puiseux expansion agree with formal differentiation in these parameters. This does
not assume that a formal graph converges.
\end{itemize}

In applications to abstract products that may have extra differential constants, it is the
\emph{individual} graph recentering that uses the Taylor independence criterion over
\(\mathbb C\). Background fields are Taylor translated at prescribed generic values. Their
independent bases are accounted for by the preceding residue arguments. We will use only the
free product and finiteness hypotheses explicitly specified in such applications.

\section{Formal mirrors and interchange by symmetry}\label{sec:2}

\subsection{The data on a path}\label{sub:2:1}

Put \(d=m+1\). On a regular path take the fraction field of formal series at the initial ray as
in Section~\ref{sec:1}, with its phase derivatives and complex constants. Real data lie in the
corresponding real formal fraction field. Throughout, a generic calculation can be recentered by
the phase Taylor homomorphism. It is enough to have data in this differential field. We need no
real evaluation of the original series away from their center.

\begin{definition}[Marking]\label{def:marking}
A marking on a ray is a position on it and the jets of a hypersurface graph at the position.
These include the free graph coordinates of the position. We impose the graph differentiation
identities under phase derivatives, transversality to the ray and nonisotropy of the normal.
This means that for the graph coordinates \(X\) and the jet entries \(f_I\), including order
zero, one has
\[
d_{\mathrm{ph}} f_I=\sum_j f_{I+e_j}\,d_{\mathrm{ph}}X_j .
\]
\end{definition}
Here only phase derivatives are taken. At the generic center the series with these jet
coefficients is a formal mirror. The identities, by Taylor expansion or degree-by-degree
uniqueness, say precisely that changing the ray performs the indicated substitution on this
graph. Intersecting rays with it, reflecting them, and reversing the process thus work on formal
series, including after transporting a marking by the identities below. The position map has
rank \(m\) by transversality, since varying the intercept of the ray at fixed direction gives
all graph velocities.

\begin{definition}[Mirror label]\label{def:label}
Call the full ideal of polynomial relations over \(\mathbb C\) among the individual position and
graph derivatives the \emph{label} of the mirror. This uses the usual rational identifications
on changing graph coordinates. For algebraic mirrors it is determined by the irreducible
hypersurface. The label does not specify a single analytic arc or a unique solution of a
differential equation. The individual field \(J\) has commuting total derivatives in the graph
coordinates. In fact differentiating a relation under phase variations shows that each total
derivative of the relation holds, by rank of the position map.
\end{definition}

The common constants of these derivatives are \(\mathbb C\), since every phase derivative on the
individual field is a linear combination of them. The Taylor rank argument of
Section~\ref{sec:1} shows that a recentered graph has the same relations even after enlarging
constants. Here 'same relations' means the extended ideal, by applying the rank test to finite
lists of monomials. Consecutive distinct contacts have the product of their individual labels.
Indeed the inverse chord coordinates at a generic center give disjoint sets of graph parameters,
as in Section~\ref{sec:1}.

We will use positivity or nondegeneracy over the real formal fraction field. It is orderable by
embedding in real iterated Laurent series. Consequently symmetry and rank calculations with real
orthogonal bases are valid over its real closure. The same applies to independent generic jets
of different labels. One can use independent recentered formal parameters with real coefficients
and the product property, or real closed field transfer at any finite truncation. Generic real
choices in these arguments certify algebraic identities without a real regularity assumption on
a singular complex locus.

\subsection{The flat of constant tangent plane}\label{sub:2:2}

Let \(M\) be nonlinear with generic position \(P\), real unit normal \(n\), and shape operator
\(S=dn\) on the tangent space. Set \(r=\operatorname{rank} S\ge1\) and
\[
F_P=P+\ker S .
\]
The sign of \(n\) is immaterial. The projective tangent hyperplane is a point \(x\) of the dual
projective space. Its local formal image as \(P\) varies has dimension \(r\), by differentiating
the normal and intercept. Its tangent space in projective coordinates is the projectivization of
the annihilator of the homogeneous flat \(F_P\). These are statements about the actual formal
Gauss image, which may be smaller in dimension than its Zariski closure.

Here and later we use the formal constant-rank calculation at a generic point. Choose \(r\)
affine coordinates of the Gauss image with independent differentials, complete them to local
coordinates by the formal inverse function theorem, and denote these \(r\) coordinates by \(s\).
All the other Gauss coordinates depend just on \(s\), since all their partial derivatives in the
other coordinates vanish by rank. With a local representative \(x(s)\), the position in
homogeneous notation satisfies
\begin{equation}\label{eq:2:1}
x(s)P=0,\qquad x_i(s)P=0\quad(1\le i\le r),
\end{equation}
where \(x_i=\partial_i x\). The first equation is contact, and the others follow by
differentiation. These are \(r+1\) independent equations, so the flat they cut out is filled
locally at fixed \(s\), by equality of dimensions. Its direction is the kernel of the shape
operator. This proves the assertions on the flat and tangent space.

One may move the contact rationally on this entire flat, keeping its Gauss germ fixed. Indeed
the first and all higher derivatives of \(x(s)\) at the original contact are rational in the
original jets, by inversion of the chosen minor. At a new point on the flat the same equations
\eqref{eq:2:1}, using the same Gauss germ, recover the graph and all its jets rationally
wherever the graph projection is regular. To see this, the matrix \((x_{ij}P)\) is nonsingular
at the original generic center. Differentiating \eqref{eq:2:1} in a lifted \(s_j\) direction
gives \(x_{ij}P=-x_i P_j\). The \(x_i\) restricted to the affine tangent space separate its
quotient by \(\ker S\), and the \(P_j\) form a basis modulo that kernel. Now solve
\eqref{eq:2:1} for \(s\) and one position coordinate by implicit differentiation.

The same minor stays nonzero on a dense open piece of the flat. Polynomial relations on the
original jet hold on this rational continuation since they hold on its formal open piece.
Reversing the move recovers the same Gauss germ. This continuation also preserves the graph
differentiation identities when both positions vary. To see this, Taylor transport the first
position. The Gauss germ changes by the Taylor shift of \(s\) alone, because it is independent
of the flat coordinates. At the new position equations \eqref{eq:2:1} therefore describe the
same envelope germ, with center varying on it. The nonsingular minor there gives uniqueness,
coefficient by coefficient. This argument is valid for a position rationally chosen on the flat,
since every finite jet computation uses rational identities on that flat.

\subsection{A sufficient symmetry for interchange}\label{sub:2:3}

\begin{proposition}[Symmetry criterion for interchange]\label{prop:symmetry}
For a second nonlinear mirror \(A\) write \(Q\) for the position and \(N\) for a normal. Suppose
for \emph{independent} generic jets one has
\begin{equation}\label{eq:2:2}
N\in\operatorname{dir} F_P + \mathbb C(Q-P).
\end{equation}
We give the argument with \(P,Q\) denoting affine points. All positions of intersections with
flats may first be taken projectively. This condition also works with the two names exchanged.
Under this condition the two marked reflections may be interchanged by a rational change of
contacts and individual jets, preserving the oriented line map and the action.
\end{proposition}

\begin{proof}
For each such flat the infinitesimal rotations fixing it pointwise are tangent to the recentered
graph of \(A\). In fact their values at a point are perpendicular to both the directions of the
flat and the displacement from it. Equation \eqref{eq:2:2} and its Taylor expansions give the
tangency. Conversely this tangency at real generic positions implies \eqref{eq:2:2}. The
possible position \(Q\) is generically off the flat, which has codimension at least two.

We record two consequences, including the action on jets.

\begin{itemize}
\item If the generators of rotations about a fixed flat are tangent to a graph at all orders,
their local flows preserve the formal germ with its moving center. For a formal justification,
applying such a vector field to a graph equation gives a multiple of that equation, by
substitution and formal division. The exponential in an auxiliary parameter preserves its ideal.
Hence the full jet, transported by an infinitesimal rotation, changes just by moving the contact
along the graph.
\item The entire orthogonal group on the normal space of the flat, fixing the flat pointwise,
preserves the individual label in \eqref{eq:2:2}, including the action on every graph
derivative. First apply the preceding flow calculation to the polynomial relations. The
resulting rational identities on rotations hold on the connected rotation group by Taylor
expansion in local rational rotation coordinates at the identity. One may use the Cayley
parametrization by skew matrices, or products of coordinate rotations. For the other component
take a determinant-minus-one orthogonal transformation fixing the original generic point as
well. It preserves the jet there. Indeed use coordinates given by position along the flat,
squared radius in its normal space and local angular coordinates on that sphere. The angular
vector fields are spanned by the rotations. The graph has a defining function in the first two
sets of coordinates alone, since the angular directions are tangent everywhere on it and one can
solve for one of the remaining coordinates. The radius is nonzero generically by reality. Thus
the stabilizer of the radial vector fixes the graph germ. This proves the assertion for both
components. All statements about finitely many transported jet relations are rational identities
and are valid on the indicated open sets over complex fields.
\end{itemize}

In particular the affine tangent reflection \(R_P\) of \(M\) acts on the \(A\) label, with
inverse given by the same reflection. Moreover when \(P\) varies on \(M\), the infinitesimal
motion \((dR_P)R_P^{-1}\) is a rotation fixing \(F_P\) pointwise. Indeed its linear part is, up
to a sign, twice the skew map of \(n\) and \(S\,dP\), and it vanishes at \(P\) by
\(n\cdot dP=0\). This proves that the moving transformed jets on \(A\) still satisfy graph
differentiation under simultaneous variations of the two contacts. No constancy of \(R_P\) is
being assumed.

For a path with \(A\) at \(Q\) then \(M\) at \(P\), let \(L\) join the two. Its entering line is
\(R_Q L\) and its leaving line is \(R_P L\). By \eqref{eq:2:2}, \(R_Q L\) lies in the affine
span of \(Q,F_P\), where \(F_P\) is a hyperplane. Let \(P'\) be its intersection with that flat.
The reversed order uses \(M\) at \(P'\) with the same tangent reflection \(R_P\), and \(A\) at
\(Q'=R_P Q\) with tangent reflection \(R_P R_Q R_P^{-1}\). For fixed \(Q\) and fixed Gauss germ
of \(M\), the first change is projective and bijective on the flat, by projection from \(Q\) and
the involution on directions in that span. It therefore uses finite generic points, and the
reverse change is rational.

The second change acts on the label by the preceding orthogonal calculation and has rational
inverse. More explicitly one may first replace \(P\) by \(P'\) keeping \(Q\) fixed, then act on
\(Q\) by the reflection determined by the unchanged flat data. Each operation preserves the
product of the generic jet labels. For the first this follows by \eqref{eq:2:1}, since the flat
coordinates vary freely over the Gauss data. Their freedom follows by varying them on the
recentered flat while fixing every Gauss derivative. For the second it follows by the label
calculation at fixed flat data, applied also to the inverse.

Consequently the transformed contacts and their jets are regular, transverse marked choices,
with rational inverse and the same field for the pair. Transversality can also be checked on the
chord of the new independent contacts. The two orders give identical products of affine
isometries and thus the same oriented line map and action. For the action one can telescope the
change of the scalar product of a point on a line with its direction under each affine isometry,
or use the action computation in Section~\ref{sec:5}. This interchange identifies, over a fixed
choice on one of the mirrors, the marked intersections on the other side of it. For instance
across \(M\) the choice on \(A\) is transported by \(R_P\), and across \(A\) the choice on \(M\)
moves on the contact flat by the projectivity just described. Both bijections invert when the
crossing is undone. These calculations apply when one or both labels are nonalgebraic.
\end{proof}

A nonlinear label cannot satisfy \eqref{eq:2:2} with itself. For a fixed generic flat of that
label the rotations about it would preserve the label and be tangent on every graph with the
label, including at a generic point of the flat on the original graph. To justify this
specialization, take a general recentered formal point of that graph independent of the flat
data. Tangency is a polynomial identity after clearing the fixed flat denominators, and hence
specializes also at the center of the flat. Its formal derivatives give the full germ there. The
rotations about the flat would preserve the tangent hyperplane at this fixed center. This is
impossible because its normal is in the normal space to the flat, on which rotations of
dimension at least two have no common real invariant line.

These are the only extra interchanges we use beyond the algebraic ones. Each interchange is a
property of the two labels, and leaves them unchanged. Two consecutive identical markings on the
same line cancel, since their recentered graphs agree by submersivity of the position map. An
affine hyperplane has constant affine equation in the phase field, and its reflection can be
moved to the end as in the algebraic argument. Thus it causes no extra incidence choice.

\section{Specializing a free contact to tangency}\label{sec:3}

The following argument is local and does not use a curvature sign, an analyticity assumption or
a finiteness assumption on the jet fields. It concerns an algebraic dependence of one contact
over a path of mirrors. A free adjunction of a nonalgebraic contact over a
preceding field means that the single-contact incidence field and the preceding field have
injective multiplication on their tensor product over the shared line field. The calculation of
Section~\ref{sec:1} gives this when the new height is transcendental. In this case one first
adjoins that independent height and then joins the individual mirror jets over the position
field, using the disjointness from constants in that calculation.

\subsection{Line geometry}\label{sub:3:1}

Let \(d=m+1\ge2\). A line \(L\) in projective \(d\)-space corresponds to a two-dimensional
vector subspace \(S\subset V=\mathbb C^{d+1}\). Its tangent space in the Grassmannian is
\(\operatorname{Hom}(S,V/S)\), as is seen by varying a basis modulo \(S\). For a point
\(q\in L\) and a hyperplane \(H\supset L\), a rank-one cotangent vector on line space is, up to
a scalar,
\[
\dot L\longmapsto H(\dot L(q)).
\]
Here use any vector representing \(q\) and any linear form defining \(H\). Conversely every
nonzero rank-one covector has this description. In an affine chart \(X=b+a z\),
\(a,b\in\mathbb C^m\), a finite point at height \(z_0\) gives the covector
\(\xi\cdot(db+z_0 da)\) and a point at infinity gives \(\xi\cdot da\). The rank test is
vanishing of all two-row minors of the coefficient pair of \(da,db\).

At an ordinary tangent line to a hypersurface, the hypersurface of tangent lines has rank-one
conormal, with \(q\) the point of tangency and \(H\) its tangent hyperplane. Indeed moving the
contact along its tangent hyperplane forces the indicated scalar to vanish on the line
variation. Ordinary tangency makes the tangent-line parameters immersive in line space. Indeed,
if the line does not move, the contact velocity must be along the line, and tangency
differentiated in that direction forces it to vanish when the second fundamental form on the
line direction is nonzero.

\subsection{The coefficient field at grazing}\label{sub:3:2}

It will be useful to work at the generic point of a tangency using one transverse variable. This
also explains the rôle of the auxiliary tangential variables in the next proof.

Let \(J\) be the individual field of a nonlinear mirror in graph form \(z=f(X)\). Use \(x\) for
its graph coordinates at the chosen point. The tangent incidence field \(T\) is \(J\) with
\(m-1\) independent slope coordinates adjoined. Solve for the last slope coordinate by
\(\nabla f\cdot a=1\). Work at ordinary tangency, so \(a^t f''a\ne0\). In the marked chart
change that equation to
\[
\nabla f\cdot a(w)=1-w,\qquad
b(w)=x-a(w)f(x).
\]
Here \(x\) and the \(m-1\) slopes are held fixed. The full marked field \(J(a)\) is \(T(w)\)
with this substitution. In particular \(w\) is a genuine parameter on the marked chart, even
when the map to lines has a fold there. We use three properties of this chart.

\paragraph{Two nearby points.} The second nearby graph position on this same line is
\(x+s(w)a(w)\), where the series \(s(w)\) has leading term \(2w/(a^t f''a)\), by dividing the
intersection equation by the root zero. The two full individual jet collections have the product
of their individual labels. In fact the map
\[
J\otimes_{\mathbb C}J\ \longrightarrow\ T[[w]]
\]
given by the first jet and Taylor evaluation at the second is injective. For a nonzero element
write it as \(\sum u_i\otimes v_i\) with the \(v_i\) linearly independent over \(\mathbb C\),
and at least one nonzero \(u_i\). The series \(\sum u_i v_i(x+\Delta)\) is nonzero by the Taylor
independence criterion of Section~\ref{sec:1}. Its first nonzero homogeneous term is defined
over \(J\), without the free slope coordinates. The directions \(a\) fill a projective open
chart because \(\nabla f\cdot a=1\). Thus this term does not vanish at \(a\), and substitution
of \(s(w)a(w)\) leaves a nonzero leading coefficient. This also works for \(m=1\). Each
individual rational jet expression in this calculation is regular at \(w=0\), since its original
denominator is nonzero at the first generic jet.

\paragraph{Other data.} Suppose the tangent ray is algebraically generic in line space, with
field \(K\), and let \(G\) be a differential background over \(K\). Take the compositum \(T G\)
with independent transcendence bases over \(K\). Any compatible algebraic embeddings may be
used. In the expansions in \(w\), the background is translated by the line change
\((a(w),b(w))-(a,b)\). Its relative transcendence basis remains independent over \(T((w))\) by
the least-order test of Section~\ref{sec:1}. For a nonalgebraic mirror the single free incidence
of \(J\) over \(G\) is consequently realized in this expansion. Indeed its individual incidence
is regular over \(K\), and the relative dimensions are unchanged on adjoining \(G\). With two
such marks the same reasoning applies, since their joint field is generated by the two jet
collections, the ray being their chord. The product of these collections has dimension
\(h_1+h_2\) at finite truncations, equal to the dimension \((h_1+m)+(h_2+m)-2m\) of two free
incidences. Include positions in these truncations.

\paragraph{Tangential translation.} The graph and the free tangent slopes can also be varied
formally. On \(T\) use the graph derivations and independent slope derivatives, solving the
tangent equation as above. On \(G\) translate by the induced line change. These give a common
Taylor map on the chosen compositum. Indeed the two maps agree on \(K\). The union of the
relative transcendence bases is still independent, and on every remaining algebraic element
there is a unique lift with its original constant term, by separability. This proves
compatibility also if algebraic parts meet. Successive translations compose by addition of the
graph and free slope increments, by the chain rule and this same uniqueness. This gives
commuting coefficient derivations at the generic point. Applying these translations
coefficientwise to the series in \(w\) is equivalent to starting with the translated graph,
slopes and background. On the background the two increments of the ray simply add. One can thus
use the tangential variables to compute ranks and then read the transverse coefficients at the
generic tangent jet. A nonzero coefficient cannot disappear under this translation, whose
constant term is the identity. All these statements allow additional separable algebraic
coefficient extensions with specified residues.

\begin{remark}[Specialization of a tangent field]\label{rem:residue}
To see why algebraic identifications in the residue matter, take the plane envelope of
\(y=t^2 x+e^t\). Its position is
\[
X=-e^t/(2t),\qquad Y=e^t(1-t/2),\qquad
Y'=t^2 X' .
\]
The position is nonalgebraic and its first jet recovers \(t=-e^t/(2X)\) since the intercept
\(Y-t^2 X\) is known. Indeed \(t,e^t\) are algebraically independent, as follows by comparing
exponential growth at real infinity after clearing polynomial denominators, and \(Y/X=t^2-2t\).
The generic tangent line has independent slope and intercept \(p=t^2,b=e^t\). A background
adjoining \(\sqrt p\) has two possible identifications with the tangent field, giving \(t\) and
\(-t\). In the full marked chart a change of slope to \(t^2+w\) at fixed contact restores a
genuine quadratic extension of \(J(w)\), with both choices lifting separately. The incidence is
free before specialization even though the tensor product at the tangent ray has two components.
\end{remark}

\subsection{Contact dependence}\label{sub:3:3}

Suppose \(A,B\) are two nonalgebraic end hypersurfaces of a regular formal path. Write \(E\) for
the field of the middle including both its limiting lines \(L,L'\), and \(\Phi\) for its formal
transformation on line space. Assume each end alone joins \(E\) freely, but in the composite the
contact on \(B\) is algebraic over \(EJ_A\), where \(J_A\) is the field of all individual graph
derivatives and the position at \(A\). The composite is then finite over both \(EJ_A,EJ_B\), by
the dichotomy and the tensor-product argument in Section~\ref{sec:1}. The hypotheses hold for a
shortest failure of free adjunction of a nonalgebraic end, after omitting any initial algebraic
letters, since a finite extension at the opposite end cannot change algebraicity. A closed word
with a nonalgebraic contact provides a dependence before choosing a shortest one because the two
lines of the omitted contact intersect at that point, as they are distinct functionally.

\begin{proposition}[Transport at a dependent contact]\label{prop:tangency}
At a generic tangent line of \(A\), chosen with generic middle data over that line, the inverse
transpose of \(d\Phi\) sends its marked rank-one covector to another rank-one covector. The
choices over the common line may be made with independent transcendence bases and any compatible
algebraic sheets.
\end{proposition}

\begin{proof}
Use \(z=f(X)\) on \(A\). Its position projection is dominant by nonalgebraicity. For a point
\(p=(x,f(x))\) the tangent directions \((a,1)\) satisfy \(\nabla f\cdot a=1\), and generic
tangency is ordinary. Indeed some second derivative is nonzero, or the formal graph is affine.
Choose the chart generically so these tangent directions are available. The tangent incidence
maps dominantly to line space, even when restricted to the individual first jets and the tangent
direction. Along the formal graph and its tangent-direction parameters the differential has rank
\(2m-1\) by the ordinary tangency observation.

On the first-jet variety the projection to position has full rank \(d\) at the generic point by
separability. An extra variation moving the position normally to the formal graph, with the
chosen direction adjusted to retain tangency, maps to a line variation outside the preceding
hyperplane. Indeed its evaluation at the point modulo the tangent hyperplane is nonzero. These
tangent calculations are legitimate on the Zariski jet variety since every polynomial identity
on jets holds along the recentered graph. Hence the rank of the full projection is \(2m\).

Take the field of the generic tangent incidence, using all individual jets and the \(m-1\) free
tangent-direction parameters. Join \(E\) over this generic line by choosing independent
transcendence bases and embedding the algebraic extensions in a common algebraically closed
coefficient field \(C\). Make the first contact vary by a vector increment \(t\) in its graph,
with tangent-direction increments \(v\) of size \(m-1\). Introduce the transverse parameter
\(w\) by solving for the remaining slope component in
\[
1-\nabla f(x+t)\cdot a=w,\qquad b=x+t-a f(x+t).
\]
This has a nonzero coefficient at the generic center. The middle data are Taylor transported by
the increments of the first line. The substitution embeds the free field \(EJ_A\) by the
following dimension argument. Namely for any sufficiently large finite first-jet truncation, of
dimension \(h\), and finitely generated subfield of \(E\) containing the ray field, of dimension
\(e\), the residue at \(w=0\) has dimension at least \(h+(m-1)+e-2m\), by its value at
\(t=v=0\). Since \(w\) has positive order, the dimension before taking residue is at least
\(h+m+e-2m\), the full free dimension. Finite subsets suffice.

Place the finite composite extension in the Puiseux field in \(w\) with coefficients in an
algebraic closure of the fraction field in \(t,v\) over \(C\). The coordinates are regular phase
coordinates off \(w=0\), so we may use the phase differential identities there. Let \(Q_0\) be
the projective residue of the last contact \(Q\). The line \(L'_0=\Phi(L(t,v,0))\) has
differential rank \(2m-1\). The rank of \(Q_0\) is at most \(m\) by the corresponding phase
property before specialization, and at least \(m-1\) since lines through a fixed point have
dimension \(m\). Here take rank with the coefficient derivations in \(t,v\) extended
algebraically. One can take any projective chart regular at the residue.

If the rank is \(m-1\), then \(m\) dimensions of line variations through the fixed \(Q_0\)
belong to the image tangent space. These are all such variations. The conormal must factor
through evaluation at \(Q_0\), hence has rank one as claimed. This case allows points at
infinity.

If the rank is \(m\), choose \(m\) coordinates \(X\) of the last point with independent residue
derivatives, and denote the remaining coordinate by \(Y\). There are \(m\) combinations \(D_i\)
of the coefficient derivations with \(D_i(X_{0,j})=\delta_{ij}\), obtained by inverting a minor.
Use only the corresponding \(m\) coordinate derivations in this inversion. The \(D_i\) commute
since their commutators are in their span and kill the \(X_{0,j}\). The rank condition
\(dY\wedge dX_1\wedge\cdots\wedge dX_m=0\) implies
\[
Y=\sum_{\alpha\in\mathbb N^m}
   (D^\alpha Y_0)(X-X_0)^\alpha/\alpha! .
\]
For this formula, all coefficient directions annihilating \(X_0\) kill \(Y_0\) by rank, and also
every \(D^\alpha Y_0\) by commuting them past the \(D_i\), as the commutator still kills
\(X_0\). Thus the displayed Taylor graph has the required rank condition. Uniqueness follows by
applying the derivative in \(w\) adjusted to kill \(X\) by the invertible minor. On a difference
with first positive order \(s\) the \(w\)-term has order \(s-1\), strictly lower than the
adjustment terms. This proves the formula and excludes a graph entirely at infinity. All the
last graph jets have regular limits in a suitable affine projection. One may change affine graph
coordinates by rational implicit differentiation, using a generic axis regular both before and
at the limit.

If the terminal line is tangent to this limiting graph, the conormal has rank one, as variation
of the marked incidence on the graph gives the evaluation constraint. No ordinary tangency
assumption on the terminal graph is needed for this implication. It remains to exclude
transverse terminal incidence. In that case the second contact of \(A\) on the same line gives a
contradiction by switching the near roots. Here are details of the changes for general \(m\).

The second point is \(x+t+s a\) in graph coordinates. After factoring the common root, Taylor
expansion gives
\[
s=2 w/(a^t f''(x+t)a)+O(w^2).
\]
The switch to that point preserves \(a,b\), changes \(t\) by \(s a\) and takes \(w\) to
\(-w+O(w^2)\). It preserves the free slope components \(v\). It extends to Puiseux series with
algebraic coefficients by Taylor expansion in the increments and a choice of root for the new
\(w\). The middle jets are unchanged since they use the same line. The last graph is unchanged
by the Taylor identity just proved, and its contact and jets are unchanged by uniqueness of
transverse intersection with the same residue. Consequently the jets at the second point are
algebraic over the first marked field and the middle.

The two individual jet fields of \(A\) give the independent product by the two-nearby-points
calculation above. One can already set the tangential increments to zero in that calculation.
Keeping them gives the same conclusion by tangential translation.

Moreover the middle transcendence basis over the common line remains independent over the two
jet collections. After clearing denominators, polynomial coefficients in the basis variables lie
in the series ring over the generic first jet and the tangent parameters. A relation of lowest
total order would give a relation on the original independent basis in residue, by the
least-order argument. The second position has dimension \(d=m+1\) even over the first individual
field, by nonalgebraicity and the product. The common line through the first position adds only
\(m\) parameters. Thus the second position remains transcendental over the first incidence and
the middle, a contradiction. This proves the conclusion.

\end{proof}

\section{Two markings on a common ray}\label{sec:4}

This argument works in every dimension \(d=m+1\ge2\). No minimality of the period is needed. Use
the formal ray-field convention of Section~\ref{sec:1}, with all individual jets. A contact is
called nonalgebraic when its individual position has transcendence degree \(d\) over the
constants. Its height on a given ray may nevertheless be algebraic over a field containing data
about other contacts. We show that in a path such algebraicity implies \emph{rationality over
those data}. Here the data must form the field of the preceding path. The assertion does not say
the position is rational over the line field alone.

\subsection{Two markings on the same ray}\label{sub:4:1}

Let \(K=\mathbb C(a,b)\) be the field of a free line in the chart \(X=b+az\). Let \(E\) be any
differential field containing it with commuting coordinate derivations and constant field
\(\mathbb C\), in a common differential overfield with the same constants. Consider two
transverse marked positions \(P,Q\) on this very line, with formal mirror jets satisfying the
differentiation identities in Section~\ref{sec:1}. The same setup is allowed in algebraic
extensions, where derivations extend uniquely. Assume the two heights are separately
transcendental over \(E\).

\begin{lemma}[Two markings on a common ray]\label{lem:common}
Either the heights coincide, or each height is still transcendental after the entire incidence
of the other has been adjoined to \(E\).
\end{lemma}

\begin{proof}
Suppose otherwise. With \(J_P,J_Q\) denoting the individual graph fields, both adjunctions to
\(E\) alone are free by the first-integral calculation. Dependence then implies \(EJ_PJ_Q\) is
finite over both \(EJ_P\) and \(EJ_Q\). Indeed if either adjunction on top of the other is free,
both incidence fields join by the injective iterated tensor product over \(E\), independently of
order. This remains valid for infinitely many jets by taking finite subsets. Algebraic height
gives the whole finite adjunction by differentiation. For algebraic conjugates of a formal
contact the graph identities are understood in their Taylor recentering at the generic point.
The positions and their own graph derivatives give actual such Taylor graphs by the commuting
graph derivations.

Use the specialization of Section~\ref{sec:3} with \emph{identity} middle map and the given
field \(E\). The proof there requires of that field only the Taylor homomorphism in the ray
variables, the constant field and independence of the two separate adjunctions. Thus one can
keep any such background field, even if it is not generated by intervening reflections. We
recall the three conclusions needed here.
\begin{enumerate}
\item At a generic ordinary tangent of the first graph the line has full algebraic dimension
\(2m\). The formal family with transverse parameter \(w=1-\nabla f\cdot a\) and the other
\(2m-1\) parameters embeds the first marked field with the background field. We may place the
finite composite in a Puiseux extension in \(w\).
\item The projective residue \(Q_0\) either has rank \(m-1\) and marks the conormal of the line
hypersurface at \(w=0\), or has rank \(m\) and gives a regular Taylor graph for \(Q\). In the
latter case the limiting line must be tangent to this graph, and \(Q_0\) again marks the same
conormal.
\item The other nearby hit on the \emph{first} graph is transcendental over \(EJ_P\). This
follows by the independent two-position parameters and the independence of the background
transcendence basis at the generic tangency, as in the final paragraphs of that proof.
\end{enumerate}

The conormal at \(w=0\) already marks the first position \(P_0\). A nonzero decomposable
cotangent tensor determines its marked projective point uniquely. We obtain \(Q_0=P_0\), of rank
\(m\). In the regular graph formula of Section~\ref{sec:3} use the original affine graph
coordinates of the first contact. The graph of \(Q\) there is exactly the recentered graph of
\(P\), since the residue positions agree as functions of all the residue parameters and have
full graph rank. On the common line near that point there are just two possible hits on this
graph. More explicitly for height difference \(s\) the equation has the factor \(s\), and the
other factor is
\[
-w+\tfrac12 (a^t f'' a)s+O(s^2)
\]
with nonzero coefficient of \(s\) at \(w=0\). The nonzero small solution is the second hit of
point 3. It cannot be the algebraic \(Q\). Thus \(Q=P\) in the embedded field and hence in the
original one.
\end{proof}

\subsection{A path with a dependent end}\label{sub:4:2}

Consider a finite regular path, with any intervening formal mirrors, and a nonalgebraic next hit
\(B\) of algebraic height over the path field. Take the shortest suffix of this path, based at
the line preceding \(B\), whose field makes that height algebraic. It is nonempty since a
nonalgebraic mirror has transcendental height over the bare line field. Indeed the
single-contact incidence has the individual jet field and a free pencil, hence dimension at
least \(d+m>2m\), and an algebraic height would generate a finite extension. Write the suffix as
\(A I\), with \(E\) the field of \(I\). Use the independent coordinates on either bounding line
of \(I\) as required. The change of derivations is invertible over \(E\).

The height at \(B\) is transcendental over \(E\) and algebraic over \(EJ_A\). The height at
\(A\) must be transcendental over \(E\) too, since a finite adjunction cannot change
algebraicity. As above the composite is finite over each of \(EJ_A,EJ_B\). If the height of
\(B\) had degree greater than one over \(EJ_A\), choose a different conjugate in the algebraic
closure. It is a transverse marked contact on the same last line, with the conjugate graph
identities, transcendental over \(E\). But it is algebraic over \(EJ_B\), since \(EJ_AJ_B/EJ_B\)
is finite. The lemma gives a contradiction. Thus the height lies in \(EJ_A\). Interchanging the
roles of the ends gives also
\[
EJ_A=EJ_B.
\]
In particular the next contact, with all its jets, already belongs to the preceding path field.
This conclusion does not require that either of the involved formal graphs converges.

\section{Plane transfer and two field descent lemmas}\label{sec:5}

Throughout, write \([x]\) for a class in \(F^*/F^{*2}\) for a field \(F\) of characteristic zero
and write the class group additively. The symbol \(0\) for a class means a square. A homogeneous
form of even degree on the line plane defines a square class by dividing by a power of a linear
form of that same degree. Odd support on the line plane determines a class, by unique
factorization and algebraic closedness of the constants. In particular its total degree modulo
two is zero.

\subsection{Individual mirrors}\label{sub:5:1}

For \(L=[a:b:c]\), put \(I=a^2+b^2\) and \(K_L=\mathbb C(L)\). Choosing the unit vector
\((-b,a)/\sqrt I\), after normalizing line coordinates, amounts to adjoining \(\sqrt I\). At a
reflection the two adjacent lines and the contact give either unit direction from the other by a
rational matrix. Thus the pullbacks of \([I]\) from both adjacent lines agree on incidence.

For a nonlinear irreducible curve \(M\) of degree \(e\), the incidence field \(H=K_L(P)\),
marking a single contact, has degree \(e\) and splitting group \(S_e\). Indeed the incidence is
a pencil bundle over the normalization and the ordered distinct-pair incidence is birational to
the product of two normalizations by the chord construction. Thus the group is doubly
transitive. Ordinary tangency gives a transposition by local branching, and its conjugates give
all transpositions. See Section~\ref{sub:9:1} for the generic tangency argument and odd support
of the sign class \(\delta_M\). This support contains the dual \(M^*\), and its other components
are lines. Two distinct nonlinear curves have distinct duals by biduality. If \(e\ge3\), the
dual has degree at least three since the dual of a conic is a conic.

The field \(H\) is also \(K_{L'}(P)\) where \(L'=R_P L\) is the reflected line, by the
involution at the marked contact. When another, \emph{distinct}, contact on the same curve is
taken on \(L\), the remaining polynomial over \(H\) has splitting group \(S_{e-1}\) acting on
the other roots. Its sign class is still \(\delta_M(L)\) pulled back, since removing a rational
root removes a square from the discriminant.

\begin{lemma}[Plane transport]\label{lem:plane}
Suppose \(e\ge3\). If \([f(L)]=[g(L')]\) in \(H\), then \([f],[g]\) are both zero or both \([I]\).
\end{lemma}

\begin{proof}
To see this restrict to the pencil through a generic marked point \(P\), viewing the pencil over
an algebraic closure of the function field of the normalization. For each prime component of odd
support all intersections are simple and mutually distinct off the tangent line at \(P\). In
fact tangency to a varying pencil would say that the dual of the component is \(M\), and a fixed
singularity or intersection of components gives a fixed line containing \(P\), impossible
generically. For the component \(M^*\) itself the tangent contact on this pencil has
multiplicity two.

It is fixed by reflection. No other component contains this direction generically. Equality of
square classes identifies the two odd sets by reflection. The two isotropic directions form an
invariant pair. Delete the two isotropic pencils from the union of the two plane supports and
let \(J\) be the homogeneous product of the remaining components, each taken once. The
restriction of its zero divisor to the pencil is invariant with multiplicities, including the
possible double tangent root. For \(h=\deg J>0\),
\[
J^2/I^h
\]
is an invariant rational function on this pencil. Its transform has the same divisor, and the
constant ratio is one by evaluating the leading term at the nonisotropic fixed tangent, where
the pencil involution has derivative \(-1\) and the order is even.

Equivalently, on affine points and their velocities substitute into \(J^2\) the line
coefficients \([-v_2:v_1:x_1 v_2-x_2 v_1]\). The result is polynomial in velocity and unchanged
on a straight flight or by reflection on a regular complex arc of \(M\) with nonisotropic
tangent. The equality on the generic pencil extends there by the polynomial identity. The
integral is nonconstant on unit vectors since no factor of \(I\) divides \(J\). We invoke
Glutsyuk's theorem \cite[Definition~1.30 and Theorem~1.36]{GlutsyukIntegral}.

A collection of complex holomorphic mirrors with a non-geodesic arc and such a polynomial
integral is confocal, hence the arc lies in a conic. This contradicts \(e\ge3\). Therefore the
only possible supports are contained in the pair of isotropic pencils. Their even total degree
gives the two stated choices, and these remain distinct in \(H\), since a single sheet of
\(S_e\) for \(e\ge3\) contains no quadratic subextension.
\end{proof}

\subsection{The action of an affine isometry}\label{sub:5:2}

A reflection at \(P\) acts by the affine isometry of reflection in its tangent on points of the
incident line, as well as on the direction. For any Euclidean isometry \(x\mapsto Ox+b\) taking
direction \(u\) to \(u'=Ou\), its action is \(-u'\cdot b\). Indeed
\(u\cdot x-u'\cdot(Ox+b)=-u'\cdot b\), so the actions add by telescoping.
A tangent reflection fixes \(P\) and thus contributes \((u-u')\cdot P\),
as in Section~\ref{sec:1}. This also applies to moving tangents.

Push all straight mirror reflections to the end by conjugating the intervening curves by fixed
isometries. This preserves the action including the final isometry, by the pointwise identity of
compositions. Consecutive reflections at the same contact of the same curve cancel, with zero
action. Coinciding positions as functions imply the same irreducible curve and at a generic
center the same tangent. Distinct contacts on the same nonlinear curve are allowed.

\subsection{Two descent arguments}\label{sub:5:3}

\begin{lemma}[One sheet against a tower]\label{lem:tower}
Let \(N/K\) split a degree \(m\ge3\) polynomial with natural group \(S_m\), and let \(K(P)\) be
one sheet. Let \(E/K\) be a finite tower such that \(N,E\) are linearly disjoint over \(K\), and
after adjoining \(N\) each step is still a simple sheet of a full symmetric group or a
multiquadratic extension. For \(a\in K(P)^*, b\in E^*\), suppose \(ab\) is a square in \(E(P)\).
Then there is a class over \(K\) restricting to \([a]\) in \(K(P)\) and to \([b]\) in \(E\).
\end{lemma}

\begin{proof}
Take a root \(w_1\in E(P)\) of \(ab\). Its equivariant conjugates satisfy \(w_i^2=a_i b\), with
indices the \(m\) sheets. The classes \([a_i/a_j]\) in \(N\) become zero in \(NE\). The kernel
on square classes of \(N\to NE\) has a filtration with trivial one-dimensional \(S_m\)-factors.
In fact split the multiquadratic steps into quadratic steps, using generators from the original
tower. At a simple symmetric step of degree at least three no square class is killed, since the
point stabilizer contains odd permutations. At a quadratic step at most one independent class is
killed, and all fields of this filtration are stable under \(S_m\) acting trivially on \(E\).
The span of the classes \([a_i/a_j]\) has no nonzero trivial quotient. All generators are
conjugate and every triangle of three distinct indices sums to zero, so an invariant functional
must vanish. If this span were nonzero, intersecting it with the filtration would give such a
quotient. Thus every ratio \(w_i/w_j\) lies in \(N\).

Choose \(c_i\) given by the same power of the corresponding root, so that
\(v=\sum_i c_i w_i\ne0\), possible by the Vandermonde determinant. Then \(v\in E\) and
\(w_1/v\in N\) is fixed by the first stabilizer, hence belongs to \(K(P)\). The element
\(v^2/b=a/(w_1/v)^2\) lies in \(E\cap K(P)=K\), proving descent.
\end{proof}

\subsubsection*{Two distinct sheets of the same polynomial}

Suppose the group over \(K\) is \(S_e\), \(e\ge4\), and the field is a plane curve incidence as
in Section~\ref{sub:5:1}, or a hypersurface incidence with the identical tangent valuation as
detailed in Section~\ref{sub:12:2}. Suppose
\begin{equation}\label{eq:5:4}
[a(P)]=[b(Q)]\quad\text{in } K(P,Q),
\qquad P\ne Q.
\end{equation}
Here \(a,b\) are functions on single-sheet incidence, with the same line \(L\). We will only
apply this when at least one has even order at the tangent section. For example any function of
\(L\) or \(R_P L\) has even order there, since the tangent section is simply ramified over the
dual and fixed by reflection. For a hypersurface in dimension \(d\ge 3\) the diagonal in the
ordered product of two contacts has codimension \(d-1\ge 2\), so there is no height-one local
ring at the diagonal itself. Use the exceptional divisor of the
blowup of the diagonal on the smooth locus of the ordered product. For a plane curve use the diagonal itself. In local graph variables, writing the
second position increment as \(s v\) with one coordinate of \(v\) normalized, the chord
approaches tangency to first order at generic direction by ordinary quadratic contact, and
exchange of the two contacts induces \(s\mapsto -s\) while fixing the residue direction. The
parity at the tangent section is therefore also the parity at the indicated divisor on the ordered pair space.

Choose equivariant roots \(w_{ij}^2=a_i b_j\) for \(i\ne j\) in the splitting field, using
\eqref{eq:5:4}. For \(r_{ij}=w_{ij}/w_{ji}\), the products \(r_{ij}r_{jk}r_{ki}\) are signs,
equal for all distinct triples by equivariance. Multiplying all \(r\)'s by that sign makes these
products one. An equivariant system \(r_{ij}\) with \(r_{ij}r_{ji}=1\) and these triangle
products is of the form \(c_i/c_j\) for equivariant single-sheet elements. Indeed set
\(r_{ii}=1\) and take \(c_i=\sum_j r_{ij}x_j^h\) for the polynomial roots \(x_j\), choosing
\(h\) by Vandermonde to make one sum nonzero. Thus \(a_i/b_i=H c_i^2\) with \(H\in K^*\).
Adjusting the \(w\)'s gives equivariant roots of \(H b_i b_j\). Their product around a triangle
divided by \(H b_i b_j b_k\) is a square root of \(H\) in the splitting field. Hence
\[
[H]=0\quad\text{or}\quad[H]=\delta_M(L).
\]

If \([H]=0\), use equivariant roots \(u_{ij}^2=b_i b_j\). The order of \(b\) is even at the
tangent section by the parity hypothesis and the equality of the two classes on one sheet. The
ratio \(u_{ji}/u_{ij}\) is a sign. At the diagonal valuation just described
\(u\) has even valuation since its square has twice the order of \(b\), and exchange sends the
transverse parameter \(s\) to \(-s\) while fixing the residue direction. The sign must be
positive. Now \(u_{ij}/b_j\) has inverse under exchange and its triangle products are constant
signs. The same cocycle argument gives descent of \([b]\), and hence \([a]\), to \(K\).

If \([H]=\delta_M\), call the resulting condition on a one-sheet class \([b]\) the condition
\begin{equation}\label{eq:5:5}
[\delta_M(L)]+[b(P)]+[b(Q)]=0
         \quad\text{in }K(P,Q).
\end{equation}
Here and below \(\delta_M\) denotes either a representative or the class as appropriate. This
condition is unaffected by adding a class from \(K\), and holds also for \([a]\). No class from
\(K\) can satisfy it since the stabilizer of the ordered pair contains a transposition. For
\(e\ge5\) condition \eqref{eq:5:5} is impossible. Indeed take the equivariant roots
\(u_{ij}^2=\delta_M b_i b_j\). On any three distinct indices we would have
\[
\left(\frac{u_{ij}u_{jk}u_{ki}}{\delta_M b_i b_j b_k}\right)^2=\delta_M.
\]
The transposition of two indices outside this triple fixes every entry on the left, including
the quotient before squaring. It must negate every square root of the discriminant, a
contradiction. For \(e=4\) the quartic assertion of Sections~\ref{sec:10}--\ref{sec:11} excludes
\eqref{eq:5:5} for the particular class \(\delta_M(R_P L)\). This particular exclusion, stable
under adding any class in \(K\), will suffice. No general claim that \eqref{eq:5:5} is
impossible for all quartic classes is needed.

\section{Transfer of square classes across nonquadratic hypersurfaces}\label{sec:6}

\subsection*{Statement}

\begin{theorem}[Transfer of square classes]\label{thm:transfer}
Let \(M\) be an irreducible algebraic hypersurface of degree greater than two in Euclidean
\(d\)-space, with irreducible complexification and a smooth real open piece. We use the complex
field \(K\) of projective lines. If two complex-conjugation-invariant square classes on line
space agree after pullback to the marked incidence field by the incoming and outgoing line
projections, they agree on line space itself.
\end{theorem}

The conclusion does not say that such a class must be trivial. For example angular momentum can
give invariant classes on surfaces of revolution. In the plane the stronger assertion of
Section~\ref{sec:5} applies. Here suppose \(d\ge3\).

\subsection{Polynomial sections}\label{sub:6:1}

Represent the two odd supports by reduced homogeneous polynomials \(F,G\) in Plücker
coordinates, initially allowing distinct degrees. For clarity, divisors on the Grassmannian can
be handled as follows. Lift a line to two independent column vectors spanning it. The complement
of the full-rank locus has codimension at least two. The inverse image of a prime divisor is
irreducible by local triviality and the irreducible fiber \(\mathrm{GL}_2\). Its closure is cut
out by an irreducible polynomial, transforming by a character of \(\mathrm{GL}_2\), hence a
power of determinant.

Equivalently it is a polynomial in the two-row minors by the first fundamental theorem for
\(\mathrm{SL}_2\). Only its determinant transformation law and polynomial dependence on the two
columns will be used. For a line given by point \(P\) and direction \(u\) take the columns
\((1,P),(0,u)\). The section is polynomial in these data, homogeneous in \(u\), unchanged on
changing the point along the line. A real support permits a real equation. Odd supports
determine square classes, for example by restricting to the affine big cell with factorial
coordinate ring.

On the pencil of lines through a generic \(P\in M\) each odd divisor cuts out a reduced divisor,
except for the double tangency factor at a direction tangent to \(M\) when the divisor is its
own tangent complex. Here and below a tangent complex is the closure in line space of ordinary
tangent lines. To check the assertion use the incidence of a line with a point on the
normalization of \(M\). At a general point of \(M\) the projection to line space has invertible
differential off tangency and simple ramification at generic tangency. The ramification divisor
there is irreducible, being a projective bundle of tangent directions over the smooth piece.

No divisors over generic positions are contracted by line projection, since a contracted locus
would require lines contained in \(M\), which have dimension at most \(d-3\) among directions at
a generic position, since within tangent directions they satisfy at least the nonzero quadratic
contact equation. Thus at every generic divisor dominating \(M\) the only excess multiplicity is
the indicated two. Passing to the generic fiber gives the pencil assertion by separability. The
double tangent factor is fixed by reflection. If only one support contains the tangent complex,
allow for that extra double factor temporarily.

Here is a way to remove this last ambiguity. Denote the tangent complex by \(T_M\), of section
degree \(k\). Its restriction contains the double tangent factor, together with all other
tangencies. The field equality compares the \emph{residual} sections, after division by the
double factor on whichever side it occurs. Cancel common prime supports first. More precisely,
take the union of the two supports. On the generic pencil its residual zero set is invariant, so
the product of its distinct equations, including \(T_M\) if present, is invariant up to a
scalar.

The full pencil divisor is invariant because the tangent factor is fixed. The scalar is one by
evaluating the leading term at a generic fixed tangent direction, with even vanishing order.
This gives a polynomial integral. The common part is also invariant separately, by intersection
of the two residual sets and the same tangent argument, so we remove the common part. Write
\(F,G\) for the remaining disjoint supports. Set \(I=FG\), which is invariant in the same sense.
In particular on each pencil
\[
I(P,u)= I(P,R_P u).
\]
Here \(R_P\) is orthogonal reflection in the tangent hyperplane, acting on vectors.

We will show below when we can exclude an integral divisible by the tangent complex. If neither
remaining support contains it, the two sections have the same degree by the pencil equality, and
for a rational function \(c\) on \(M\)
\begin{equation}\label{eq:6:1}
F(P,u)=c(P)G(P,R_P u).
\end{equation}
If \(c\) is constant the section \(F-cG\) is anti-invariant under reflection. If this section
were nonzero, its order on the tangent hyperplane in a generic pencil would be odd by
anti-invariance. This contradicts the even order of any polynomial line section there, since the
incidence ramification index is two. It will thus suffice to exclude the exceptional tangent
factor and to prove constancy of \(c\) when \eqref{eq:6:1} holds.

\subsection{Third-order contact}\label{sub:6:2}

On a regular real patch write the hypersurface as a graph \(z=f(x)\). All constructions extend
algebraically or analytically to complex points. At a generic point call a tangent direction
asymptotic when \(f''(v,v)=0\). Use affine coordinates centered at the contact with tangent
plane horizontal, and measure the last coordinate in the normal direction. If the first nonzero
departure from the tangent line in that direction is cubic, call it ordinary third-order
contact. This condition is intrinsic. For instance it is measured by restricting a defining
equation to the fixed tangent line. We require that \(f'' v\ne0\) so the asymptotic direction
lies on a smooth part of its quadratic cone.

\begin{lemma}[Nonvanishing at a generic flex]\label{lem:flex}
A nonzero homogeneous polynomial integral on lines cannot vanish on a generic family of these
flags, with positions generic and directions general on one component of the asymptotic cone.
\end{lemma}

\begin{proof}
Here is a local calculation. Choose a coordinate \(x_1\) along the asymptotic direction, writing
the other tangential coordinates collectively as \(X\). The chosen basis in the tangent
hyperplane need not be orthonormal. Lines are
\[
X=b'+a'x_1,\qquad z=b+a x_1 .
\]
At the chosen line all parameters are zero. For fixed transverse data \((a',b')\) the contacts
are determined by the graph \(h(t)=f(t,b'+a't)\) in \(t=x_1\). The ordinary third-order contact
in this slice is at the unique nearby zero of \(h''\), with normal slope \(a_*\) and intercept
\(b_*\) given by its tangent. Thus the third-order locus is a smooth graph of codimension two.
In particular \(db_*\) at the chosen line vanishes since the graph is horizontal there. Write
\(t_*\) for this zero of \(h''\). Use transverse variables
\[
A_0=a-a_*,\qquad B_0=b-b_*+t_*(a-a_*).
\]
Their weights are two and three. This choice centers the deviations at the moving contact even
when the transverse data change. In fact the linear functional \(dB_0\) on the locus evaluates
the normal displacement of the line at that contact up to a nonzero factor. This follows by
differentiating the height discrepancy there, whose derivative in the contact parameter is zero.
The weight filtration is intrinsic. A change of adapted coordinates replaces \(B_0\) by a unit
times \(B_0\) modulo the square of the ideal of the locus, and \(A_0\) by a unit times \(A_0\)
modulo \(B_0\) and the same square. Thus the least weight at a generic flag does not change on
recentering. In the slice at the chosen line \(t_*=0\).

If the integral vanished generically there, take the first nonzero weighted term of its
expansion in these deviations, of weights two and three respectively, at a generic center of
this locus. It is a nonzero polynomial \(P(A,B)\) of positive weighted degree. In the
computation fix the original transverse data at the chosen line. Scale the normal coordinate by
a constant to have cubic coefficient one in this slice. Take contact at \(\epsilon t\), slope
\(\epsilon^2 A\) and intercept \(\epsilon^3(t^3-At)+O(\epsilon^4)\). Reflection at that contact
gives to leading order the slope \(\epsilon^2(6t^2-A)\).

Indeed the normal incidence difference is \(\epsilon^2(A-3t^2)+O(\epsilon^3)\) and the
tangential component of the normal is \(O(\epsilon)\). The transverse slopes change by
\(O(\epsilon^3)\), their intercepts by \(O(\epsilon^4)\), and renormalization of the direction
contributes only a unit tending to one. These changes leave the leading scaled deviations
unaffected, since \(db_*\) vanishes and the new \(t_*\) is \(O(\epsilon^3)\). Lower weighted
terms vanish along the whole generic locus, not just at its center. Invariance now gives
\[
P(A,t^3-At)=P(6t^2-A,t^3-(6t^2-A)t).
\]
Restrict to the tangent cusp \((A,B)=(3t^2,-2t^3)\). By symmetry the derivative along \((1,-t)\)
vanishes. This is the direction along the cusp, so the polynomial is constant there and, by
positive weight, zero. Factor out \((4A^3-27 B^2)^r\) maximally, with \(r>0\). Write \(w\ge0\)
for the weight of the remaining factor \(H\). On the pencil \(A=3t^2+x, B=-2t^3-tx\) the cusp
factor equals \(x^2(9t^2+4x)\). The logarithmic derivative of \(H\) in \(x\) at zero is
\(w/(6t^2)\), by differentiating along the cusp. Evenness in \(x\) after removing \(x^{2r}\)
would require
\[
4r/9+w/6=0,
\]
impossible.
\end{proof}

In particular if such a family exists, \(I\) cannot contain the tangent factor. Thus
\eqref{eq:6:1} applies. At a generic flag of this family, \(F/G=c(P)\) on tangent lines has
nonzero denominator. Move the position in the direction of the line to first order, keeping the
line fixed to first order. This is a tangent variation of the incidence of tangent lines because
the second derivative vanishes. It gives
\begin{equation}\label{eq:6:2}
dc(v)=0 .
\end{equation}

\subsection{When every asymptotic direction has higher contact}\label{sub:6:3}

Suppose the generic Hessian \(B=(f_{ij})\) has rank at least two. If the third derivative cubic
vanishes on the whole asymptotic cone then it is divisible by the quadratic, since the latter is
square-free. This forces a quadric, as we verify directly. With suitable functions \(p_i\),
\[
f_{ijk}=p_i B_{jk}+p_j B_{ik}+p_k B_{ij}.
\]
They are regular locally at generic points by solving the linear equations. Put
\(A_{ij}=\partial_i p_j-p_i p_j\). Interchanging derivatives gives
\begin{equation}\label{eq:6:3}
(A_{li}-A_{il})B_{jk}+A_{lj}B_{ik}-A_{ij}B_{lk}
               +A_{lk}B_{ij}-A_{ik}B_{lj}=0.
\end{equation}
At a point diagonalize \(B\) by congruence to ones followed by zeros. Contracting \(j,k\) over
the nonzero indices shows \(A_{li}=A_{il}\) when both indices are in that block or both are
outside. For one outside index \(l\), putting \(j=l\) and \(i=k\) inside first gives
\(A_{ll}=0\). More generally put \(j\) outside, \(i=k\) inside and \(l\) another inside index to
get \(A_{lj}=0\). Taking \(l\) outside this gives \(A_{lj}=0\) as well. The mixed contraction
now gives the other mixed entries zero. Finally \eqref{eq:6:3} within the nonzero block gives
equal diagonal entries and zero off-diagonal entries (take \(l\ne i\), first \(j=l,k=i\), then
\(j=k=i\)). Thus \(A=b B\).

The form \(p\) is closed. Solve \(g_i=-p_i g\) with nonzero \(g\). Then \(g_{ij}=-bg f_{ij}\),
so \(bg\) is constant by equality of the third mixed derivatives and rank at least two. Hence
\(g=\ell(x)+a f\) with \(\ell\) affine and \(a\) constant. The third derivatives of
\(\ell f+a f^2/2\) vanish by the original cubic equation. This is a nontrivial quadratic
equation of the graph since \(g\ne0\). It contradicts the degree assumption.

Consequently at least one component of the asymptotic cone has ordinary third-order contact
generically. If the Hessian rank is at least three the cone is irreducible and spans the tangent
space. If the rank is two and both components have ordinary third-order contact they also span.
In these cases \eqref{eq:6:2} proves constancy.

\subsection{A straight family in rank two}\label{sub:6:4}

The remaining rank-two case has a single component on which the cubic vanishes. Both components
are then real at generic real points, by complex conjugation. The exceptional hyperplane field
\(W\) is ruled by affine planes in the graph. In fact \(B|_{W\times W}=0\) and \(D^3f|_{W^3}=0\)
by polarization. Differentiating the first equality along a field in \(W\) shows that the
derivative of every section of \(W\) in such directions is in \(W\). Explicitly for fixed
derivative direction the transverse coefficient of this derivative is a linear form on \(W\)
whose symmetric product with the nonzero form \(B(\cdot,v)|_W\), \(v\notin W\), is zero. It must
vanish. So \(W\) is integrable with affine leaves, and \(f\) is affine on them. The lifted
leaves \(D_s\) have dimension \(d-2\).

Fix a generic real line \(\ell\) in one such flat, using affine line coordinate \(t\). Project
orthogonally onto the two-dimensional complement of the direction space of this flat. The
derivative of the moving flat with respect to its parameter, evaluated on \(\ell\), projects to
\(A(t)=a+t b\), an affine function. This is also the direction of the extra tangent of \(M\)
transverse to its flat. The vectors \(a,b\) are independent for generic \(\ell\). Otherwise the
tangent hyperplane would be constant over the flat, giving rank at most one.

The family of lines on these flats has codimension three in line space near \(\ell\). Transverse
displacements of a line have projected form \(x+t y\) in this two-plane. Modulo line motions
within the flat these are four free coordinates, and varying the flat removes exactly the line
spanned by \(A(t)\). Thus the normal space of the family is the space of binary quadratics
\[
Z(t)=\det(A(t),x+t y),
\]
using homogeneous notation also at infinity. The assertion follows by the kernel computation
since \(a,b\) are independent. One can work on the immersed local family defined by the chosen
flat parameter.

Take the leading normal forms \(F_0,G_0\) at a generic such line. To see from \eqref{eq:6:1}
that their orders coincide, use displacement lines through a fixed \(P(t)\in\ell\) with
transverse displacements \((T-t)y\) at parameter \(T\). The second root \(s\) of \(Z\) satisfies
\(A(s)\parallel y\). As \(t,s\) vary these displacements fill the normal space, and so do their
reflections at the fixed \(P(t)\). Reflection acts on \(y\) by planar reflection in \(A(t)\).
Thus on the leading normal forms \eqref{eq:6:1} holds with the same factor \(c(P(t))\). Constant
nonzero leading forms are allowed.

Use the complex null slope \(z\) of the direction \(A(t)\) as parameter on the projective
parameter line, a Möbius coordinate. In the following computation denote the two root
coordinates themselves by \(t,s\). Reflection of the second root is \(s\mapsto t^2/s\). The zero
set of \(F_0G_0\) on the ordered pair is symmetric and invariant under this operation since the
scalar cancels. In the torus of nonzero finite roots the only possible irreducible components
have constant ratio \(s/t\). Indeed the two operations generate \((s,t)\mapsto(t,t^2/s)\). On
every fiber with ratio not a root of unity its orbit is infinite and dense on that ratio fiber.
A divisor with a component of varying ratio would therefore be the whole surface, which is
impossible.

The multiplicities of \(F_0\) alone are symmetric in the roots. Thus the components of ratios
\(q,q^{-1}\) have equal multiplicity. Its boundary components at zero and infinity have matching
multiplicities by reality, since conjugation interchanges the two null directions. For fixed
generic real \(t\) the homogeneous form in \(y\) obtained from \(F_0\) therefore has exactly the
same divisor after reflection. It changes at most by a sign since this is a linear involution.
The same applies to \(G_0\). It follows from \eqref{eq:6:1} that \(F_0/G_0\) on the ordered root
surface depends only on the first root. By symmetry it is constant. The reflection sign is
locally constant as well. Hence \(c\) is constant along generic lines in each flat, and
\eqref{eq:6:2} applied to the other component gives full constancy.

\subsection{Bitangencies}\label{sub:6:5}

We record a second local test of an integral. Suppose a general member of a family of dimension
\(2d-4\) is tangent ordinarily at two distinct finite regular points \(P,Q\), with nonorthogonal
nonisotropic normals, and is a nonisotropic line. Then \(I\) cannot vanish identically on the
family. Indeed the two local tangent discriminants are transverse, since their conormals
evaluate a line variation at different points and pair it with the respective normals. Use their
equations \(x,y\) as normal coordinates to the family, with other coordinates denoted by \(z\).
For the reflection at the first contact,
\[
x'=x+O(x^{3/2}),\qquad y'=y+C(y,z)\sqrt{x}+O(x),
         \qquad z'=z+O(\sqrt{x}).
\]
In fact the ordinary contact gives a simple fold. The signed normal incidence angle on its
double cover is a local parameter times a unit. Reflection reverses this angle and fixes the
grazing divisor pointwise, giving the first equation. The infinitesimal change in the line in
that parameter is a nonzero normal change of direction through \(P\). Its pairing with the
second discriminant is nonzero because \(P\ne Q\) and the normals are not orthogonal. This
proves \(C(0,z)\ne0\). In a local trivialization the change of scale of the integral tends to
one.

If \(I\) vanished there, its lowest weighted term normal to the family, with weights \(2,1\) on
\(x,y\), would have positive weight. At generic \(z\) it would be invariant under translation in
\(y\) by \(C(0,z)\sqrt{x}\). It must therefore consist of a single monomial \(x^a\) times a unit
of the coefficient field. Interchanging contacts shows the sole lowest term with weights \(1,2\)
is proportional to \(y^b\). Their coexistence would imply \(2a<b\) and \(2b<a\), impossible.
This proves the test. In particular it excludes the tangent factor and gives \(c(P)=c(Q)\)
whenever the family has generic contacts on both sides.

\subsection{Rank one and a nonplanar dual curve}\label{sub:6:6}

Write the tangent hyperplanes as \(H_s\), a regular local parameterization of the dual curve,
with affine equations \(n_s\cdot X=h_s\) and unit normals on a real interval. The contact flat
\[
D_s=\{n_s\cdot X=h_s,\quad n_s'\cdot X=h_s'\}
\]
contains the entire fiber of the tangent map by differentiation. By the rank condition the fiber
contains an open piece of the flat. Algebraically its closure is the whole flat.

Suppose the dual curve spans at least a projective three-space. Two of its generic tangent lines
are skew. Otherwise all generic tangents meet pairwise, forcing them to lie in a projective
plane or pass through a single point. Indeed a line meeting two intersecting lines lies in their
plane or passes through their intersection. Irreducibility and differentiation of projection
from a fixed point give the assertion, the concurrent case forcing a line. Thus the four
homogeneous equations of \(H_s,H_s',H_t,H_t'\) are independent for generic \(s,t\).

A generic line in \(H_s\cap H_t\) now gives the bitangent family above. For fixed generic \(s\),
the sections of the projective flat \(D_s\) by \(H_t\) vary, or else the dual curve would lie in
a plane. They sweep a dense subset of \(D_s\), with generic points affine regular contacts. The
same holds at the other end. The line meets the two contact flats in distinct points by the
four-equation independence, and transversely within their respective hyperplanes. Such
tangencies are ordinary since the kernel of the second form is exactly the direction of the
contact flat. The lines are generically nonisotropic and the normals generically nonorthogonal,
as may be seen with real parameters in a common interval. The construction has dimension
\(2+2(d-3)=2d-4\) and finite generic fibers by ordinary contact. We obtain \eqref{eq:6:1} and
equality of the two values of \(c\).

We check that \(c\) is constant along each flat, including when the sections just used do not
suffice to prove that directly. Identify the hyperplanes \(H_s\) isometrically with a fixed
Euclidean space by integrating the time-dependent infinitesimal isometry
\[
V_s(X)=(h_s'-n_s'\cdot X)n_s+(n_s\cdot X-h_s)n_s'.
\]
Its linear part is skew and its normal component on \(H_s\) gives exactly the motion of that
hyperplane. It vanishes on \(D_s\). For every generic line in \(H_s\), its motion at this
instant is a normal change of direction about its intersection with \(D_s\). The derivative of
the integral in this direction is zero by invariance under reflection at this point. Hence in
the fixed coordinates \(I\) on lines in these hyperplanes is a fixed polynomial in a base point
and velocity. It is nonzero by the bitangent test. The restrictions of \(F,G\) are separately
fixed up to scalars, since a nonzero polynomial has only finitely many divisors up to scalars
and the restrictions vary continuously.

Consequently \(c(P)=h(s)R(\ell)\) for a fixed rational function on the intrinsic lines and every
generic line \(\ell\) containing the intrinsic image of \(P\in D_s\). In these coordinates the
moving flats cover an open set, since motion of the identification vanishes at the contact
points and the original family parameterizes an open patch of \(M\) regularly. Hence through
every generic point of an open set all generic lines have the same value of \(R\). Joining pairs
of such points shows that this value is constant. Thus \(c\) depends only on \(s\). Equality at
the bitangencies gives constancy in \(s\) too.

\subsection{Rank one and a planar dual curve}\label{sub:6:7}

If the dual curve lies in a plane, the common projective base of its hyperplanes has dimension
\(d-3\). It cannot lie in a dual line, since the contact flats would all coincide. If the base
lies at infinity, orthogonal splitting gives a cylinder with two active Euclidean coordinates.
Otherwise translate an origin to the base. The active part is a cone in three Euclidean
coordinates. In either case the other coordinates are passive, with hyperplanes independent of
them. The active mirror in the plane or on the unit sphere is neither a geodesic nor a conic,
since either possibility would give degree at most two for \(M\).

We use Glutsyuk's theorem \cite[Definition~1.30 and Theorem~1.36]{GlutsyukIntegral} in the
Euclidean and spherical cases. A polynomial integral on tangent vectors invariant under geodesic
translations and reflection on this active curve must be constant on the unit energy surface.
The polynomial identities at the real open piece complexify to a holomorphic mirror germ, and
the integrals used below are defined on the full complex tangent bundle. A nonconstant integral
at a fixed positive speed would rescale to such an integral at unit speed.

Write \(I\) as a polynomial in a base point and velocity. For a line making a transverse hit,
simultaneously reflect the point and velocity by the affine tangent isometry at that hit and its
linear part, respectively. This sends the represented line to its reflection. This operation on
active data \((x,v)\) is independent of the passive coordinates and leaves the latter unchanged.
The coefficients of \(I\) in all passive monomials are therefore invariant polynomials of the
active data. We will prove that, for fixed generic passive coordinates, \emph{both real factors}
\(F,G\) are separately invariant.

In the cylindrical case restrict to the active shell \(v^2=s>0\). On this shell
\(D=v\cdot\partial_x\) is locally nilpotent on polynomials and commutes with the reflected-data
operation, since changing the point along the line leaves the hit fixed. A polynomial invariant
killed by \(D\) is constant on the shell by the preceding integrability theorem. To see directly
that this theorem applies on the whole tangent bundle, one can substitute \(x-(x\cdot v)v/s\)
for \(x\) on the shell. This gives a polynomial in \(v\) and the scalar angular momentum.
Separate its even and odd parts in \(v\), and homogenize each to a fixed degree with powers of
\(v^2/s\). Each resulting polynomial is translation invariant and reflection invariant at
arbitrary speeds by homogeneity. In the angular momentum substitution the transverse
representative is \((x\cdot Jv)Jv/s\) with \(J\) a quarter turn.

If there is an invariant polynomial of positive \(D\)-order, take its last two nonzero
derivatives and divide the penultimate by the last. This gives an invariant polynomial \(\tau\)
on the shell with \(D\tau=1\). We may replace \(\tau\) by its real part on the real shell. Every
invariant polynomial there is then a polynomial in \(\tau\) by successively subtracting constant
multiples of its highest needed powers. Otherwise all invariant polynomials are constant. For
generic fixed passive data, fix also a generic value of \(\tau\) if present. On this fiber \(I\)
is a nonzero constant.

Its factors are polynomials in the transverse offset \(x\cdot Jv\) and Laurent polynomials in
the angular parameter of \(v\), with one additional polynomial coordinate \(x\cdot v/s\) if
\(\tau\) is absent. Indeed \(\tau\) differs from this last coordinate by a polynomial in the
offset and the velocity on the shell. The only units of this polynomial and Laurent polynomial
ring are constant multiples of angular monomials. Reality on the whole circle forces exponent
zero. Thus each factor is constant on the fiber and preserved by the active operation.

In the conical case fix a generic positive definite Gram matrix of \(x,v\). Parameterize them by
an oriented orthonormal two-frame \((e_1,e_2)\) in three-space using fixed linear combinations,
with \(n=e_1\times e_2\). The active reflection is a simultaneous linear reflection through a
plane containing the cone generator at the hit. Rotating the frame within its oriented plane
commutes with this operation for each chosen generator, since the plane spanned by \(x,v\)
determines the possible generators. Identities first obtained for an open set of frames extend
along the whole circle by polynomiality. Decompose each invariant coefficient into its finite
Fourier series under these frame rotations.

The zero mode is a polynomial in \(n\) on the unit sphere. For example averaging monomials
expressed in \(e_1+i e_2,e_1-i e_2\) retains only equal numbers of both, and each paired tensor
is polynomial in \(n\) by orthonormality. This polynomial is invariant under the induced change
\(n\mapsto -R n\) of the oriented great-circle normal, with \(R\) the active plane reflection.
This is exactly the change of spherical angular momentum at reflection. As above, separate
parity and homogenize by the squared norm, now substituting the angular momentum of a spherical
tangent vector for \(n\). The resulting polynomial integrals are translation invariant along
great circles and the active theorem makes the zero mode constant.

The squared modulus of every individual mode is itself an invariant zero mode and hence
constant. A nonzero mode of nonzero frequency would therefore give a nowhere-vanishing
continuous complex function on \(\mathrm{SO}(3)\) with nonzero winding along the frame circle.
This is impossible since \(\pi_1(\mathrm{SO}(3))=\mathbb Z/2\). So \(I\) is constant at fixed
Gram and passive data. Generically the constant is nonzero. On every orbit of rotations about a
fixed axis its two real polynomial factors are Laurent polynomials with constant product, hence
each is constant on the orbit. Rotations act transitively on the frames, proving separate
invariance under the operation, including when the ambient linear reflection reverses
orientation.

Finally every nonempty prime support has nonempty residual divisor in the generic pencil in this
case. Only the tangent complex needs checking. On the dual plane a line of the ambient space
generically specifies a unique hyperplane of that plane containing it, by solving two
independent linear conditions. Tangency means this dual point belongs to the dual curve. For a
pencil through a generic mirror point the dual point ranges on the tangent line of the dual
curve, with the contact point counted twice and other intersections left over.

The dual curve has degree at least three, as the envelope of a conic would give a quadric. A
generic tangent has ordinary double contact and no other tangency by plane duality in
characteristic zero, and avoids the finitely many singular points. Thus a residual divisor does
occur. The separately invariant and disjoint supports cannot have their residual divisors
exchanged unless both are empty. This finishes the rank-one case and the transfer theorem.

\section{Ordered parameters on a conic}\label{sec:7}

In this section take homogeneous line coordinates \([a:b:c]\), write \(I=a^2+b^2\) and use
\(D_C\) for a nonsingular plane conic's dual quadratic equation, up to a scalar. Write
\(\lambda=D_C/I\) for the parameter of the pencil in the Euclidean model.

Parametrize \(C\) by a projective parameter \(p\). An ordered pair \((p,q)\) gives a chord
\(\pi(p,q)\), a tangent if the entries coincide. This is the quotient by \(J(p,q)=(q,p)\).
Identifying a line with its binary quadratic on the parametrizing projective line shows that
\(\pi\) is given by three forms of bidegree \((1,1)\) with no common zero. Up to scalar,
\[
D_C(\pi(p,q))=(p-q)^2
\]
with the homogeneous determinant understood. The incidence field is the field of this ordered
pair. Let \(T(p,q)=(q,r)\) mean reflection at \(q\) followed by the other intersection \(r\). It
is birational, with \(JTJ=T^{-1}\).

Here is a direct way to see preservation of the pencil. Write an affine equation of \(C\) as
\(F(X)=X^t A X+2b^t X+c=0\) with \(A\) symmetric. For unit direction \(u\) on a line containing
\(X\), its quadratic discriminant divided by 4 is
\[
(u\cdot(AX+b))^2-(u^t A u)F(X).
\]
This is independent of \(X\) on the line and equals \(D_C/I\) with a suitable scaling. For
example substituting a direction \((-b_0,a_0)\) for a line with coefficients \([a_0:b_0:c_0]\)
instead of the unit direction gives a homogeneous quadratic in the line coefficients, by
expanding the expression (the quadratic part in \(X\) is \(-\det(A)(u_1X_2-u_2X_1)^2\)). It
vanishes exactly on tangent lines after taking closure. At a contact the first scalar product
changes sign under reflection and the second term vanishes. Thus \(T\) preserves \(\lambda\). At
a generic fixed contact the two lines of a level through that contact are exchanged by
reflection because the restricted pencil has degree two and a generic line through the contact
is neither normal nor tangent. Equivalently \(p,r\) are the two roots of the level equation with
\(q\) fixed.

\subsection{The transverse pencil case}\label{sub:7:1}

For a real nonsingular conic which is neither a circle nor a parabola, the two isotropic points
at infinity are off the conic and the line at infinity is not tangent to it. Indeed a real
quadratic part vanishing on one null direction vanishes on both and is proportional to the
Euclidean metric. The dual conic thus meets the pair of lines \(I=0\) in four distinct
transverse points, two for each null direction. In the ordered parameters \((p,q)\), the
pullback \(I\) is a product of two bilinear forms. At any fixed \(p\) neither factor is
identically zero, and they cannot both vanish at \(q=p\), which would make the tangent at \(p\)
the line at infinity. Hence the coefficients in \(q\) of the level equation
\((p-q)^2-\lambda I(p,q)\) never vanish all together, even after homogenization of
\(p,\lambda\).

On a smooth complete curve of ordered data with varying \(\lambda\) let \(d_0>0\) be its degree
and \(e_j\) the degree of the successive parameter \(p_j\), with degree zero for a constant. The
pair \(\{p_{j-1},p_{j+1}\}\) is a map into the plane of binary quadratics. The level
coefficients have bidegree \((2,1)\) without a base point and give it degree \(2e_j+d_0\). The
product of the two linear factors gives degree \(e_{j-1}+e_{j+1}\) for the same map. This proves
the degree recurrence used below, even if some individual contact is exceptional. The same
argument works in the spherical case whenever its coefficients have no common zero.

\subsection{Circle and parabola}\label{sub:7:2}

For a Euclidean circle center and scale null coordinates so points are \((p,1/p)\). The chord
has equation \(X+pqY=p+q\). Reflection at \(q\) gives the next parameter \(q^2/p\) by the two
roots of the level equation, since the level fixes \((1+q/p)^2/(4q/p)\). Thus \(q/p\) is
unchanged by advance.

For a parabola use the similarity normalization \((p,p^2)\). The invariant pencil parameter can
be taken to be \((p-q)^2/(1+(p+q)^2)\), by the restriction of the parabola equation to its
chord. An invertible fractional linear change gives
\[
k=\frac{2(1+2p^2+2q^2)}{1+4pq},\qquad
p^2+q^2-kpq=(k-2)/4,\qquad p_{j+1}=kp_j-p_{j-1}.
\]
The recurrence exchanges the two solutions. On the geometric generic level its two points at
infinity are fixed and have constant chord image. Its linear map on the affine part has
reciprocal eigenvalues which are not roots of unity since \(k\) varies. The zero vector is not
on the generic level. Thus every point with nonconstant line image has infinite orbit. For the
circle the same conclusion follows from the nonconstant ratio, the exceptional values zero and
infinity of the first entry having constant line image.

\section{Norms across a power of a quadric}\label{sec:8}

Work over the complex numbers with real Euclidean data. All hypersurfaces in statements below
are geometrically irreducible, with a smooth real open piece. Write \(K\) for the field of
projective lines and \(T_A\) for the prime of lines tangent to a nonlinear hypersurface \(A\),
with tangency understood by closure from generic ordinary tangencies. A quadric \(B\) has a
distinguished square class \(d_B\) on line space. It is represented by the determinant of the
restriction of its homogeneous symmetric form to the line, in a rational frame. Its sole odd
prime is \(T_B\). Indeed on a generic pencil the determinant gives the cone of tangents and the
generic branching is simple. Lines through a vertex of the quadric have codimension at least two
in line space, as the matrix rank is at least three. The sign in the determinant does not
matter.

Marking an intersection with \(B\) gives the double cover \(H=K(\sqrt{d_B})\). Its field is that
of the ordered pair of intersections, birational to \(B\times B\). Write \(J(X,P)=(P,X)\),
\(\pi(X,P)=XP\). Let \(T(X,P)=(P,Y)\) advance by reflecting the chord at \(P\) and taking its
other intersection \(Y\). We have \(JTJ=T^{-1}\). For \(n\ne0\), the power norm is
\[
N_n f=\operatorname{Norm}_{H/K}(f\circ\pi\circ T^n).
\]
All square-class statements use addition for multiplication modulo squares.

\begin{proposition}[Power norm]\label{prop:norm}
The following two assertions hold for every nonzero integer \(n\).

\begin{enumerate}
\item For arbitrary \(f\in K^*\), if \([N_n f]\) belongs to the span of the \(d_C\) of any real
quadrics, then \([N_n f]=0\).
\item Suppose \([N_n f]=0\). If an odd prime of \(f\) is \(T_A\), with \(A\ne B\), then
reflection in \(B\) preserves the tangency to \(A\) at every generic choice of contact, under
either of the following hypotheses. The first allows any such \(A\) except a hypersurface pulled
back from a plane curve in the same projective plane quotient as a rank-three \(B\). The second
allows this exception too if \([f]\) comes from the active plane line field, or if \(A\) is
itself a quadric.
\end{enumerate}
\end{proposition}

By preservation we mean that a generic tangent line to \(A\), marked at either intersection with
\(B\), reflects to a tangent line to \(A\). In particular the statements apply when \(f\) is a
product of quadric determinants, and when it is a sign discriminant of intersection with \(A\).
In the latter case a cone or cylinder pulled back from a plane curve has exactly the projected
intersection problem with the same splitting group and sign class.

\subsection{The ordered map and two local tests}\label{sub:8:1}

Use homogeneous coordinates in \(V=\mathbb C^{d+1}\) with last coordinate homogenizing. Also
denote the symmetric matrix by \(B\). Write \((X,P)=X^t B P\),
\(G=\operatorname{diag}(1,\ldots,1,0)\), \(K_0=G B\). Define
\[
D=(P,K_0P),\quad E=(K_0P,K_0P),\quad L=(X,P),\quad N=(X,K_0P).
\]
Then
\begin{equation}\label{eq:8:1}
Y=X-2 L K_0P/D+(2EL/D^2-2N/D)P .
\end{equation}
Indeed \(K_0P\) gives the homogeneous vector normal in the affine coordinates, \(D\) its squared
length. Reflection about the tangent hyperplane acts by \(X\mapsto X-2 L K_0P/D\). Adding the
indicated multiple of \(P\) puts the point on the quadric, by direct expansion. The linear map
of \(X\) in \eqref{eq:8:1} squares to the identity and reverses \((X,P)\). It is regular and
invertible where \(D\ne0\), including for homogeneous points at infinity. This gives the
birational advance without any convention at exceptional chords.

On the diagonal \((P,P)\), where \(D\ne0\), \(T\) fixes the point with differential
\begin{equation}\label{eq:8:2}
(x,p)\longmapsto(p,2p-x).
\end{equation}
For fixed \(P\), use \((x,P)=0\) and note that \eqref{eq:8:1} gives \(-P\) at \(X=P\), with
projective differential \(-1\). The diagonal identity gives \eqref{eq:8:2}.

We use the following consequence. Suppose an irreducible prime divisor on the ordered product
meets this good diagonal and its orbit of strict transforms is finite. Then it is fixed by
\(T\). At any such meeting point all positive and negative iterates are locally invertible. If a
positive power stabilizes the prime, it stabilizes its ideal in every finite jet quotient at
that point. The operator of \(T\) on each quotient is unipotent by \eqref{eq:8:2} and the
associated graded ring. It is a polynomial in that positive power there, by the finite binomial
series for its unipotent root in characteristic zero. Thus the ideal is stable under \(T\) in
every quotient. Krull intersection in the local quotient by the ideal gives actual stability,
hence equality of prime divisors.

On the ordered cover the pullback of the norm class is the sum of the two pullback classes of
\(f\) at exponents \(n,-n\). In particular if the norm is a square, \([f\circ\pi]\) is invariant
under \(T^{2n}\). Along any two-sided orbit of divisors on which the generic transformations
remain locally invertible, a prime of odd order must in this case have finite orbit, by
finiteness of the divisor support. This applies in particular to all primes meeting the good
diagonal. We will also use that on an infinite such orbit the sum of the two shifted supports
has even total parity, for every \(f\).

There is a qualification when applying this parity test on the ordered product. Pullback of a
divisor class from ray space can have exceptional divisors there. On the open set \((X,P)\ne0\),
however, the two points are distinct simple intersections, and the ordered map to rays is the
finite étale double cover of the corresponding open set. Thus every odd prime of the pullback
meeting that open set dominates an odd prime downstairs. All the infinite orbits used for the
norm parity argument stay in that open set at their generic points. They start there and the
bilinear pairing reverses sign in \eqref{eq:8:1}, at each step where the active denominator is
nonzero, and likewise in reverse. This excludes an extra parity contribution from contracted
divisors of chords contained in \(B\).

\subsection{The active quotient and split divisors}\label{sub:8:2}

Let \(r=\operatorname{rank}B\). On the active quotient \(U=V/\ker B\) the form is nondegenerate,
still written \(B\). The induced contravariant form \(G_U\) on \(U^*\) is positive semidefinite
over the reals with corank at most one. The notation \(K_0,D\) descends to the quotient. In
particular \(D\) there has corank at most one as a nonnegative quadratic form. Projection of
chords and \eqref{eq:8:1} commute. For each sequence of active pairs with \(D\ne0\) at the
points used, \eqref{eq:8:1} acts invertibly on lifts. This follows directly from the formula and
its inverse. If desired, the quotient with degenerate \(G_U\) has the usual affine model
obtained by dropping passive directions parallel to the vertex at infinity. For nondegenerate
\(G_U\) place an origin on the affine vertex and drop its parallel directions.

A prime \(T_C\), \(C\ne B\) a quadric, has even order in any norm unless the ordered cover
splits over it. A nonsplit extension has residue degree two there, and the order of a field norm
is the sum of orders above it weighted by residue degrees. At \(T_B\) itself the order of the
power norm is also even. At a generic ordinary tangent away from \(D=0\), the marked cover has a
regular contact chart with the normal incidence component as a transverse parameter. Its zero is
the ramification divisor. The two adjacent contacts coalesce simply, and the reflected angle
changes sign. Equivalently in the ordered model near the diagonal, the generic transverse
direction records the line of approach. Formula \eqref{eq:8:2} fixes this direction after
blowup, so the ramification valuation is fixed. The original pullback of \(f\) has even order
there.

Here is the list of possible splits. Take a generic point \(Q\in C\) with tangent hyperplane
\(H_Q\). On lines in \(H_Q\) through \(Q\) the discriminant is a quadratic form in the
directions of rank \(\operatorname{rank}(B|_{H_Q})-1\) since \(B(Q,Q)\ne0\). A rank of at least
two rules out a square even over the algebraic closure of the coefficient field. This test on
the tangent incidence suffices, as a square would remain a square there. If \(H_Q\) does not
contain \(\ker B\), its projection gives the full active space. Otherwise \(C\) descends to the
same active quotient, since all its tangent equations annihilate the kernel. The latter argument
works for arbitrary irreducible hypersurfaces, by differentiating the defining polynomial in a
kernel direction and using its smaller degree. On the active space restriction to a hyperplane
has rank at least \(r-2\). Therefore a split is possible only in the following cases.
\begin{itemize}
\item For \(r=3\), \(C\) comes from a conic on the active projective plane.
\item For \(r=4\), every generic active tangent hyperplane to \(C\) is tangent also to \(B\).
The dual of the active \(C\) is then a plane conic section of the smooth dual quadric surface of
\(B\). Indeed the dual of a quadric is the inverse quadric on the annihilator of its kernel, so
the only other possibility would be equality of the two dual surfaces, forcing \(C=B\).
\end{itemize}

\subsubsection*{Rank four}

On the active smooth quadric surface use Segre coordinates
\((u,v)\in\mathbb P^1\times\mathbb P^1\). By polarity for \(B\) the dual conic just described
corresponds to a smooth section \(S\) given by a bilinear equation \(h(u,v)=0\) on \(B\). Its
real points are dense since the real smooth \(C\) supplies real tangent hyperplanes. In
particular \(D\) does not vanish identically there, since over the reals it vanishes on at most
one projective active point.

A generic chord of \((u,v),(u',v')\) lies in precisely two tangent planes to \(B\), the planes
at \((u,v')\) and \((u',v)\). This follows from the two rulings of a tangent-plane section.
Tangency to \(C\) means containment in a plane from the dual conic, since each such plane is
filled by its contact line pencils and lines in the plane generically meet the contact line.
Thus the lifted primes have equations
\[
h(u,v')=0,\qquad h(u',v)=0 .
\]
These descriptions pull back without splitting further to full pairs, with independent passive
coordinates. Both meet the good diagonal along the lifts of \(S\). On that diagonal the
differential of \(T^j\) uses the variations at indices \(j,j+1\), where variation at index \(i\)
means \((1-i)x+i p\). The first prime uses the \(u\) variation at index zero and the \(v\)
variation at index one. The second uses the reverse indices. Both derivatives of \(h\) are
nonzero at a generic point of the smooth irreducible section. A common index shift cannot
exchange these pairs or return one to itself by a nonzero shift. Nor can the orbit include a
survivor for a different section, since the diagonal is fixed pointwise and different
irreducible sections have different traces. Thus each orbit is infinite with at most one
possible surviving prime. Even parity excludes this prime from a norm supported only on
quadrics.

\subsection{Active conic calculations}\label{sub:8:3}

For \(r=3\), the active plane has the Euclidean or spherical metric just described. In the
spherical model the projective conic is obtained by projection from the unit sphere centered at
the origin in three dimensions. An oriented great circle has normal proportional to the cross
product of two spanning vectors. The dual metric quadratic form \(I\) on plane lines is its
squared norm before normalization. In the Euclidean model \(I\) is the squared direction norm in
homogeneous line coordinates.

In both cases use the pencil of the dual conic \(d_B\) and \(I\), both now viewed as quadratic
sections. Their ratio is invariant. Indeed at a contact one can use the contact and a second
spanning vector, whose bilinear pairing with the contact reverses sign under the tangent
isometry. The determinant for \(B\) therefore stays fixed, and \(I\) does too, by the Euclidean
or orthogonal isometry. A prime in the plane of lines is called vertical if contained in a
pencil member.

We record explicitly the conic facts used below. In rational parameters \(p,q\) on the conic the
ordered chord map is the symmetric quotient, of bidegree \((1,1)\), and \(T(p,q)=(q,s)\)
switches the two solutions of the level equation with \(q\) fixed. This follows from the
invariance just proved and from the nonidentity of reflection on a generic pencil through a
contact. In the Euclidean case the calculations of Section~\ref{sec:7} apply. In the spherical
case diagonalize the real symmetric matrix in the positive metric. If its three eigenvalues are
distinct, the two plane dual conics meet in four simple points, as follows by simultaneous
diagonal equations. The bidegree argument of Section~\ref{sec:7} applies unchanged. More
explicitly the three coefficients of
\[
(p-q)^2-\lambda I(p,q)
\]
as a binary quadratic in \(q\) have no common zero on the \((p,\lambda)\) product. A common zero
would require the metric conic restricted to a line of the dual plane to be zero or proportional
to a double root at the diagonal. The latter would mean a common tangent of the two dual conics
at an intersection. The Euclidean nonparabolic noncircular case has the same property. For a
varying level on an ordered curve of degree \(d_0>0\) in the parameter \(\lambda\), the
successive contact degrees therefore satisfy
\begin{equation}\label{eq:8:3}
e_{j+1}+e_{j-1}=2e_j+d_0.
\end{equation}
They are degrees on the common complete parameter curve, using the base-point-free root-pair
formulas as in Section~\ref{sec:7}.

For a repeated spherical eigenvalue the active conic in an affine chart perpendicular to the
axis is a circle. In complex coordinates write the points as \((p,1/p)\), after scaling. On
pairs the ratio \(q/p\) is preserved by the advance, since rotation around the axis is
transitive on each such ratio level and exchange inverts the ratio. More directly the projective
chord equation is \(X+pqY=p+q\), so the dual quadratic pencil consists of linear combinations of
the product of the first two coefficients and the square of the last. Thus the generic level
fixes the unordered pair of reciprocal ratios, and the nontrivial root switch gives \(s=q^2/p\).
This is the same formula as in the Euclidean circle case. All three eigenvalues cannot agree
since there is a real piece.

Two consequences suffice.
\begin{itemize}
\item On the normalized geometric generic level every point of nonconstant line image lies on an
infinite orbit. In \eqref{eq:8:3} periodicity contradicts positive second difference. For the
circle it contradicts the variable ratio. For the Euclidean parabola it contradicts the
eigenvalues of the linear recurrence in Section~\ref{sec:7}. In the circle case the two
exceptional points have constant line image. This is also true of the fixed points at infinity
for the parabola.
\item The pullback of a distinct smooth dual conic has bidegree \((2,2)\). If split it consists
of two \((1,1)\) primes, since a ruling would project to a line. A nonvertical \((1,1)\) prime
has both coordinates nonconstant at every iterate and cannot return to another \((1,1)\) prime
by a nonzero shift. For \eqref{eq:8:3} start at \(e_0=e_1=1\). For the circle,
\(p_j=p^{1-j}q^j\) with \(p,q\) Möbius parameters and \(q/p\) varying. For \(j\ge2\) the degree
is at least \(j\), by considering the zero and pole of \(q\), at least one not canceled by the
corresponding zero or pole of \(p\). For \(j\le-1\) use the reverse order. For the parabola use
\(p_{j+1}=k p_j-p_{j-1}\) from Section~\ref{sec:7}. If the pole of \(q\) is not shared, \(k\)
has a pole there and \(e_j\ge j\) for \(j\ge2\). If shared, \(q=a p+b\) and the common simple
pole remains simple with leading coefficient multiplied by \(a^j\) relative to \(p\). The
variable \(k\) has another pole with both entries finite and \(4pq=-1\). It contributes at least
\(j-1\) for \(j\ge2\), as is seen by induction. Reverse the order for negative indices.
\end{itemize}

For a nonvertical split active conic prime these calculations also give an infinite orbit of
divisors in the full ordered product, locally invertible at generic points at every step. Indeed
no contact is constant, so none lies identically on the finite bad set of the active conic. No
other split conic prime can occur in its orbit. The parity argument of Section~\ref{sub:8:1}
excludes it. For a vertical smooth conic distinct from the initial dual, the generic roots vary,
and \(T\) permutes the at most two components of its pullback.

To see that it is defined and birational on those components, the coordinates of each component
are nonconstant, and its image has the same generic pencil level. A contraction to an
exceptional point is impossible since the next first coordinate varies. For a smooth vertical
conic, the only other member on the same level is the conic itself. Passive coordinates again
lift invertibly. Thus the two shifts by \(n,-n\) agree on these components and cannot give an
odd order. This proves assertion 1.

If the norm vanishes and \(f\) is pulled back from the active line plane then its periodicity
modulo squares holds already in the active ordered field, by pure transcendence of the passive
coordinates. Any nonvertical odd prime would yield nonconstant odd points on the normalized
geometric generic level by separability away from the pencil base and unramifiedness of the
cover there. The infinite orbit would contradict finiteness of the odd divisor on that curve. In
particular a nonconic active mirror is impossible in assertion 2, since its dual curve has
degree greater than two by plane biduality. An active conic with arbitrary other terms in \(f\)
is handled by the same orbit calculation for \((1,1)\) primes or an irreducible \((2,2)\) prime.
We give the detail for an irreducible nonvertical \((2,2)\) prime below.

An irreducible \((2,2)\) prime is invariant under \(J\), which exchanges \(p_j,p_{1-j}\). If
\(p_j\) were constant, so would \(p_{1-j}\) be, with the same value. In the circle case this
would force a constant ratio as the two indices differ. For the parabola all coordinates are
finite at the generic point by the linear recurrence. The two equal entries and the variable
\(k\) determine the entire sequence uniquely, since the coefficient of the next entry in the
expression for an entry \(m\ge1\) steps later is a monic polynomial of degree \(m-1\) in \(k\).
Reversing the sequence about the midpoint then forces \(p=q\), impossible. Formula
\eqref{eq:8:3} already rules out a constant coordinate in the remaining case. Hence all iterates
are regular at the generic point upstairs, and a finite prime orbit would give a periodic point
on the normalized geometric generic level, after a further power since the intersection there is
finite. This completes the active conic case of assertion 2.

\subsection{Finding a good diagonal point}\label{sub:8:4}

Return to the general odd component \(T_A\) of assertion 2, with \(A\ne B\). Take \(Q\) a
generic real smooth point of \(A\) with \((Q,Q)\ne0\), and let \(H_Q\) be its homogeneous
tangent hyperplane. We look for a projective point \(P\), allowed to be complex, satisfying
\begin{equation}\label{eq:8:4}
P\in W=H_Q\cap Q^{\perp_B},\qquad (P,P)=0,
             \qquad D(P)\ne0.
\end{equation}
If it exists, the line \(PQ\) has ordinary double contact with \(B\) at \(P\) since
\((Q,Q)\ne0\). It is a tangent line to \(A\) in the sense of closure, including if the entire
line lies on \(A\). Both intersections with \(B\) on nearby generic tangent lines to \(A\) tend
to \(P\). Thus every prime above \(T_A\) on the ordinary chord locus meets the good diagonal in
its closure. To be precise, the double cover is finite near this line in the marked incidence
chart since the quadratic restriction to the line is nonzero. Every dominating component there
has that same limiting marked contact. The ordinary chord locus maps to the ordered product by
recording both roots, which is regular in this neighborhood after ordering.

Every such prime has odd order for \(f\circ\pi\), since \(T_A\ne T_B\) by biduality of the
marked conormal. One can read this last fact directly from the rank-one conormal giving the
point and tangent plane on \(A\), as in Section~\ref{sec:3}. By Section~\ref{sub:8:1} each
lifted prime is fixed by \(T\). Consequently reflection in \(B\) preserves \(T_A\).

We determine what failure of \eqref{eq:8:4} for generic \(Q\) entails. If \(H_Q\) does not
contain the kernel of \(B\), then \(Q\) projects dominantly to the active projective space and
\(W\) projects onto its active polar hyperplane. There \(B\) has rank \(r-1\ge2\). Failure would
imply \(D=\lambda B\) on that hyperplane, since its quadratic cone is reduced. The form
\(D-\lambda B\) would have this hyperplane as a factor, forcing rank at most two. Only finitely
many \(\lambda\) can do so by nonsingularity of active \(B\). None gives the zero form, by the
real indefinite signature of \(B\) and semidefiniteness of \(D\). This contradicts the varying
polar hyperplane. Thus we can suppose that \(A\) also descends to the active quotient. Rank
three was dealt with in Section~\ref{sub:8:3}. Work on the active vector space of dimension
\(r\ge4\).

Normalize \(Q\) to have \((Q,Q)=\pm1\) on a real neighborhood. Write \(H_Q=N^{\perp_B}\), so
\((Q,N)=0\) and \(W=\{Q,N\}^{\perp_B}\). If \((N,N)=0\), the vector \(N\) itself belongs to
\(W\) and is \(B\)-null. It gives \eqref{eq:8:4} unless \(D(N)=0\), which on the real space
would force a constant normal line because \(D\) has corank at most one. The latter would give a
hyperplane \(A\), excluded. We may therefore normalize \((N,N)=\pm1\) as well. Now \(W\) is
nondegenerate of dimension at least two. Failure of \eqref{eq:8:4} implies
\begin{equation}\label{eq:8:5}
D|_W=\lambda B|_W .
\end{equation}
The scalar is real and nonzero, varying smoothly locally, and \(B|_W\) is definite by
semidefiniteness and corank at most one of \(D\).

This very restrictive equation has a short differential consequence. The tangent space of the
normalized \(Q\)-patch is \(W\). Write \(dN(v)=S v\in W\). The map \(S\) is self-adjoint on
\(W\) by equality of mixed derivatives of \(Q\) paired with \(N\). By \eqref{eq:8:5} we can
write, for \(P\in W\),
\[
K_0P=\lambda P+a(P)Q+c(P)N.
\]
Differentiating \eqref{eq:8:5} in the direction \(v\), allowing \(P\) to vary within the moving
subspace, gives
\[
-2a(P)(P,v)-2c(P)(P,Sv)=d\lambda(v)(P,P).
\]
If \(v\) is an eigenvector of \(S\) with eigenvalue \(\mu\), first choose \(P\perp_B v\)
nonzero, then arbitrary \(P\). This gives \(d\lambda(v)=0\) and \(a+\mu c=0\). A real eigenbasis
exists by definiteness, so \(\lambda\) is constant. If \(c\) is generically nonzero then
\(S=\mu\,\mathrm{Id}\), and \(d^2N=0\) in \(dN=\mu\,dQ\) implies that \(\mu\) is constant since
the dimension is at least two. Hence \(N-\mu Q\) is fixed. If \(c=0\) identically, then also
\(a=0\), so \(W\) lies in a fixed proper eigenspace of \(K_0\). In this case the normalized
\(Q\)'s lie in a translate of a proper subspace.

In either case a fixed nonzero real linear form \(h\) is constant on the normalized patch. In
the first case use the pairing with \(N-\mu Q\). The constant is nonzero since \(A\) is
nonlinear. Passing to homogeneous coordinates, \(A\) must itself be the quadric
\begin{equation}\label{eq:8:6}
A=B-\eta h^2,\quad \eta\ne0,\qquad D=\lambda B+h j
\end{equation}
for some real linear form \(j\). For the last identity, \(W=\ker h\cap Q^{\perp_B}\) for generic
\(Q\), and these hyperplanes in \(\ker h\) vary. Otherwise all \(Q\)'s would lie in a fixed
vector space of dimension at most two. Their union is therefore dense in \(\ker h\), proving the
factorization.

The active \(A\) is nondegenerate. In fact if \(B-\eta h^2\) were singular then
\(h B^{-1} h^t=1/\eta\), and its nondegenerate quotient would be \(B|_{\ker h}\). This is
definite by \eqref{eq:8:6}, since it is nondegenerate and proportional to a semidefinite form.
There would be no real smooth piece.

\subsection{The exceptional quadrics}\label{sub:8:5}

In \eqref{eq:8:6}, if \(j\) is proportional to \(h\), reflection preserves the desired tangency
directly. On an ordered \(B\)-chord the determinant of \(A\) is
\[
-L^2+2\eta L h(X)h(P).
\]
Write \(D=\lambda B+c h^2\) as forms, \(c\ne0\). Substitution in \eqref{eq:8:1}, using
\(K_0=\lambda\mathrm{Id}+c B^{-1}h^t h\), gives \(h(Y)=-h(X)\). Since \((P,Y)=-L\), the
determinant is unchanged.

Suppose \(h,j\) are independent. The common kernel \(U_0\) is the eigenspace for \(\lambda\) of
\(K_0\), and is definite. Indeed \(D=\lambda B\) there, and if \(D\) vanished on a nonzero real
member, it would be killed by \(K_0\), contrary to \(\lambda\ne0\). The orthogonal complement in
\(B\) has dimension two and is \(K_0\)-stable. Choose a real three-dimensional section
consisting of that complement and a line in \(U_0\). Both quadrics restrict nondegenerately to
the section, since the omitted directions split off orthogonally in both forms. The restriction
of the contravariant metric in this splitting has rank two or three. Formula \eqref{eq:8:1}
preserves the section.

We spell out the type of the resulting conic. A repeated semisimple eigenvalue on the complement
would give \(K_0\) scalar there, with eigenvalue distinct from \(\lambda\). Then \(B\) there is
proportional to the indefinite split product \(h j\), while \(D\) is semidefinite and has kernel
of dimension at most one. This is impossible. All nonzero eigenvalues are semisimple and real,
since \(K_0\) on the range of the semidefinite contravariant form is represented, in coordinates
with that form diagonal of entries ones and zeros, by a symmetric block.

The only remaining repetition can be a length-two zero Jordan block. In the three-dimensional
section this is the parabolic Euclidean case, since the upper affine two-by-two quadratic part
then has rank one. In the other cases the conics have the transverse pencil of \eqref{eq:8:3}.
The dual of the restricted \(A\) is outside that pencil. Its inverse matrix differs from the
inverse of the restricted \(B\) by a nonzero rank-one form, whereas \(G_U-\nu B^{-1}\) on the
section has rank at least two for every \(\nu\), by the eigenspace dimensions. This also proves
the two restricted quadrics are distinct.

In this section take a generic ordered chord tangent to the restricted \(A\). It is tangent to
\(A\) in the full active space, and its restrictions have distinct \(B\)-intersections. Its
ordered curve is either \((2,2)\) or \((1,1)\), with nonconstant pencil parameter. In the
transverse case \eqref{eq:8:3} gives unbounded contact degrees and no constant entries. In the
parabolic case take \(B=x^2-yt\), \(G_U=\operatorname{diag}(1,1,0)\) in this section, using a
Euclidean similarity and rescaling. Then \(D-B=t(y+t/4)\) and the repeated-direction eigenvalue
\(\lambda\) in \eqref{eq:8:6} on the section is one, the unique nonzero eigenvalue. The factor
\(h\) is proportional either to \(t\) or to \(4y+t\). In the ordinary parameters
\((p,p^2,1),(q,q^2,1)\), the tangency equation therefore gives either \((p-q)^2\) constant or
\[
(1+4p^2)(1+4q^2)=k_0(p-q)^2
\]
for a constant \(k_0\). Subtracting \(4(p-q)^2\) on each side leaves a square on the left. Thus
the ordered components are \((1,1)\) and Section~\ref{sub:8:3} gives unbounded degrees in both
directions and no constant contacts.

Every fixed finite string of advances and their inverses is consequently regular and locally
invertible at the generic point of this ordered curve, also in the ambient product. The active
contact points avoid the finite zeros of \(D\) on the section. Arbitrary passive lifts may be
used. The curve lies in the ordinary preimage of \(T_A\), at points of the chord locus where the
cover is unramified. Some lifted prime above \(T_A\) thus has a two-sided orbit of divisors,
regular at generic points at all steps.

This follows for each finite number of steps from the nonempty open set of regularity meeting
that prime along the chosen curve. Its odd order and \(T^{2n}\)-invariance would force a finite
prime orbit. A return power would then send the chosen curve back into the tangency equation,
and every multiple would do so as well. This contradicts unbounded degrees on the section, since
at those iterates the chord map on the ordered curves has a birational inverse given by the
reverse recurrence and the tangency equation has fixed bidegree \((2,2)\). This rules out the
independent-factor exception and proves assertion 2.

\section{Tangency, the optical equation and interchangeable algebraic mirrors}\label{sec:9}

We prove an algebraic \emph{two-letter} statement in dimension \(d\ge3\). Work in projective
space with the complex bilinear Euclidean metric on the affine chart. Mirrors in this section
are irreducible nonlinear hypersurfaces with smooth real open pieces and irreducible
complexifications. Generic means over the complex numbers. A real patch is used to ensure
nonisotropy and generic diagonalizability, not to require real bitangents. Denote the
tangent-line divisor of a mirror \(A\) by \(T_A\), its intersection sign class by \(\delta_A\),
and the field of lines by \(K\).

For nested strictly convex closed hypersurfaces in dimension at least three, commutation forces
confocality by Glutsyuk~\cite{Commute}. Here the information available is
a condition on the conormal to a family of lines. Flat directions of the
second form allow a second mechanism, the rotations of
Section~\ref{sub:2:3}. We must also keep track of the individual choices of
intersection when changing the order.

\begin{definition}[Interchangeable mirrors]\label{def:interchange}
We call two distinct mirrors interchangeable if the two possible orders of reflection have a
rational bijection of generic marked paths over the initial line, preserving the final oriented
line and the signed action. We also require the following transport of choices. Given a generic
contact on one mirror, the intersections with the other on the two incident lines are in
rational bijection over the marked contact field, with rational inverse. This identifies the
splitting fields and preserves their permutation representations. When the second mirror is a
quadric we identify its two inverse choices consistently under iteration. The constructions
below provide these properties.
\end{definition}

\begin{proposition}[Tangency and interchange]\label{prop:interchange}
Suppose one of the following holds.

\begin{itemize}
\item \(M\) is not a quadric, and a real square class \(f\) containing \(T_A\) in its odd
support agrees on the marked \(M\)-incidence with a class from the reflected line field. Every
component of the odd support of \(f\) has rank-one conormal.
\item \(M\) is a quadric distinct from \(A\) and reflection in \(M\) preserves \(T_A\) at both
generic intersections.
\end{itemize}

In the first case \(M=A\) is impossible. In both cases the two mirrors are interchangeable. The
first hypothesis includes the sign of \(A\) and products of quadric determinants containing that
of \(A\).
\end{proposition}

\subsection{Passing to the conormal condition}\label{sub:9:1}

The incidence of a line with one marked point on an irreducible mirror has splitting group
\(S_e\) for its degree \(e\). The two-contact incidence of distinct points is birational to the
product by taking the chord. This gives double transitivity. At a general ordinary tangent the
unique double root gives a transposition. For details on genericity, the family of ordinary
tangent flags is dense and immersive in line space, since the second form of a nonlinear
hypersurface is not identically zero. Its conormal gives the contact point and hyperplane
uniquely, as in Section~\ref{sec:3}. Multiple generic tangencies are therefore impossible.

Lines through a codimension-two component of the singular locus also have rank-one conormal,
evaluated at the intersection with that component and paired with a hyperplane containing its
tangent space and the line. They cannot form the same prime as \(T_A\), since the rank-one
conormal would give different marked points. Smaller strata have codimension at least two among
lines. Off these sets and the tangent lines all roots are smooth transverse and the cover is
unramified. Thus the sign class has the specified conormal property, with \(T_A\) occurring once
modulo two. This argument includes points at infinity.

For \(M\) of degree at least three pullback of square classes to its marked incidence is
injective, since the sheet stabilizer in \(S_e\) contains an odd permutation. If the class on
the reflected side in the first hypothesis is not assumed real, uniqueness and conjugation make
it real. By Section~\ref{sec:6} it equals \(f\). The reduced section of the full support is a
polynomial integral, by the generic pencil argument there. This integral cannot contain \(T_M\).
For rank at least two this follows from the third-order contact test and the graph rigidity
there. For rank one with a nonplanar dual curve use the bitangent test.

In the rank-one planar dual quotient use the active fiber argument of that section. An integral
divisible by the active tangent divisor would vanish on every generic fiber at fixed passive
data. In the Euclidean case tangents of arbitrary speed exist and moving the base point along
one realizes every value of the extra coordinate \(\tau\), if present. In the spherical case a
tangent great circle realizes any positive definite Gram data by choosing spanning vectors in
its plane. This would give the zero polynomial. The same argument excludes any factor which is
an active tangent divisor in that quotient. In particular \(M=A\) is impossible.

Consequently at a generic line of \(T_A\), marked by any generic intersection with \(M\), the
reflected tangency family has rank-one conormal. Indeed the incoming divisor is unramified
there, and reflection on the marked incidence is an involution over the marked position. On a
generic pencil the target prime belongs to the given support, and a generic non-tangent
direction remains non-tangent at the marked point. In the second hypothesis this conclusion
holds directly.

\subsection{The optical equation}\label{sub:9:2}

Let \(P\in M\) and \(Q\in A\) be the respective reflection and tangency positions. Write \(n\)
for a local unit normal to \(M\), \(m\) for a normal to \(A\), and \(S=dn\) on the tangent space
of \(M\). At generic choices these are nonisotropic normals and \(S\) is diagonalizable with
nondegenerate image, by restriction to real generic positions. Write \(P=0\) temporarily, and
use the chart of directions \(u=(v,1)\) relative to \(n\), with \(Q=P+t u\). Put
\(m=(\alpha,b)\), so \(b=-\alpha\cdot v\). Here \(\alpha\ne0\).

For variations \(x\) of \(P\) tangent to \(M\) and \(w\) of the incident direction, the incoming
conormal is \(m\cdot(x+t w)\). Unfold the outgoing line by the fixed reflection at the center of
the calculation. Its direction variation becomes
\[
w+2(v\cdot Sx)n-2Sx .
\]
The outgoing conormal has a nonzero coefficient of direction variation since the incoming one
does and the reflection acts invertibly on the pencil. Hence its marking is away from \(P\),
possibly at infinity, and its unfolded normal is proportional to \(m\) by comparing the
coefficients of \(w\). Comparing the coefficients of \(x\) now gives for some scalar \(\lambda\)
\begin{equation}\label{eq:9:1}
S\big(\alpha+(\alpha\cdot v)v\big)
                 =\lambda\alpha .
\end{equation}
For fixed \(P\) the same \(\alpha\) is normal to the hypersurface of visible tangent directions
in the affine \(v\)-chart.

For clarity this test applies on every relevant incidence component. In dual space put
\(X=M^*,\ Y=A^*\) for the closures of tangent hyperplanes. The fiber of the Gauss map of a
hypersurface at a generic dual point \(x\) is open in the projective flat annihilating the
vector tangent space of the dual cone at \(x\). Differentiating the tangent incidence gives
containment, and equality of dimensions follows from the Gauss rank, equal to the dimension of
the dual. Denote this flat by \(F_x\) for \(M\). Its direction space is the kernel of \(S\).
Similarly use the flat for \(A\).

At generic \(P\) all components of \(Y\cap P^\perp\) have generic \(y\in Y\) as \(P\) varies.
Indeed a proper fixed subvariety of \(Y\) with each fiber in \(M\cap\ker y\) gives smaller total
dimension. Choose \(Q\) in the generic flat over \(y\), with the full available dimension. Each
full component of \((P,Q)\) so obtained has dimension \(2d-3\). The chord has finitely many
possible \(Q\)'s for fixed \(P\) and line since \(P\notin A\). It cannot generically lie in
\(M\), as through a generic \(P\) the directions of such lines have dimension at most \(d-3\) by
quadratic contact. Hence its image has full dimension \(2d-3\) in \(T_A\), giving the generic
tangencies used above. Only these full components with generic \(P\) are needed below.

\subsection{Two symmetry mechanisms}\label{sub:9:3}

Suppose first \(\lambda=0\) on any such component. Then \(z=m-bu\) belongs to the direction
space of \(F_x\), and \(z\cdot m=m^2\ne0\). Thus the hyperplane at \(Q\) cuts that flat
transversely. At such an incidence \(Q\) and the flat parameter \(x\) vary independently. In
fact the equation on \(P\in F_x\) is a transverse linear equation, so projects submersively to
\((x,Q)\). Consequently for generic independent \(x,Q\)
\begin{equation}\label{eq:9:2}
m(Q)\in \operatorname{dir}F_x+\mathbb C(Q-P)
                       \qquad(P\in F_x).
\end{equation}
Once true for one \(P\) in the flat this span condition is independent of the choice.

There is another route to \eqref{eq:9:2} with the names reversed. Suppose \(b=0\) on every
component. Then for general \(P\), every generic \(y\in Y\cap P^\perp\) annihilates \((n(P),0)\)
in homogeneous coordinates. These sections span the cut hyperplane in the linear span of \(Y\).
To see this, the hyperplane section on the normalization of \(Y\) is generically reduced along
every divisor. It avoids containing any fixed singular stratum by genericity of \(P\), and
tangency at a regular point of \(Y\) would put \(P\) on its dual \(A\), which is excluded.

Here duality also follows from the Gauss-flat calculation by varying the contact. A linear form
vanishing on the section divided by the section form has no polar divisor on the normalization,
hence is constant by projectivity and normality. This proves the span assertion. Thus
\((n(P),0)\) is in the span of \(P\) and the annihilator of \(Y\), which is contained in every
contact flat for \(A\). In affine coordinates this gives \eqref{eq:9:2} with names reversed.

Here is why \eqref{eq:9:2} suffices, including for the marked maps. In a real generic flat \(F\)
let \(R_F\) be reflection in the hyperplane tangent to \(M\) along \(F\). The normal in
\eqref{eq:9:2} is perpendicular to all infinitesimal rotations fixing \(F\) pointwise, evaluated
at \(Q\). Hence the entire connected rotation group fixing \(F\) preserves \(A\). For example
its infinitesimal generators preserve the polynomial ideal by tangency on a dense open piece, so
their exponentials preserve it. The normal space to \(F\) has dimension at least two since \(M\)
is nonlinear. The rotation group there is transitive on each real sphere, so the corresponding
full orthogonal group also preserves \(A\), in particular \(R_F\). The identities extend
algebraically.

Reflection at the \(A\)-contact \(Q\) on a line through \(P\in F\) sends the line to one still
meeting \(F\), by \eqref{eq:9:2}. More precisely both lines lie in the affine span of \(Q,F\),
in which \(F\) is a hyperplane. Its new intersection \(P'\) is unique generically. One can also
work projectively. On the family of lines through \(Q\) and points of \(F\) the reflection is an
invertible linear map of directions, so the induced map of \(F\) is projective and bijective. In
particular the new marked point is generically regular with the same tangent hyperplane. The
other order of the two hits uses \(P\) and \(R_F Q\). The affine tangent reflections compose to
the same isometry by conjugation. This proves the action identity and gives both rational
transports of the marked roots, inverse by reversal. The flat and its tangent hyperplane are
determined by a generic contact via the kernel of the second form, without extra field choices.

\subsection{The remaining viewing cones}\label{sub:9:4}

We may suppose no zero eigenvalue case occurs in \eqref{eq:9:1}, and \(b\ne0\) on the component
being considered. First assume \(r=\dim X=\operatorname{rank}S\ge2\). The value \(\lambda\)
cannot be an eigenvalue of \(S\) at generic directions. Otherwise projection onto the
corresponding eigenspace in \eqref{eq:9:1} forces \(v\) orthogonal to that eigenspace. The
direction hypersurface is then a hyperplane through zero, forcing \(\alpha\cdot v=0\). Thus
\[
\alpha=(\alpha\cdot v)(\lambda-S)^{-1}S v,\qquad
              1=v^t(\lambda-S)^{-1}S v .
\]
The derivative of the right side in \(\lambda\) is nonzero, since
\[
\lambda v^t(\lambda-S)^{-2}S v
               = 1+\alpha^2/(\alpha\cdot v)^2
               = m^2/b^2\ne0.
\]
Its partial derivative in \(v\) is proportional to \(\alpha\). Differentiating on the direction
hypersurface therefore shows \(\lambda\) is constant there for fixed \(P\). The direction
hypersurface is an open piece of the resulting irreducible quadric of homogeneous rank \(r+1\).

The tangent hyperplanes \(y\) at the viewed contacts now range over a nondegenerate projective
quadric in the projective tangent space \(\mathbb T_x X\). In coordinates on this space, \(y\)
contains \(F_x\) and has Euclidean normal \(m=\alpha+b n\) with
\(\alpha\in\operatorname{im} S\). The equation is
\begin{equation}\label{eq:9:3}
\lambda\alpha^t S^{-1}\alpha-m^2=0,
\end{equation}
with the inverse on the image. This follows by dualizing the direction cone, or directly from
the two displayed equations. Its image has dimension \(r-1\), as the direction-to-normal map of
a quadric has that rank. It is also a component of \(Y\cap P^\perp\) by the full incidence of
Section~\ref{sub:9:2} and the description of the conormal of the viewed cone. Thus \(\dim Y=r\).
In particular the irreducible nonlinear variety \(Y\) cannot contain \(\mathbb T_x X\).

\subsubsection*{Reduction to a common projective space}

For fixed generic \(x\) vary \(P\) in its contact flat. Equation \eqref{eq:9:3} on the fixed
space \(\mathbb T_x X\) describes a component of the fixed intersection \(Y\cap\mathbb T_x X\).
Only finitely many such components occur, so on a local branch the quadric is fixed. This
equation is normalized at \(y=x\) by its nonzero value \(-n^2\), using the same representative
of \(x\) throughout. Hence the form \(\lambda S^{-1}\) is constant as \(P\) varies, under the
common identification of tangent directions to \(X\) by changes of the unit normal. The normal
changes span the orthogonal complement of the fixed kernel inside the tangent hyperplane of
\(M\).

For completeness, the pairing of the vector second fundamental form of \(X\) with the
homogeneous vector \(P\) is \(-S^{-1}\) in these coordinates. Use local homogeneous
representatives \(x\) with unit normal part. Differentiating \(x_i(P)=0\), where \(x_i\) denotes
the derivative with respect to a parameter of \(X\), gives \(x_{ij}(P)=-x_i(P_j)\) along any
local lifting \(P\) of \(x\). The projected \(P_j\) normal to the contact flat is \(S^{-1}\)
applied to the change in normal. This proves the formula.

Since the representatives of \(P\) over the flat span the annihilator of the tangent space of
the dual cone, the vector second fundamental form has one-dimensional image and a nondegenerate
scalar component. It follows that \(X\) lies in a fixed projective \((r+1)\)-space. Indeed in an
affine graph chart every Hessian of a dependent coordinate is a multiple of one nonsingular
Hessian. Equality of the third mixed derivatives makes each multiplier constant by rank at least
two. Subtraction then gives affine functions. The same space contains \(Y\), since the
incidences used have dominant image in \(Y\).

\subsubsection*{The two quadrics in the common dual space}

In this space take a local homogeneous equation \(F\) for \(X\), of degree one by homogenizing
an affine graph equation. Write \(B_x=F''(x)\) and \(G(y,y)\) for the squared Euclidean normal
of the hyperplane \(y\), restricted to the common space. By \eqref{eq:9:3} and the preceding
pairing calculation the viewed incidence is an open branch of
\begin{equation}\label{eq:9:4}
F'(x)y=0,\qquad c(x) B_x(y,y)-G(y,y)=0,\qquad x\in X,\quad y\in Y,
\end{equation}
where \(c\ne0\) is a local function. Indeed the scalar second form of the hypersurface \(X\)
represents the pairing above up to a nonzero factor, and \(B_x\) on the tangent lift has radical
\(x\). Locally the branch is open already in the incidence \(F'(x)y=0\) on \(X\times Y\). The
incidence is regular in the \(x\) directions because \(B_x(y,\cdot)\) is nonzero for \(y\) not
proportional to \(x\). Equation \eqref{eq:9:3} avoids \(x\).

Projecting \(y\) from \(x\) to the projectivized tangent directions gives dominant directions
\(v\), since the quadric in \eqref{eq:9:3} avoids the center. For fixed \(y\) vary \(x\) in
tangent direction \(w\) satisfying \(B_x(y,w)=0\). Differentiate \eqref{eq:9:4}. Using affine
lifts \(y=v+a x\) and homogeneity, the terms involving \(x\) in the third derivative vanish by
\(B_x(v,w)=0\). Thus with \(C=F'''(x)\) and \(p=d\log c\) on the patch,
\begin{equation}\label{eq:9:5}
C(v,v,w)+p(w) B_x(v,v)=0
            \quad\text{when } B_x(v,w)=0.
\end{equation}
In the graph parameters these are exactly the second and third derivatives of the graph function
up to their common sign, since the affine graph equation is linear in the dependent coordinate.
Equation \eqref{eq:9:5} holds by density for arbitrary generic \(v\) and all such \(w\). The
quadratic vector \(C(v,v,\cdot)+p B_x(v,v)\) is a linear polynomial in \(v\) times
\(B_x(v,\cdot)\). In fact the linear components of the latter are relatively prime as a family,
by nonsingularity and \(r\ge2\), so the common rational multiplier is polynomial. Polarizing and
using symmetry gives
\[
C_{ijk}=-p_i B_{jk}-p_j B_{ik}-p_k B_{ij}.
\]
For example if the multiplier is \(q(v)\), exchanging two indices gives
\((q_i+2p_i)B_{jk}=(q_k+2p_k)B_{ji}\), forcing \(q=-2p\). The graph calculation of
Section~\ref{sec:6} now implies \(X\) is a quadric. It is nondegenerate in this space since its
scalar second form is nonsingular.

Rechoose \(F\) to be a quadratic equation. Its Hessian on tangent lifts again has radical \(x\)
and represents the same scalar second form up to scale. In \eqref{eq:9:4} we now have a constant
Hessian. Variation with fixed \(y\) gives \(dc(w)=0\) when \(w\perp_{B_x}v\) and
\(B_x(v,v)\ne0\), hence \(c\) is constant by \(r\ge2\). Thus \(Y\) too is a quadric, in the
pencil of the dual quadratic equation of \(X\) and the metric form \(G\). It spans the common
space, since already one of the sections spans \(\mathbb T_x X\) and these tangent spaces vary.
It is nondegenerate there by its role as dual of a hypersurface, or by biduality since the dual
of a degenerate quadric in its span has codimension greater than one. We have obtained confocal
quadrics on the common active quotient.

\subsection{A dual curve}\label{sub:9:5}

Suppose \(r=1\) and we have a component with \(b\ne0,\lambda\ne0\). Equation \eqref{eq:9:1} puts
\(\alpha\) in the one-dimensional image of \(S\). Hence \(y\in\mathbb T_x X\). For fixed \(P\) a
direction component with normal parallel to this fixed direction in the \(v\)-chart is an affine
hyperplane. Its dual is a point. The same dimension calculation as in Section~\ref{sub:9:4}
gives \(\dim Y=1\).

For fixed generic \(x\), restrict the vector space spanned by \(Y\) to the flat \(F_x\). If this
restriction has dimension at most one, its kernel has dimension at most two because the
annihilator of \(F_x\) is the vector tangent line of \(X\). The span of \(Y\) has dimension at
least three by nonlinearity. Thus it has dimension three, containing that tangent line for every
generic \(x\). This is the common dual plane case.

Otherwise generic independent \(x,y\) give a varying hyperplane section of \(F_x\). These
sections sweep the flat, and taking \(P\) generic there and \(Q\) in the contact flat of \(y\)
gives a full component of Section~\ref{sub:9:2}. On it \(y\) does not contain \(F_x\). As we
already treated \(\lambda=0\), we must have \(b=0\). For independent \(x,y\) this gives
orthogonality of all the normals on the two mirrors, contradicting the hypothesized component
with \(b\ne0\).

In the common plane case both mirrors descend to one active plane or spherical problem. If \(M\)
is a nonquadric, the polynomial integral containing the active tangent factor is impossible by
Section~\ref{sub:9:1}. For the second hypothesis of the claim, if the active tangent curve of
\(A\) is preserved by the conic reflection, it is vertical for the pencil of
Section~\ref{sub:8:3}. Indeed if nonvertical it has a finite nonempty intersection with a
generic level away from the base. The tangency preservation would give a finite invariant set on
the normalized ordered level. At a generic tangent to \(A\) the intersections with \(M\) vary,
so the advance and inverse are generically regular on the lifted prime components. This
contradicts the infinite-orbit calculation there. Thus the dual of \(A\) is a conic of the same
pencil. The two quadrics are again confocal on the common quotient.

\subsection{Confocal interchange with signs}\label{sub:9:6}

Let \(B_t\) denote the forms of this family on positions, after scaling so that on the common
active quotient
\[
B_t^{-1}=B_0^{-1}+tG .
\]
The inverse is taken on that quotient, with \(G\) the restriction of the ambient contravariant
Euclidean metric to the active dual space. Pull the forms \(B_t\) back to the full space. Then
\(B_t'=-B_t G B_t\) with the ambient \(G\), and \(B_t-B_b=-(t-b)B_t G B_b\). Use affine points
and vectors as homogeneous columns, the last coordinate of a vector being zero.

On an oriented line through \(X\) with unit direction \(u\), put
\[
q_t=(u^t B_t X)^2-(X^t B_t X)(u^t B_t u).
\]
A choice of \(s_t=\sqrt{q_t}\) prescribes the unique generic intersection \(P\) for which
\(u^t B_t P=s_t\). The existence and linear formula follow from the quadratic restriction. Carry
this chosen value unchanged along all reflections in the family. Indeed \(q_t\) is invariant. To
check this, take a \(B_b\)-contact \(P\), \(n=B_bP\), \(C=B_t\), \(a=t-b\). Then \(CP=n-a CGn\),
\(P^t CP=-a P^t CGn\), and
\[
(CP P^t C-(P^t CP)C)Gn=(P^t CGn)n.
\]
Thus the quadratic form of \(q_t\) is unchanged by reflection of \(u\) in the hyperplane of
normal \(n\). Each choice carried unchanged for another step on the same quadric uses the
opposite contact since the scalar pairing with the normal reverses sign. The maps with the two
choices are inverse.

We prove commutation including the chosen signs. On unit lines use \(\omega=d(u\cdot dX)\),
writing the primitive at any selected point of the line. Translation of the selected point by
\(l u\) adds \(dl\). This is nondegenerate, for instance by using the perpendicular base point
as a cotangent variable on the direction sphere. Each fixed reflection map \(F_t\) preserves
\(\omega\) by computing both primitives at the contact. Now let \(t\) vary. On the joint space
of lines and the parameter, evaluate both primitives at \(P=P(t)\). The contact equation gives
\[
2(B_tP)^t dP=((B_tP)^t G (B_tP))\,dt.
\]
Consequently \((u'-u)\cdot dP=-s_t\,dt\). Taking the differential and evaluating on a parameter
derivative and a line variation gives
\[
\omega(\partial_t F_t, dF_t\,\cdot)=d_{\mathrm{line}}s_t .
\]
All formulas are local on regular branches. Since the value \(s_t\) is carried to the output
sheet, \(F_t\) satisfies the time-dependent Hamiltonian equation with that value as Hamiltonian,
in the convention of the last display. Every fixed \(F_b\) preserves this equation, by
symplecticity and the invariant \(q_t\), using the transported sign at each point. Thus
\(F_bF_t\) and \(F_tF_b\) solve the same equation in \(t\) for a fixed initial state and
matching carried signs. They agree at \(t=b\), since there the moving map is either the fixed
map or its inverse.

Uniqueness gives equality locally for both signs near \(b\). These algebraic identities extend
to all distinct nondegenerate parameters at generic incident lines. Explicitly one can continue
both values of \(s_t\) on the algebraic double cover of the parameter line for a fixed generic
incident line, starting with both values near \(b\), since every component meets this
neighborhood. All denominators for the two given distinct quadrics are nonzero generically by
the transverse single-contact formulas and the independence of their discriminants.

The transport of roots is rational without a unit vector. In the linear contact equation the
unit direction may be replaced by any rational vector along the line, with \(s_t\) evaluated in
that same scale and carried using the reflection matrices. Reversal gives the inverse
bijections. In the symmetry case of Section~\ref{sub:9:3}, moving the other mirror across a
quadric likewise transports the two possible roots bijectively. Repeating a quadric contact
immediately reverses it, while taking the other root continues the advance. The transport in the
reverse direction is inverse, so this distinction is preserved also for runs of repetitions.

Finally the two confocal orders have equal action. They give the same map on oriented lines, so
their action difference is constant by the closed-word differentiation of Section~\ref{sec:1}.
Both sets of contacts are rational in the field of the two independently marked intersections on
the initial unoriented line. This is the biquadratic extension by \(d_{B_b},d_{B_t}\). The unit
direction is not rational there. Its class has the prime of lines of isotropic direction in its
support, different from each tangent prime since a generic tangent is nonisotropic. The
direction prime is reduced by using an affine direction chart. In the plane, where this
construction applies as well, there are two such primes and the same obstruction. A nonzero
constant difference would recover the unit direction by propagating a rational vector, as in
Section~\ref{sec:1}. This proves equality of the actions and completes the claim.

\section{Local sign tests at an ordinary flex}\label{sec:10}

\begin{proposition}[The cubic and quartic sign tests]\label{prop:sign}
Let \(M\) be a real algebraic mirror, irreducible over the complex numbers with a smooth real
piece. Write \(K\) for the field of lines, \(P,Q\) for distinct intersections, \(R_P\) for
reflection at \(P\), and \(\delta\) for the sign class of the intersection polynomial. Then
\[
\begin{array}{ll}
 \deg M=3: & [N_{K(P)/K}\delta(R_P L)]\ne0,\\
 \deg M=4: & [\delta(L)\delta(R_P L)\delta(R_Q L)]\ne0
                                      \quad\text{in } K(P,Q).
\end{array}
\]
\end{proposition}
As usual brackets denote classes modulo squares. Section~\ref{sec:11} will supply the contacts
or the alternatives that finish these tests. We work in characteristic zero.

\subsection{An ordinary triple contact}\label{sub:10:1}

Suppose a line has contact exactly three at an ordinary smooth position with nonisotropic mirror
normal. In degree four its one remaining intersection is simple. Use the curve in the slice of
the line and the normal, as in the third-order calculation of Section~\ref{sec:6}. More
precisely use the chosen direction as the first tangential coordinate axis, and take all
remaining tangential coordinates zero on the input slice. The ambient transverse parameters of
lines are still available. After constant scaling of the normal variable the restricted mirror
graph is \(y=t^3+O(t^4)\). Scale the normal slope and intercept as
\(\epsilon^2 a,\epsilon^3 b\). The three contacts have first coordinates
\(\epsilon t_i+O(\epsilon^2)\), where
\[
t_i^3-a t_i-b=0
\]
and \(a,b\) are generic. The local sign class is the discriminant of the Weierstrass cubic up to
a unit and a square. It has initial term \(4a^3-27b^2\) up to nonzero constant, at weight six.
This follows by multiplying the squared differences of the three roots. The remaining simple
sheet, if any, contributes no sign.

At the contact with scaled coordinate \(t\), reflection gives the leading slope \(6t^2-a\) and
intercept \(t^3-(6t^2-a)t\) in scaled coordinates. Additional tangential slopes and intercepts
are respectively \(O(\epsilon^3)\) and \(O(\epsilon^4)\), leaving the leading cubic unchanged,
as is seen by substituting them at coordinates of order \(\epsilon\). The vector representing
the incident line may be isotropic. Only the following regularity is needed. The normal is
nonisotropic and the affine first direction coordinate is nonzero, which suffices. The reflected
discriminant to leading order, after removing the weight, is
\begin{equation}\label{eq:10:1}
(3t^2-a)^2(21t^2-4a).
\end{equation}
The same local test works at an immersive branch of an algebraic plane curve even if there is a
further simple intersection on a different branch at the same point. Use the normalization and
take the discriminant of the local three-sheet factor. The single extra sheet is unramified.
Factors measuring equality of positions of two different sheets enter the polynomial
discriminant only as squares. It also works for the projective model of a sphere, with real
contact and ordinary tangency. Use a projective affine chart with regular spherical metric at
that point, so great circles are lines. Reflection on slopes at the marked point fixes the
tangent slope with derivative \(-1\) since it is a nontrivial projective involution. This gives
the same leading formula.

We detail how to use the local tests for global square classes. On a small complex neighborhood
one may replace representatives by the local discriminants times units, up to squares in the
meromorphic field. This follows from the local normalized intersection cover, or by taking its
bases and changing the discriminant by the square of the basis determinant. For a norm,
functions on each local sheet multiply to the local norm, so the replacement again costs only a
square. A holomorphic function which is a square in the meromorphic field of a smooth chart has
a holomorphic square root there locally, by integral closedness.

One can thus restrict it to the indicated slice, and a nonzero initial weighted form must be a
square. The local marked charts used below are smooth. The ordered pair of a split cubic cluster
can for instance be parametrized by the two positions along the line and the remaining line
parameters, obtaining slope by the divided difference of the graph and intercept by incidence.
These substitutions record generic distinct contacts, so the global meromorphic identities apply
before restriction.

For the cubic multiply \eqref{eq:10:1} over all three roots. Apart from squares and a constant
the initial form is
\[
9261 b^2-1156 a^3 .
\]
Indeed this is the resultant of \(t^3-at-b\) and \(21t^2-4a\). Its simple zeros make a square
impossible.

For the quartic use two of the three near contacts with coordinates \(\epsilon p,\epsilon q\).
Then \(a=p^2+pq+q^2\), the third root being \(-p-q\). The initial incoming discriminant is a
square, and the two residual factors in \eqref{eq:10:1} have product
\[
(17p^2-4pq-4q^2)(17q^2-4pq-4p^2).
\]
Each splits into two distinct linear factors and they have no factor in common. The initial form
is therefore nonsquare. This proves both tests in the regular reflection chart.

\subsection{A real projective flex of a Euclidean curve}\label{sub:10:2}

The preceding test also works when the curve has a real immersive flex on the line at infinity
whose tangent is a different line. In fact the tangent is then an ordinary affine line with real
nonisotropic normal. Its reflection extends to a regular projective map. On the pencil at the
infinity point it acts as a nontrivial involution fixing the tangent. In coordinates where this
tangent is horizontal it simply reflects the offsets of parallel lines. In a chart centered at
the point, the derivative on the pencil at the tangent is again \(-1\). For a moving contact,
the pencil map is regular in the contact and the slope there. Expanding at the fixed tangent
slope gives the same leading calculation \eqref{eq:10:1}.

It remains to handle a real ordinary flex whose tangent \emph{is} the line at infinity. Here the
tangent involution need not extend regularly. After a real Euclidean similarity take the flex to
be \([1:0:0]\) in homogeneous coordinates \([X:Y:Z]\), and write \(s=Y/X,\ z=Z/X\). The
immersive branch is
\[
z=f(s)=s^3+O(s^4).
\]
A signed uniform scaling of the two affine coordinates normalizes the leading coefficient. The
line \(z=a_0s+b_0\) has affine equation \(b_0 X+a_0 Y=1\). At \(s=\epsilon t+O(\epsilon^2)\) its
incident normal and the tangent-line normal in that convention are
\[
l=(\epsilon^3 b,\epsilon^2 a)+ (O(\epsilon^4),O(\epsilon^3)),\qquad
n=(f-s f',f')=(-2\epsilon^3t^3,3\epsilon^2t^2)
                             +(O(\epsilon^4),O(\epsilon^3)).
\]
Here \(b=t^3-at\) as before. Reflecting the line with normal \(l\) about the line with normal
\(n\), both equations having right side 1, gives the new normal
\[
\frac{l-2\rho n}{1-2\rho},
     \qquad \rho=\frac{l\cdot n}{n\cdot n}.
\]
This follows by substituting the affine reflection into the line equation. The generic leading
value of \(\rho\) is \(a/(3t^2)\). Thus the new slope and intercept at their respective weights
are
\[
a'=\frac{3a t^2}{2a-3t^2},\qquad b'=t^3-a't.
\]
Both lines tend to the same central line. Consequently the same local normalized discriminant
calculation applies, now in the Laurent field in \(\epsilon\). For arbitrary \(a'\),
\[
4(a')^3-27(t^3-a't)^2=(3t^2-a')^2(4a'-3t^2).
\]
The last factor for the displayed reflection becomes
\begin{equation}\label{eq:10:2}
3t^2\frac{2a+3t^2}{2a-3t^2}.
\end{equation}
This time a local holomorphic square root across the pole of the reflection is not needed. A
global square gives a Laurent square upon substituting independent line variables
\((\epsilon^2 a,\epsilon^3 b)\) in the cubic norm, or independent local branch parameters
\((\epsilon p,\epsilon q)\) on the ordered quartic pair. These are injective substitutions. In
the latter case the two positions are independent generic points on the normalization, as
follows also by expanding in their separate local parameters before scaling.

In either case, in the normalized local discriminant every discarded unit has the same nonzero
constant term at the central line. Dividing by the discarded squares does not affect the square
test. For the cubic the product of the discarded squares over the three permuted roots is itself
a square in the line Laurent field, by taking the product of their equivariant square roots
given by the discriminant change of basis. Equivalently use the same basis change over the local
marked algebra and take its norm. For the quartic both reflected lines are already defined over
the ordered pair Laurent field.

For the cubic the norm of \(U t^2+V a\) over \(t^3-at-b\) equals
\[
U^3 b^2+V(U+V)^2a^3 ,
\]
by the determinant of multiplication in the basis \(1,t,t^2\). Thus \eqref{eq:10:2} has product
over the three roots equal, up to squares and a nonzero scalar, to
\[
(27b^2+50a^3)(2a^3-27b^2).
\]
The two relatively prime square-free factors rule out a square. For the quartic,
\(a=p^2+pq+q^2\) as before. The residual product up to squares consists of the four binary
quadratic factors
\[
2a+3p^2,\quad 2a+3q^2,\quad
2a-3p^2,\quad 2a-3q^2 .
\]
The first two have negative discriminant and the other two positive. Within each pair a common
zero would require \(p^2=q^2\), which does not give a projective zero. Thus all four factors
have simple, pairwise disjoint roots over the complex numbers. This again excludes a square. The
local tests now cover every real immersive branch with contact exactly three, in both plane
metrics and including infinity.

\section{Completing the cubic and quartic tests in all dimensions}\label{sec:11}

We complete the two nonsquareness assertions of Section~\ref{sec:10}. For an algebraic mirror in
dimension at least three start with the following rank reduction. A plane curve can be taken
directly to Section~\ref{sub:11:2}.

\subsection{Rank and bitangencies}\label{sub:11:1}

If the generic rank of the second form is at least two, the graph argument in
Section~\ref{sec:6} gives an ordinary triple contact. In fact otherwise the third derivative
cubic vanishes on the entire quadratic cone of asymptotic directions, forcing a quadric.

In rank one the dual variety is a curve. If it spans at least a projective three-space, the
bitangent construction of Section~\ref{sec:6} gives a line with two distinct ordinary tangent
contacts with nonisotropic nonorthogonal normals. It cannot be contained in the mirror because
the contacts are ordinary. This already excludes degree three. In degree four the two double
roots exhaust the intersections. Write \(x,y\) for local equations of the two transverse tangent
hypersurfaces. The sign class near the line is \(xy\) up to a unit and squares.

Mark one contact on each fold, so \(x=a^2,y=b^2\) are local parameters pulled back to the two
marked sheets, with the other parameters along the bitangent locus unchanged. At reflection on
the first fold, as computed in Section~\ref{sec:6}, the first equation has leading term \(a^2\),
while the second becomes \(b^2+C a+O(a^2,ab)\), \(C\ne0\). The orders interchange at the other
fold with another nonzero coefficient. Thus the product in the quartic claim has initial term a
nonzero constant times \(a^5 b^5\). This proves the required nonsquareness.

If the dual rank-one curve lies in a projective plane the mirror descends to a Euclidean plane
curve or a projective curve on the sphere, as in Section~\ref{sec:6}. Its degree is unchanged.
The line field is purely transcendental over the active plane line field, since a generic full
line is the graph of an arbitrary linear map from its projected two-space to the kernel. Its
intersections correspond exactly to those of the active line with the active curve, and
reflection projects to the indicated active reflection. Thus the sign classes, norms and marked
tests are pulled back from the active fields. It remains to treat a real irreducible projective
plane curve, with the Euclidean or the spherical reflection law. The test at a flex in
Section~\ref{sec:10} is valid in either case.

\subsection{Plane cubics}\label{sub:11:2}

Every irreducible real cubic has a real ordinary smooth flex. In the smooth case there are nine
distinct flexes on the complexification, by the genus-one group law. Indeed \(3P\) must be
linearly equivalent to the hyperplane divisor and multiplication by three on the complex torus
has nine preimages of each value. Conversely a section with this divisor is cut out by a line
since the three coordinate sections already span the degree-three linear system. Conjugation
fixes at least one member of an odd set. Contact is exactly three by degree.

For singular cubics use the following projective normal forms only to count flexes. Write
\(P(t)\) for the residual parameter of the tangent at \(t\), and \(k\) for the degree of the
dual. A singular irreducible cubic is rational by projection from the double point. For a node,
put its two preimages at \(0,\infty\). The two line sections through the node span \(t,t^2\),
and the third can be normalized to \(1+t^3\). For a cusp put its preimage at infinity. The two
sections through the cusp span \(1,t\), and the third can be normalized to \(t^3\) by
translating the parameter. The respective tangent residual maps are
\begin{equation}\label{eq:11:1}
\begin{array}{c|c|c}
    \text{parametrization}& P(t)\text{ as parameter}& k\\ \hline
     (1+t^3,t,t^2) &-1/t^2 &4\\
     (1,t,t^3)&-2t &3 .
\end{array}
\end{equation}
These formulas follow from the product or sum of the three roots of a line section. In the nodal
case the three solutions of \(t^3=-1\) are the smooth flexes. In the cuspidal case the unique
smooth flex is \(t=0\). Again at least one is real by conjugation. This proves the cubic test by
Section~\ref{sec:10}.

\subsection{Plane quartics}\label{sub:11:3}

Suppose for contradiction that the ordered quartic class in Section~\ref{sec:10} is a square.
Use the normalization \(X\) of the complexified quartic with its real structure. Every
occurrence of a parameter refers to a point of this normalization. Here the letter \(d\) denotes
curve degree. We record the ramification facts for a general degree \(d\), here used for
\(d=4\).

The tangent map \(t\mapsto L_t\) from \(X\) to the dual curve is birational. Indeed,
differentiating the incidence with \(t\) recovers the point as the intersection of \(L_t\) with
its first variation at a general parameter. In characteristic zero the tangent varies with
nonzero derivative generically for a nonlinear curve. This also gives ordinary contact order two
and no second tangency for a general tangent. Write \(k\) for the degree of the dual. With
\(g_X\) the genus and \(m_t\) the branch multiplicities,
\[
k=2d+2g_X-2-\sum_t(m_t-1).
\]
In local trivializations the three entries of \(X(t)\times dX(t)\) are sections of the square of
the plane hyperplane bundle tensored with the canonical bundle. Their common order at \(t\) is
\(m_t-1\), as seen by taking one position coordinate equal to 1. Removing the common divisor
proves the formula.

The odd divisors of \(\delta\) consist of the dual curve and those pencils through singular
points for which the sum of \(m_t-1\) over the branches there is odd. Indeed, a simple tangency
interchanges two sheets. At a generic line through a singular point each branch has local degree
\(m_t\), by varying the intercept transversely in a nontangent direction. Its cycle has sign
\((-1)^{m_t-1}\). Off these loci the normalized intersections remain distinct and simple. This
argument works at infinity in a projective chart. The sign of local monodromy detects precisely
odd valuation of a discriminant square class, as is seen by continuing its square root.

At a generic tangent \(L_t\) the two residual intersections \(P,Q\) are simple, and the ordered
pair is unramified over the line plane. Since \(\delta(L)\) has odd order, exactly one of
\(\delta(R_P L),\delta(R_Q L)\) has odd order there. Consequently the residual pair splits into
rationally distinguished maps \(P(t),Q(t)\) on \(X\), choosing the first as the odd one. Without
splitting, the two labels would be conjugate over the generic tangent and have the same parity.
The maps are defined over the reals because the reflection law is real and the parity
distinction survives conjugation. The pencil involution is regular at a general position for
either metric. Neither map is constant since the tangents are not a pencil. Their degrees
satisfy
\begin{equation}\label{eq:11:2}
p+q=k-2 .
\end{equation}
Indeed at a general point of \(M\) the pencil through it meets the dual in the tangent with
multiplicity two and all the other intersections are simple. Those other tangents are counted by
the two maps.

First exclude odd singular pencils. At a singularity of multiplicity two with one nonimmersed
branch the odd pencil has two residual points. These are conjugate under the connected
degree-two projection from the singularity on the normalization. Both are unramified at the
generic member of the pencil. The same parity argument would distinguish them, an impossibility.
At a point of multiplicity three an odd pencil requires a branch of multiplicity two and another
of multiplicity one. Projection from this point is birational and the normalization is rational.
Send the two preimages to \(0,\infty\), respectively. The two sections through the point span
\(t^2,t^3\), and a third section can be written \(1+b t+t^4\) after adding the first two,
scaling and changing the scale of \(t\). A tangent at \(t\) cuts residual parameters \(u\)
satisfying
\[
t^3 u^2+(b t+2)u+t=0 .
\]
The discriminant is \(-(2t^2-bt-2)(2t^2+bt+2)\). The factors are coprime since their sum is
\(4t^2\) and neither vanishes at zero. Their discriminants \(b^2+16,b^2-16\) cannot both vanish.
This contradicts splitting. These exhaust the odd singular pencils.

A unibranch triple point must be real since the joining line of two triple points would violate
Bézout. Projection from it is birational. Send its preimage to infinity on the real parameter
line. The two linear sections through the point give the span of \(1,t\) as polynomials of
degree at most four. Thus the curve can be written projectively as \((1,t,f_4(t))\) with real
polynomial of degree four. At large real \(t\), divide the tangent equation by the square of its
double root and scale the residual parameter by \(t\). The limiting equation after normalization
is \(z^2+2z+3=0\). The roots are nonreal, contradicting the two real rational maps.

All remaining branches are immersive. Thus \(p+q=4+2g_X\). If \(g_X\ge2\), Riemann--Hurwitz
forces \(p=q=1\), impossible. If \(g_X=1\), each real nonconstant self-map has square degree.
Indeed choose a real origin and write the map on the complex torus as a translation followed by
a complex scalar preserving the lattice. This follows by lifting and using periodicity of the
derivative. Commutation with the real structure forces the scalar to be real by considering its
action on the real tangent line. A real scalar preserving a lattice is an integer. The sum of
two positive squares cannot be six.

Finally let \(g_X=0\). For a fixed point of either residual map the tangent has at least triple
contact at the immersive parameter, since two roots already occur there. At ordinary triple
contact the residual multiplier is \(-2\). At fourth-order contact the two multipliers are
\(-1\pm i\sqrt2\). Indeed after moving to affine graph coordinates with leading term \(x^j\) at
the fixed point, the leading equation for the multiplier \(z\) is the quotient of
\(z^j-1-j(z-1)\) by \((z-1)^2\), for \(j=3,4\). In particular every multiplier has absolute
value greater than one.

A degree-one map is impossible, since a nonidentity Möbius map either has reciprocal fixed-point
multipliers or a single fixed point of multiplier one. The identity is impossible by generic
distinctness. Hence \(p=q=2\). A real degree-two self-map of the projective line has a real
fixed point by its homogeneous cubic fixed-point equation. Here \(X\) is the real projective
line since it has a smooth real point and genus zero. The multiplier at this point must be real,
ruling out fourth-order contact. We get a real ordinary triple contact and the quartic
contradiction of Section~\ref{sec:10}. This finishes the tests.

\section{Induction on algebraic paths}\label{sec:12}

\begin{theorem}[Algebraic paths]\label{thm:algebraic}
In a regular word of real algebraic hypersurface reflections acting identically on oriented
Euclidean lines, the signed length is zero. One may specify different local mirrors at every
hit. There is no convexity or generic-position hypothesis on the mirrors. As throughout, fields
are complex, and real means that the irreducible complex hypersurfaces have smooth real open
pieces. The generic line used to compute fields does not impose an extra hypothesis on an
identity of formal line maps, whose initial line already varies freely.
\end{theorem}

We first give the argument in \(d\ge3\). Section~\ref{sec:13} includes the substitutions for
\(d=2\). We use the two algebraic descent arguments of Section~\ref{sub:5:3}, together with
Section~\ref{sec:6}, Section~\ref{sec:8}, Section~\ref{sec:9} and Section~\ref{sec:11}. The
central difference from the plane is that different mirrors can commute even when neither is a
quadric. Accordingly we use one letter per nonquadric and one letter per \emph{power of a single
quadric}, allowing changes of order where the geometric interchange has been proved.

\subsection{Words and their fields}\label{sub:12:1}

A mirror \(A\) has sign class \(\delta_A\). On a quadric this is the determinant class \(d_A\).
Distinct mirrors have independent sign classes on the line field \(K\), since each has its own
tangent prime and all remaining possible odd primes are lines through a fixed codimension-two
variety. These descriptions and the splitting group \(S_e\) for degree \(e\) are explained in
Section~\ref{sec:9}. In particular the splitting fields at one line of two distinct mirrors are
linearly disjoint. A common nontrivial quotient of their symmetric groups would yield a common
quadratic subextension, by the normal subgroups of symmetric groups, including the cases of
degrees two, three and four.

Move hyperplane reflections to the end as fixed Euclidean isometries, conjugating later mirrors
and keeping the signed action as in Section~\ref{sub:5:2}. Take interchangeability to be the
symmetric relation on \emph{distinct} mirrors provided by the geometric constructions in
Section~\ref{sec:9}. No classification of arbitrary functional identities is assumed. At a
common cut these constructions identify the marked choices of one mirror across the other,
rationally and invertibly. Thus their sign classes agree at the two sides of the other marked
reflection. This follows either from identification of the roots or by taking the sign character
of the identified splitting fields. In particular a quadric character travels across any
interchangeable letter. All these assertions concern arbitrary generic choices. Indeed for two
different mirrors at a common cut the two-sheet or single-root choices are disjoint over that
cut by the preceding paragraph.

For a quadric use the ordered-point cover of Section~\ref{sec:8}. Consecutive ordinary
reflections on it either cancel at the same contact or advance to the other contact. After
cancellation, a run gives a nonzero power \(T^n\), with the initial ordering prescribing the
choice. Its field over either bounding line is the single quadratic intersection field. We keep
the actual list of contacts in the field, including the first and last. A power can be
interchanged with another letter by moving one constituent at a time. This preserves the
distinction between cancellation and advance by the inverse property of the transported choices.
Indeed, undoing a single reflection uses the same marked contact and reverses the transport. An
alternative continuation must therefore still be the alternative. Equivalently, in each
commuting square, adjacent edges reversed at a vertex give the inverse bijection on the other
two choices. The geometric formulas of Section~\ref{sec:9} have this property in both
directions.

A word is reduced when no order obtained by interchanging consecutive interchangeable letters
permits merger of two powers of one quadric or cancellation of two equal contacts on the same
mirror. Merger includes deleting a resulting zero power. Choose a reduced word by repeatedly
applying any available reduction, allowing the interchanges needed to apply it. The number of
letters drops at each reduction. Only the interchanges and reductions already justified are
used. In particular no uniqueness of a reduced representative is needed. They preserve the
oriented line transformation and action. A consecutive interval of a reduced word in any such
order is reduced. We work at the generic center of the real formal family, where the fields and
regular identities apply. All rationally transported contacts remain real at the level of real
formal fractions. Every bounding line remains a free variable by local reversibility of the
reflected branches.

For a word \(W\), write \(E_W\) for the field generated by the input unoriented line and all
marked contacts, without directions of chosen unit length. One may work from either end.
Interchanges preserve the field over the two external lines by the rational bijections. An empty
word has the line field alone. A label is \emph{available at the front} if some occurrence can
be brought first by interchanges. This means that it is interchangeable with every letter
preceding that occurrence. Equal labels never count as interchangeable.

In fact the relative order of any two noninterchangeable occurrences is fixed, while a letter
permitted past all its predecessors can just be moved left. The available labels are distinct
and pairwise interchangeable. Any chosen subset can be placed first in any order. Write \(V(W)\)
for the span in the initial line field of the determinant classes of the available quadrics. In
writing \(V(W)(L)\) or \(\delta_A(L)\) at another cut we mean the same functions on the
specified line variable.

\subsection{Induction statements}\label{sub:12:2}

\begin{proposition}[Splitting fields and square-class kernels]\label{prop:kernels}
The following assertions hold simultaneously for reduced algebraic words of every length, in
both directions. All kernels are kernels on square classes.

\begin{enumerate}
\item \textup{\textbf{Adjoining the first letter.}} For \(W=M U\) the choices of the first
contact over \(E_U\) have full symmetric splitting group \(S_e\), \(e=\deg M\), unless \(M\)
itself is available at the front of \(U\). In that case it is a nonquadric and the residual
polynomial has full group \(S_{e-1}\). In each case the field adjoined is one sheet. For a power
use its first contact from the side of the given cut.
\item \textup{\textbf{Opposite ends.}} In \(A I C\) the splitting fields of the two end choices
over \(E_I\) are linearly disjoint except if \(A=C\) and every letter of \(I\) is
interchangeable with \(A\).
\item \textup{\textbf{Marked kernel.}} In \(W=M U\) for a nonquadric \(M\), let \(L_0,L_1\) be
its incoming and outgoing lines, \(P\) its marked contact, and \(H=K_{L_1}(P)=K_{L_0}(P)\). Its
kernel to \(E_W\) has the following description.
\begin{itemize}
\item If \(M\) is unavailable at the front of \(U\), it equals \(V(U)(L_1)\).
\item Otherwise bring \(U\) to the order \(M R\), and write \(Q\) for this next contact. For
\(e=3\) the kernel is \(V(U)(L_1)+\langle\delta_M(L_1)\rangle\).
\item For \(e\ge4\) with this repetition, the kernel contains \(V(U)(L_1)\). Every other class
in it is of the form
\begin{equation}\label{eq:12:7}
\delta_M(L_1)+\beta(L_0),\quad
   0\ne\beta\in V(R).
\end{equation}
This last possibility requires that \(M\) be unavailable at the front of \(R\). Only an upper
bound on these exceptions is asserted.
\end{itemize}
\item \textup{\textbf{Line kernel.}} The kernel of the initial line field in \(E_W\) is
precisely \(V(W)\).
\end{enumerate}
\end{proposition}

For a single letter these are the individual computations. The two distinct end choices at an
empty interval satisfy assertion 2 by the independent signs. Two equal neighboring nonquadrics
have distinct marked roots, with residual splitting group \(S_{e-1}\). For a fixed longer
length, prove assertion 2 first using the claims at smaller lengths. Assertion 1 then follows by
base change. Indeed, if the exceptional pair of ends in assertion 2 occurs, bring the other end
next to the first by transporting its roots through the interval. The individual splitting group
over the interval is full by shorter assertion 1, and marking one root leaves precisely the
residual symmetric group. Otherwise assertion 2 gives no loss from adding the opposite end. The
residual condition when already present in the middle is exactly the same as for the shorter
word. After this prove assertions 3 and 4. We give two tools for this induction before carrying
out its steps.

\subsubsection*{Base fields for the descent arguments}

With \(M\) unavailable in \(U\), keep the splitting field for the first \(M\) over the cut
\(L_1\), and build \(E_U\) from that cut by adjoining its letters successively. For every added
letter the splitting field at that end stays full, including the correct residual group, after
base change by the retained splitting field. This follows from assertion 2 on the interval
ending with the letter being added. Its exception cannot occur because there is no accessible
repetition of \(M\).

Thus the retained splitting field is disjoint from the tower and the tower has unchanged groups
over it. One can equally start after an already marked initial set of letters of \(U\). If \(M\)
is available, start instead over \(K_{L_1}(Q)\) after bringing \(Q\) next to \(P\), keeping the
residual splitting field. Then the intervening \(Q\) prevents the exception of assertion 2 at
every later step. These are precisely the hypotheses of the one-sheet argument in
Section~\ref{sub:5:3}, when the retained group has degree at least three.

For two distinct sheets use the diagonal valuation of
Section~\ref{sub:5:3}. A class from either incident line has even order
there by simple ramification and reflection. The only possible exception
to descent has degree four. Proposition~\ref{prop:sign} excludes it for
the self-reflected sign, even after adding a base class.

\subsubsection*{A residual cubic calculation}

Assume the initial contacts \(P,Q\) repeat a cubic \(M\), and write \(W=M M R\), \(U=M R\), with
cuts \(L_0,L_1,L_2\) before, between and after these contacts. Assume assertions 1 and 2 through
length \(|W|\) and the other assertions for shorter lengths. If
\[
a(P) b=w^2\quad\text{in }E_U(P),\qquad
a(P)\in K_{L_1}(P)^*,\qquad b\in E_R^* ,
\]
then \([a(P)]\) comes from \(K_{L_1}\).

Indeed the two residual choices of \(P\) are conjugate over \(E_U\), and
\[
u(Q)=N_{K_{L_1}(P)/K_{L_1}}(a)/a(Q)
\]
is a square in \(E_U\) by taking their norm. The norm of \(u(Q)\) to \(K_{L_1}\) is a square. If
\(M\) is available in \(R\), the shorter marked kernel gives for \([u]\) just \(V(R)(L_2)\) plus
a possible \(\delta_M(L_2)\). Every quadric in this span is interchangeable with \(M\), allowing
the span to be written at \(L_1\) instead. Its norm to that line field is itself since the
degree is three. The norm of \(\delta_M(L_2)\) is nonzero by Section~\ref{sec:11} and has no odd
component at any of those commuting quadric tangencies.

Here are details of the latter support assertion. At the generic tangent prime of such a quadric
\(C\), the three marked cubic contacts are transverse, regular and have nonisotropic normals.
Indeed \(T_C\) is neither \(T_M\) nor a prime of lines through a fixed codimension-two locus.
Each prime above it is therefore on the ordinary marked incidence. It dominates the marked
position variety, since at a fixed position the direction condition is a proper quadratic unless
the position is in the vertex of \(C\), of codimension at least three in the ambient space. The
reflected prime is still over the general marked position.

Its projection cannot be contracted into lines contained in \(M\), by the direction dimension
bound of Section~\ref{sub:6:1}. The same reasoning excludes contraction into singular-only
incidences, since a line with finitely many intersections has finite choices of marked smooth
positions. The reflected image is a divisor, and \(d_C\) has odd order there by transport of the
sign through \(M\). It must be \(T_C\) itself. Hence \(\delta_M\) on the reflected side has zero
parity along it, proving the assertion. It follows that \([u]=0\) already in the one-sheet field
of \(Q\) when there is this further repetition.

If \(M\) is unavailable in \(R\), only \([u]=\beta(L_2)\), \(\beta\in V(R)\), is possible by
shorter assertion 3. For \(\beta\ne0\) move all the available quadrics of \(R\) to its front.
Their joint field \(K'\) over \(K_{L_2}\) is the multiquadratic extension by their determinant
classes. This follows by transporting each choice over the others, with rational inverse, and by
independence of their signs. We spell out the contradiction to avoid assuming descent for two
sheets. The residual conjugate \(w'\) satisfies
\[
(w+w')^2=b T_0,\qquad
T_0=\operatorname{Tr}_{\mathrm{residual}}a+2\sqrt{u}\in K'(Q)
\]
for the sign \(\sqrt u=ww'/b\). The two residual \(a\)'s differ, since equality would imply by
\(S_3\) that \(a\) lies in the base and \([u]=0\). Thus \(T_0\ne0\). The one-sheet descent for
\(Q\) over \(K'\) and the remaining tower \(E_R/K'\) gives \([T_0]\) from \(K'\). Here
\(w+w'\in E_U\) and the tower conditions hold as above since \(M\) is unavailable in \(R\). Use
a sign change in \(K'\) fixing \(Q\) and negating \(\sqrt u\). The product of \(T_0\) with its
conjugate equals the square of the difference of the two residual \(a\)'s, which has class
\(\delta_M(L_1)\) over \(K'(Q)\) by the residual transposition. A second one-sheet descent, for
\(Q\) over \(K_{L_2}\) with tower \(K'\), now gives \(\delta_M(L_1)\) from the reflected line
field. This contradicts Section~\ref{sub:9:1}. Thus \([u]=0\) in the one-sheet field in all
cases. The product formula for \(u\) gives the claimed descent on relabeling \(Q\) as \(P\).

\subsection{Opposite ends}\label{sub:12:3}

Assume assertion 2 fails outside its stated exception. A common nontrivial quotient of the full
end splitting groups over \(E_I\) yields a common quadratic character. For a residual polynomial
the sign class is still the original sign restricted to the marked cut, since removing one known
root removes a square from the discriminant. Thus we have
\begin{equation}\label{eq:12:8}
\delta_A(L_{\mathrm{in}})=\delta_C(L_{\mathrm{out}})
        \quad\text{in } E_I^*/E_I^{*2}.
\end{equation}
We propagate the left side through \(I\), using only the shorter assertions. At each stage it is
a sum \(f\) of signs of distinct pairwise interchangeable labels including \(A\), at the current
incoming line. The right side is always \(\delta_C\) at the final line, and the equality is over
the remaining middle field. We allow reordering within that remaining middle.

\subsubsection*{Passing a first nonquadric}

Let the first remaining letter be a nonquadric \(M\), with marks and lines as in
Section~\ref{sub:12:2}. We show that \(f(L_0)\) on its incidence comes from the outgoing line.
If the same mirror is not available just after this letter, apply one-sheet descent with
\(a=f(L_0)\) in multiplicative notation and with the opposite-end function as \(b\). Otherwise
move the available repetition next to it. For a cubic use the residual cubic calculation. For
degree \(e\ge4\) use one-sheet descent over \(K_{L_1}(Q)\) for the residual group of degree
\(e-1\). This gives a class \([b(Q)]\) agreeing with \([a(P)]=f(L_0)\) on the ordered pair and
with the opposite-end function over the remaining field starting at \(Q\).

If the ordered-pair argument of Section~\ref{sec:5} gives descent we are done. Its only other
possibility requires \(e=4\) and
\[
[b(Q)]=\delta_M(L_1)+f(L_2).
\]
This class must agree with the opposite-end function over the suffix starting at \(Q\). Apply
the same analysis at \(Q\), moving a further available repetition of \(M\) next to it if needed.
Ordinary descent would transfer \(\delta_M(L_1)\) through its own mirror, which is impossible.
The ordered-pair exception at this new cut would impose
\[
\delta_M(L_2)+[h(Q)]+[h(Q')]=0,\qquad
        [h(Q)]=\delta_M(R_Q L_2)+f(L_2)
\]
on the new ordered pair \(Q,Q'\). The two base terms cancel and Section~\ref{sec:11} excludes
this. The parity assumption in each ordered-pair application follows from the two incident lines
as above. This proves descent.

The class \(f\) is real and every odd component has rank-one conormal. Each label in it
contributes its own tangent prime. Section~\ref{sec:6} and Section~\ref{sec:9} now imply that
every such label differs from \(M\) and can be interchanged with it. In particular the same sum
\(f\) can be used on the outgoing side.

\subsubsection*{Passing a first quadric power}

Let the first remaining letter be a nonzero power of the quadric \(B\). Over the rest of the
middle field this is a full quadratic choice by shorter assertion 1 and reduction. Take the norm
in \eqref{eq:12:8}, with the current \(f\) on the left. The right side becomes a square, so the
power norm of \(f\) is killed on the remaining word. By shorter assertion 4 it belongs to a span
of quadric determinant classes. Section~\ref{sec:8} gives zero norm class.

Every label other than \(B\) in the sum must be interchangeable with \(B\). Indeed its tangent
prime occurs in \(f\), so we can apply assertion 2 of Section~\ref{sec:8} and then
Section~\ref{sec:9}. To justify the rank-three qualification, first do this for all labels other
than those from its active plane. Each handled label can be subtracted, since its sign is
transported unchanged across \(B\) and hence has zero norm class. The remaining sum comes from
the active plane, so the active assertion applies to it. If \(B\) itself occurs its class is
zero on the marked cover and the same is true on the outgoing line pulled to that cover. Thus
once again we may carry \(f\) unchanged to the outgoing cut in the middle field.

\subsubsection*{Removing the letter from the field}

Write \(D\) for the letter just passed. After transport both sides use only the remaining middle
field, though equality was yet proved only after adjoining the contact of \(D\). By shorter
assertion 1 this contact is a single sheet of the full symmetric group of the indicated degree.
When that degree is at least three, no square class is killed. When it is two, the sole possible
difference of the two classes over the remaining field is the sign of \(D\) at the new cut. This
occurs only for a quadric or for a cubic with an available same-mirror repetition. Hence we
continue with \(f\) or \(f+\delta_D\). These are again sums of distinct pairwise interchangeable
signs after canceling duplicates.

The original \(A\) cannot be lost. It can never be passed as a nonquadric, by the prohibition on
transfer of its own sign. As a quadric its appearance in the middle after only letters
interchangeable with it would contradict reduction. Each preceding step has indeed passed a
letter interchangeable with \(A\), and each reordering of the middle can be made in the original
word following the already processed prefix. Thus \(A\) remains in the sum throughout. When the
middle is exhausted, independence of the signs in the final line field implies \(A=C\). Every
intervening letter has been interchangeable with \(A\), precisely the excluded exception. This
proves assertion 2, and assertion 1 follows as explained in Section~\ref{sub:12:2}.

\subsection{Marked and line kernels}\label{sub:12:4}

Suppose the initial letter \(M\) is a nonquadric. If its label is unavailable in \(U\), apply
ordinary one-sheet descent with \(b=1\). This gives exactly \(V(U)(L_1)\) by shorter assertion
4, including the reverse inclusion. Otherwise work in the order \(M M R\) of
Section~\ref{sub:12:2}. For a cubic use the residual cubic calculation with \(b=1\). A killed
class comes from \(L_1\), and over \(E_U\) only the quadratic character \(\delta_M(L_1)\) can be
additionally killed by marking \(P\). This gives the claimed kernel by shorter assertion 4, with
equality since two distinct marked roots of a cubic split it.

For \(e\ge4\) let \([a(P)]\) be killed. One-sheet descent over \(K_{L_1}(Q)\) with the residual
group gives \([b(Q)]\) agreeing with it on the ordered pair and killed over \(E_U\). If
\([b]=0\) then \([a]=0\), since the residual extension over the first marked sheet has degree at
least three with full symmetric splitting group. By the shorter marked assertion every other
\([b]\) is either \(\beta(L_2)\) for \(\beta\in V(R)\), or of the form
\(\delta_M(L_2)+\gamma(L_1)\) in the further-repetition case. The latter cannot descend to
\(L_1\) by the impossibility of self-transfer.

Nor can it satisfy the ordered-pair exception, by Section~\ref{sec:11} for \(e=4\) and the
transposition outside the triple for \(e\ge5\). In the former case, if descent occurs then
\(\beta\) is transported through \(M\). Every label in it is interchangeable with \(M\), and
\([a(P)]=\beta(L_1)\) with \(\beta\in V(U)\). Here we used injectivity for the transfer and the
fact that an available quadric of \(R\) interchangeable with \(M\) is available in \(U\).
Otherwise the ordered-pair exception gives \eqref{eq:12:7}. It cannot occur if \(M\) is
available in \(R\), since then every available quadric of \(R\) already interchanges with \(M\),
so \(\beta\) descends. This proves assertion 3.

If an incoming line class is killed, it belongs on the first incidence to this marked kernel. A
class \eqref{eq:12:7} would transfer \(\delta_M\) through itself after subtracting the incoming
\(\beta\), impossible. For the repeated cubic the same prohibition excludes the extra sign,
since all of \(V(U)\) then interchanges with \(M\). In all remaining cases only \(V(U)(L_1)\) is
possible. Its members which transfer to the incoming line are precisely sums of the available
quadric labels interchangeable with \(M\), by Section~\ref{sec:9}. Injectivity from the incoming
line over the single sheet gives exactly \(V(W)\).

Finally suppose \(W=B^n U\) starts with a quadric power. Write \(H\) for its ordered field,
quadratic over both line fields \(K_0,K_1\) before and after the power. It is disjoint from
\(E_U\) over \(K_1\) by assertion 1. If \([a]\) from \(K_0\) is killed, its power norm to
\(K_1\) is killed in \(E_U\), and thus zero by shorter assertion 4 and Section~\ref{sec:8}. It
follows that the class in \(H\) is invariant under the involution \(\tau\) over \(K_1\). In fact
\([a]+[\tau a]=0\). With \(w^2=a\) in \(H E_U\), extend \(\tau\) fixing \(E_U\). Then
\(\tau w/w\in H\). Choose \(v\in H\) so \(s=vw+\tau(vw)\ne0\), using either 1 or a nonzero
element negated by \(\tau\). We have \(s\in E_U\), \(s/w\in H\), and \(s^2\in H\cap E_U=K_1\).
Hence in \(H\) the class of \(a\) equals that of a member \(\beta\in V(U)\) from the outgoing
line.

Taking the norm in the opposite direction now gives zero power norm for \(\beta\), as \(a\)
comes from the incoming line. Each quadric in \(\beta\) is therefore interchangeable with \(B\)
by Section~\ref{sec:8} and Section~\ref{sec:9}. None is \(B\) by reduction. Transporting them
gives \(\beta\) also at the incoming cut, so \([a]\) on that cut belongs to the span of \(d_B\)
and these interchangeable labels. This is contained in \(V(W)\). The reverse inclusion follows
by bringing any available quadric first. This closes the induction.

\subsection{Consequence}\label{sub:12:5}

The unit-direction square class has the divisor of isotropic directions as its odd support. It
differs from every sum of nonempty distinct quadric characters, by the tangent primes, and is
not zero. The initial line kernel just computed excludes it on every reduced algebraic word. The
rational recovery of orientation from nonzero action in Section~\ref{sec:1}, valid also with a
final fixed isometry as in Section~\ref{sec:5}, therefore excludes nonzero signed length. This
completes the algebraic argument. We next extend the induction to paths with nonalgebraic
contacts.

\section{Square classes and algebraic choices in a mixed path}\label{sec:13}

We supply the mixed extension of the four induction assertions of Section~\ref{sec:12}. At each
length the additional input will be freeness at the nonalgebraic ends, proved before the four
assertions of that length in Section~\ref{sec:18}. We use single nonquadrics, nonzero powers of
individual quadrics, and single nonalgebraic mirrors. Orders can be changed by the interchanges
already proved in Section~\ref{sec:9} and Section~\ref{sec:2}. There is no assumption that all
abstract identities are obtained by such interchanges.

\subsection{Square classes on a free incidence}\label{sub:13:1}

\begin{lemma}[Descent on a free incidence]\label{lem:free}
Let \(K=\mathbb C(L)\) be the ray field, \(H\) the incidence of a nonalgebraic marking on \(L\)
with all its individual jets, and \(E\) a field over \(K\). Suppose the compositum is the
fraction field of the tensor product over \(K\). If \(a\in H^*\) and \(b\in E^*\) agree modulo
squares there, their classes come from a common class of \(K\).
\end{lemma}

\begin{proof}
Indeed \(H/K\) is regular. The element \(a\) becomes a square over \(H\overline E\), hence over
\(H\overline K\) in the corresponding free products. For the latter step, a nonsquare there
would give a quadratic field extension which is still geometrically integral over the
algebraically closed constant base \(\overline K\), so would stay a nonsquare after further
extension of that base. Equivalently this can be checked by specialization of finitely many
independent base coefficients in a putative square root over \(\overline E\).

The action on a chosen root in \(H\overline K\) by \(\operatorname{Gal}(\overline K/K)\) is a
sign character. Take a representative \(c\in K^*\) of the corresponding trivial or quadratic
extension. Dividing by a root of \(c\) gives an invariant, in \(H\). Thus \([a]=[c]\) in \(H\).
Regularity of the composite over \(E\) gives \([b]=[c]\) in \(E\). This also proves injectivity
from either ray field into its single free marking, and uniqueness of such a descended class
when its restriction to \(H\) is specified.
\end{proof}

\subsection{Transfer at a nonalgebraic mirror}\label{sub:13:2}

\begin{proposition}[Nonalgebraic transfer]\label{prop:free-transfer}
Let \(M\) now denote the nonalgebraic mirror. The following assertions hold for square classes
invariant under real conjugation.

\begin{enumerate}
\item If two classes on line space agree on the two sides of the same marked \(M\) reflection,
then the two classes are equal on line space.
\item If this class contains the tangent divisor \(T_C\) of a nonlinear real algebraic mirror
\(C\) and all odd divisors have rank-one conormal, then \(C\) and \(M\) interchange by
Section~\ref{sec:2}.
\end{enumerate}
\end{proposition}

The real condition on the class on the second side follows from that on the first by uniqueness
and conjugation on the incidence field. To prove the first statement use the polynomial sections
of Section~\ref{sec:6}. Here the position \(P\) of \(M\) is a generic ambient point. Thus
restriction of each reduced support to a generic pencil is reduced, and disjoint supports on
line space have no common divisor on that pencil. Indeed the incidence with a point anywhere on
the line is a smooth bundle, and one then restricts over a generic position, in characteristic
zero. This remains true over the graph jets since the position is generic. There is no extra
double factor on such pencils. Every nonconstant section has a positive-degree divisor on the
pencil.

The equality of square classes implies equality of the two reduced pencil divisors after
reflection. The product of the reduced equations of the union is a polynomial integral, as in
Section~\ref{sec:6}. Here the multiplier is one by evaluation at a generic fixed tangential
direction, since the tangent rays of \(M\) are Zariski dense in line space. If the two original
supports agree, the same assertion holds for their common reduced equation. Otherwise remove the
common part as there and denote the disjoint reduced equations by \(F,G\), of the same degree.
We have
\begin{equation}\label{eq:13:1}
F(P,u)=c(P)G(P,R_P u),\qquad I=FG
\end{equation}
with \(I\) an integral, \(R_P\) the linear reflection on directions. The notation \(c(P)\)
allows dependence on all the individual jets. It suffices to prove \(c\) constant. Indeed
\(F-cG\) would then be anti-invariant by the involution, so would vanish on all generic tangents
and therefore identically. We detail the use of the transfer argument for formal mirrors.

\subsubsection*{Shape rank at least two}

The calculations of Section~\ref{sec:6} from ``Third-order contact'' through ``A straight family
in rank two'' are local and hold here. More explicitly the asymptotic cone, the third derivative
cubic and the rank hypotheses use just graph derivatives at a generic center. The weighted cusp
test works over the formal coefficient field at an ordinary third-order contact. Its implicit
coordinates use the nonzero cubic derivative. A lowest nonzero normal form exists if the
integral vanishes on the family, since the change to those transverse and tangential coordinates
is formally invertible. If the cubic vanishes on the entire cone the differentiated graph
identity there makes the mirror algebraic, impossible. Otherwise moving the contact in each
ordinary third-order asymptotic direction fixes the line to first order and yields \(dc=0\) on
those directions. Whenever they span, constancy follows from the graph derivations' constant
field.

In the remaining rank-two case, conjugation preserves the single exceptional component. The
proof there produces affine \((d-2)\)-flats by the formal integrability calculation, with the
two vectors \(a,b\) of that proof independent. The leading normal forms can be taken along a
generic formal member exactly as in the cusp argument. The particular calculation with two roots
and their reflections is on the entire projective parameter line of the chosen flat. The
necessary extension from a formal open piece to this line is valid because the normal direction
is given by the affine expression \(A(t)=a+t b\) in that proof, so the reflection and the
restrictions of the polynomial sections are rational in the point parameter. The scalar in
\eqref{eq:13:1} on the flat is the quotient of nonzero coefficients in the same rational
identity. Thus the root symmetries of the leading forms apply, giving constancy along the flat.
Together with the other component this again shows all graph derivatives of \(c\) vanish.

\subsubsection*{Rank one with a nonplanar Gauss curve}

Write the actual Gauss curve as \(H_s\), with contact flat \(D_s\subset H_s\) as in
Section~\ref{sec:6}. All jets along the flat are rational in the flat coordinates over the Gauss
data by Section~\ref{sec:2}. The rolling calculation of Section~\ref{sec:6} proves that \(c\) is
constant along each flat. We give the formal details. Integrate the indicated time-dependent
affine isometry by formal power series. Its velocity on \(H_s\) is a normal motion vanishing on
\(D_s\). Hence a general line in \(H_s\) moves by turning about its intersection with \(D_s\),
and the derivative of \(I\) on that line is zero by reflection invariance. The restricted
polynomial is nonzero by dominance of the tangent lines.

In fixed intrinsic coordinates on \(H_s\) this polynomial is constant in \(s\), so its two
factors are fixed up to scalars by unique factorization. Thus on every line in \(H_s\) the ratio
\(F/G\) equals a scalar in \(s\) times a fixed rational function of the intrinsic line. By
\eqref{eq:13:1}, on the pencil at any generic point of \(D_s\) this function is constant. In the
fixed intrinsic coordinates the flats sweep a set of full dimension, since the identifying
motion has zero velocity at their points and the original contacts have full graph rank.
Comparing two points by their joining line proves the rational function constant. Its use on
pairs is valid on generic pencils, by clearing denominators first. This proves constancy of
\(c\) on \(D_s\).

For this nonalgebraic case there is a direct way to compare two flats. Let \(Z\) be the Zariski
closure of the tangent hyperplanes of \(M\). It has dimension at least two. Otherwise the actual
Gauss image is dense in an algebraic curve and its tangent line is determined by that curve at
the generic point. The envelope flats of \eqref{eq:2:1} then put \(M\) in an algebraic set of
dimension at most \(d-1\). Also \(Z\) is not a projective plane, by the present case. Two
independent generic hyperplanes from \(Z\) have common lines which are generic in full line
space. Indeed for a generic line its annihilator is a generic codimension-two linear subspace in
the dual, cutting \(Z\) in a set with at least two distinct points.

In dimension two this uses degree at least two and a generic reduced section. In larger
dimension the section has positive dimension. The incidence of two distinct points of \(Z\) and
a line in their common hyperplane intersection is irreducible, by its Grassmannian fibers. It
dominates line space by this argument. Thus for independent generic Gauss data and a generic
common line neither \(F\) nor \(G\) vanishes and their ratio gives \(c\) on both flats. In using
this assertion, the ratio identity on all lines of \(H_s\) has already been proved as a rational
identity. Equality on two independent sets of data over \(\mathbb C\) makes \(c\) constant.

\subsubsection*{A planar Gauss curve, including the plane itself}

In the active plane or sphere decomposition of Section~\ref{sec:6}, the only integrability input
needed here is immediate for a nonalgebraic curve. A polynomial integral on active vectors
constant along geodesic motion defines a regular function at generic fixed-speed oriented rays.
At a tangent to the active curve its derivative along the curve of tangent rays is zero because
motion of the base point along the tangent is geodesic to first order with parallel direction,
and the change of direction at fixed base point is reversed by reflection, so the derivative in
that direction vanishes.

Thus the integral is constant on the recentered curve of tangent rays. The unoriented tangent
lines are dominant by nonalgebraicity, and the oriented tangent rays are dense on the oriented
ray surface, since this surface is irreducible and finite over a dense chart of unoriented rays.
Explicitly they are parameterized by a unit direction and signed offset, or by a unit
great-circle normal. Therefore the integral is constant on the full fixed-speed shell of rays.

Apply now the passive-coordinate argument of Section~\ref{sub:6:7}. Its starting
invariances hold as rational identities on active incidence by dominance of the position and
free pencil, so polynomial identities in passive data and in the frame rotations are valid in
the formal setting. The last paragraph just supplied the needed constancy of the kernels of the
geodesic derivatives. Thus in the Euclidean case each real factor of \(I\) is constant at fixed
passive data, speed and the possible invariant coordinate \(\tau\). In the spherical case each
is constant at fixed passive data and active Gram matrix. The facts used on real fibers concern
ordinary polynomial identities in the active data, not evaluation of a divergent formal graph at
real points. Both factors are therefore separately invariant. They cannot exchange disjoint
positive-degree pencil divisors, proving the first assertion in this last case too.

In particular no nonzero integral here can contain the tangent divisor of an algebraic mirror
supported in this same active plane. Such a factor would make it identically zero at generic
passive values and all the stated active fiber parameters. In the Euclidean case a tangent to
the active algebraic curve exists at each generic speed and changing the base point along it
realizes every \(\tau\) if present. In the spherical case the plane of an active tangent great
circle admits spanning vectors with any positive definite Gram matrix. Use complex polynomial
continuation from the ordinary active tangent incidences where necessary. These arguments
include \(d=2\), in which case there are no passive variables.

\subsection{Transport of an algebraic tangent prime}\label{sub:13:3}

Let the common reduced support polynomial contain \(T_C\) as in assertion 2. It is an integral
by Section~\ref{sub:13:2}. In dimension two the active case there already excludes this.
Consider \(d\ge3\). At a generic point \(P\) of the nonalgebraic marking, the restriction of
\(T_C\) to its pencil is the reduced viewing hypersurface of the algebraic mirror \(C\). Every
component gives ordinary tangencies to \(C\). The usual lower-dimensional exceptional flags do
not give components, by the incidence with an arbitrary ambient position on each line and
genericity of \(P\).

No such component consists of directions tangent to \(M\). Otherwise that component is the
hyperplane of tangent directions of \(M\), whose normal as a direction hypersurface is constant.
Its contacts on \(C\) would have just the tangent plane \(x\) of \(M\). Let \(Y\) be the dual of
\(C\). At a fixed generic \(P\), the tangent planes seen in a component range over a component
of \(Y\cap P^\perp\). Indeed they arise by lifting the hyperplanes in that section with their
full contact flats, the chord then determining its point of tangency generically. The dimension
is \(\dim Y-1\). Thus \(Y\) would be a curve and \(x\in Y\). The tangent planes of a
nonalgebraic \(M\) cannot lie in an algebraic curve, by the envelope argument of
Section~\ref{sub:13:2}.

On the generic pencil the tangent directions of \(C\) are therefore sent to regular generic
points of some components of the support. To check regularity, the pencil involution is an
isomorphism preserving the reduced divisor, and the singular and intersection loci of the
support have codimension at least two on the generic pencil by the incidence bundle.
Differentiate the integral along the actual recentered reflection germ at each such incidence.
It is a local isomorphism by transversality, and the image conormal has rank one by hypothesis.
Thus the optical equation of Section~\ref{sec:9} holds for each such component, with \(M\) the
reflecting mirror and \(C\) in place of the viewed mirror. It uses the actual shape operator of
the formal germ.

We specify how the proof of that section applies with the formal \(M\). Write \(Q\) for the
viewed point on \(C\), with tangent hyperplane \(y\) and normal \(N\). The incidence condition
is \(y(P)=0\), and the actual Gauss coordinates and full flat of \(M\) are those of
Section~\ref{sec:2}. They permit all the differentiations and dimension counts of the viewing
argument.

\begin{itemize}
\item If the multiplier in the optical equation vanishes on a component, \(N-bu\in\ker S\) pairs
nontrivially with \(N\). Thus the one affine restriction on the flat of \(M\) removes just one
flat coordinate, leaving the Gauss data and the \(C\) jet independent, as in
Section~\ref{sub:16:2}. This gives symmetry \eqref{eq:2:2}. If the normal component \(b\)
vanishes on every component, the whole hyperplane-section span of \(Y\) gives the reverse
symmetry. Both arguments are unchanged for a formal Gauss germ.
\item Otherwise, after excluding a zero multiplier, use a component with nonzero \(b\). For rank
\(r\ge2\) of \(S\), Sections~\ref{sub:9:2} and~\ref{sub:9:4} give an irreducible quadratic
viewing cone with the dual section
\[
\lambda \alpha^t S^{-1}\alpha-N^2=0
                    \quad\text{on }\mathbb T_x,
\]
where \(\mathbb T_x\) is the actual projective tangent space to the formal Gauss image. It is a
component of \(Y\cap P^\perp\), and \(\dim Y=r\). Thus it is a component also of
\(Y\cap\mathbb T_x\), since otherwise the irreducible nonlinear \(Y\) would equal
\(\mathbb T_x\). Moving \(P\) in its flat leaves only finitely many section choices in this
fixed space. The normalization at \(x\) makes \(\lambda S^{-1}\) constant there. The Gauss
parametrization and the nondegenerate pairing with \(P\) in \eqref{eq:2:1} now give the common
projective \((r+1)\)-space of Section~\ref{sec:9}, by proportionality of the graph Hessians.

The same local proof works for the remaining reduction, which is on the formal Gauss
hypersurface of \(M\) and the fixed algebraic \(Y\). In its notation \eqref{eq:9:4} varies with
\(y\) fixed because the selected component fills the regular incidence \(F'(x)y=0\) locally. The
derivative in \(x\) of this last equation is nonzero, and the section through \(y\) is
generically reduced. Thus formal implicit differentiation in the allowed directions gives
\eqref{eq:9:5}. The cubic graph identity and its integration are formal, forcing the Gauss
hypersurface to be a quadric. Its envelope would make \(M\) algebraic, a contradiction.
\item In rank one the same viewing equation puts \(y\) on the actual dual tangent line
\(\mathbb T_x\) and makes \(Y\) a curve. As in Section~\ref{sub:9:5}, restrict the linear span
of \(Y\) to the flat of \(M\). If the restriction has vector dimension at least two, a generic
independent \(y\) cuts the flat in a varying section sweeping it, giving a component with
\(y\notin\mathbb T_x\). To see the genericity directly, the nonconstant family of distinct
hyperplane sections of a projective flat of positive dimension has dense union and its incidence
has the dimension of that flat. The zero multiplier is excluded, so \(b=0\) there. The
orthogonality then holds for independent normals, hence on every component, contrary to the
choice. If the restriction has dimension at most one, the kernel has dimension at most two, and
the span of the nonlinear \(Y\) has dimension at least three. It is therefore three-dimensional
and contains each \(\mathbb T_x\). Both mirrors descend to the same active plane, contradicting
the integral conclusion of Section~\ref{sub:13:2}.
\end{itemize}

This proves interchange for every algebraic tangent label occurring in the common support. It
uses no classification of general formal billiard systems.

\subsection{The induction with free steps}\label{sub:13:4}

Use the four assertions of Section~\ref{sec:12} with the following precise conventions. The
final paragraph on the plane specifies the same induction there. We only invoke a shorter
assertion on a reduced interval, in either order, including after allowed interchanges.

\begin{itemize}
\item Assertion 1 about symmetric splitting concerns an \emph{algebraic} first letter. For a
nonalgebraic first letter require the free adjunction over the remaining path instead. This
latter fact is supplied separately at the current length.
\item Assertion 2 on disjoint end splitting fields concerns \emph{two algebraic ends}. One
nonalgebraic end already gives a regular base change by freeness. The marked kernel assertion 3
is needed only for algebraic nonquadrics.
\item In assertion 4, \(V(W)\) still consists of the span of the signs of available
\emph{quadrics}. All letters, including the nonalgebraic ones, participate in determining
availability. Equal labels are not interchangeable. The available labels form a pairwise
interchangeable set, and the changes of order preserve labels, fields and inverse transports, by
Section~\ref{sec:2}. This is the only property of the order relation used.
\end{itemize}

Suppose all assertions hold at shorter lengths and that free adjunction for nonalgebraic ends at
the current length has been supplied. We verify the extension of the algebraic proof.

First, in one-sheet descent of Section~\ref{sub:5:3}, allow a finite \emph{number} of steps that
are regular field extensions, possibly of infinite transcendence degree, interspersed with the
specified finite steps. A regular step has zero kernel on square classes, also after extension
by the retained finite splitting field. Thus it gives a zero quotient in the kernel filtration,
and the entire proof, including the group action and equivariant trace, is unchanged. The tower
conditions are supplied exactly as in Section~\ref{sec:12}. When the added letter is a free
nonalgebraic step, it stays regular after adjoining the retained splitting field by the free
incidence property. Each finite stage after this is controlled by the opposite-end assertion on
the interval up to that stage. An available repetition of the retained letter is moved next to
it before using the residual group, as there.

In assertion 2 a common sign at opposite algebraic ends is propagated one letter at a time. At
an intervening nonalgebraic \(M\), the current left class \(f\) is still a sum of distinct
pairwise interchangeable algebraic signs. Its pullback on the incoming side of the \(M\)
incidence agrees with a class from the suffix on the outgoing side. The incidence is free over
the suffix by the shorter assertion. Section~\ref{sub:13:1} therefore gives a class of the outgoing
ray field. It is the same \(f\) by Section~\ref{sub:13:2}, and Section~\ref{sub:13:3} gives
interchange of each of its labels with \(M\), since the sign supports have precisely the
conormal property of Section~\ref{sec:9}.

Removing this free step from the field kills no square class. Thus one proceeds with the same
\(f\), without any extra sign. At each algebraic step the argument in Section~\ref{sub:12:3},
applies with the extended one-sheet descent and the shorter kernels. In particular the possible
extra cubic and quartic terms there still use only algebraic marks. The original end label
survives exactly as in that proof. This proves assertion 2. For assertion 1, if the opposite end \(C\) is free (nonalgebraic) over the middle \(I\),
then the extension \(E_{IC}/E_I\) is regular (already established at length \(N-1\) on \(IC\)),
so base change by \(E_{IC}\) preserves the full splitting field \(N_M\) of \(M\) over \(E_I\).
Otherwise both ends are algebraic, and we use assertion 2 and the same exceptional equal-label
reduction as in Section~\ref{sec:12}.

The marked kernel at a first algebraic nonquadric is the argument of Section~\ref{sub:12:4},
including the residual cubic calculation of Section~\ref{sub:12:2}. Its only tower uses are
one-sheet descent, the shorter kernels and disjointness already proved. Likewise the first
quadric power uses only its two conjugate choices, the power norm and the shorter line kernel.
No step of these arguments requires the full remaining word to be finite over the outgoing ray.

Finally suppose \(W=M U\) starts with a nonalgebraic reflection. A class of the input line
killed over \(E_W\) restricts on \(H\) to a class coming from the output ray by
Section~\ref{sub:13:1} with \(b=1\). That descended class is killed over \(E_U\), hence belongs
to \(V(U)\) by the shorter line kernel. In particular it is real, and so is the original class
because of injectivity to \(H\) and conjugation. Sections~\ref{sub:13:2}--\ref{sub:13:3},
applied in reverse, say that the input class is the same sum and every label in it interchanges
with \(M\). This gives exactly \(V(W)\), the other inclusion following by bringing available
quadrics first. The induction at this length is proved.

\subsubsection*{The plane in the same induction}

The same induction applies to the plane. Use the ordinary algebraic single-sheet and
ordered-pair descent of Section~\ref{sec:5}, the plane transfer lemma there and
Sections~\ref{sec:10}--\ref{sec:11} for the repeated cubic and quartic. In the plane the flat of
a nonlinear mirror is a point, so symmetry \eqref{eq:2:2} would put the independently varying
position of one of the nonlinear mirrors on a fixed normal line of the other. Thus the sole
interchanges needed here are between distinct confocal conics. For these use exactly the
construction of Section~\ref{sub:9:6}. The unit-direction divisor now has two components, both
distinct from the duals of smooth real conics.

The two assertions of Section~\ref{sec:8} apply without any dimension change when the full
ambient space is the active plane. In fact the only case is rank three, with no passive
coordinates. In assertion 1 every candidate tangency prime different from the initial dual is a
smooth dual conic. For a split prime use the two \((1,1)\) components and the shift argument of
Section~\ref{sub:8:3}. For a nonsplit prime the residue degree gives even norm order. The
initial dual is handled by the ordinary fold as in that section.

In assertion 2 the entire incoming class already comes from the active plane. Thus the
infinite-orbit calculation forces each odd component to be vertical. No dual of a nonconic can
be vertical, by degree. A distinct real smooth dual conic in the pencil is confocal. This gives
exactly the two implications used in Section~\ref{sec:12}, both for passing a power and for
taking the inverse norm in the line kernel. No regrouping of several distinct conics is
necessary.

Accordingly in every dimension only the end freeness asserted separately in Section~\ref{sec:18}
remains as an input to the length induction.

\section{An intrinsic space of covectors marking a position}\label{sec:14}

Use the conventions of Section~\ref{sec:2}. A \emph{free} marking of a nonalgebraic graph \(A\)
over a field \(E\) containing its ray means the incidence tensor product over the ray field is
injective, with no extra relations. This includes all individual derivatives. A free incidence
is regular over its base, by Section~\ref{sec:1}. In abstract free products one can also see
this from geometric integrality of the individual incidence over the ray field. Indeed the same
first-integral calculation applied to the single marking in its original formal field gives
regularity there over the ray field. Regular field extensions in characteristic zero stay
geometrically integral on arbitrary field extension, by the criterion with an algebraic closure
and finite subsets.

Let \(L,L'\) be rays in \(E\), related by a formal locally invertible optical map \(\Phi\) with
the phase derivatives in \(E\). A finite algebraic map with chosen generic branch is allowed.
Suppose \(A,A'\) are nonalgebraic markings on the respective rays, each free over \(E\), with
\begin{equation}\label{eq:14:1}
F=E(J_A)=E(J_{A'}).
\end{equation}
Write \(P,Q\) here for their positions, and \(u,u'\) for the respective ray directions. In most
applications the individual labels are the same. A change of independent ray coordinates is made
\emph{over \(E\)} and acts on phase tangent and cotangent vectors by the usual Jacobian and
inverse transpose.

We will associate to a nonalgebraic marking a space \(W_P\) of ordinary ambient covectors
defined over its individual jet field, of dimension at least two and containing the normal. On
the ray through the marking this gives the nonzero cotangent subspace
\begin{equation}\label{eq:14:2}
\mathcal W(P,L)=\{\dot L\mapsto w\cdot\dot L(P):
                  w\in W_P,\ w\cdot u=0\}.
\end{equation}
Evaluation here is modulo the ray direction. The dot uses the Euclidean identification of
vectors and covectors. All nonzero elements of \eqref{eq:14:2} mark the point \(P\) uniquely.
The construction needed depends on the case.

\begin{itemize}
\item When the ray map is algebraic, we obtain
\begin{equation}\label{eq:14:3}
d\Phi^{-t}\mathcal W(P,L)
            =\mathcal W(Q,L').
\end{equation}
It suffices that the base changes to a field containing both algebraic ray data and other
variables. We will prove the necessary descent.
\item When the individual jet field has infinite transcendence degree, \eqref{eq:14:3} holds for
\emph{any} intervening map as in \eqref{eq:14:1}, using another intrinsic choice of \(W\).
\end{itemize}

In either construction equality of labels gives the very same rational rule for \(W\). For a
real label this rule is real.

\subsection{Algebraic motions of an individual point}\label{sub:14:1}

At a generic individual jet, consider all one-parameter Taylor curves of positions and jets
preserving the graph differentiation identities and starting at that jet. Allow arbitrary
extensions of the coefficient field. Require every series coordinate, including each derivative
of the graph, to be algebraic over the rational function field of the parameter over the chosen
coefficients. Take \(D_P\) to be the span of their initial position velocities. It is contained
in the tangent hyperplane of the mirror. This span is defined over \(J_A\). For precision, work
in one algebraically closed extension of sufficiently large transcendence degree, since any one
choice needs just countably many coefficients. The span is invariant under all automorphisms
over \(J_A\), so its normalized Plücker coordinates lie in \(J_A\). The same argument with
conjugation gives reality. The definition commutes with relabeling by any differential jet-field
isomorphism respecting the chosen ambient coordinates.

We have
\begin{equation}\label{eq:14:4}
\dim D_P<m.
\end{equation}
If not, choose \(m\) curves with independent velocities. They can be composed formally to obtain
a full-rank graph parametrization by algebraic series. Here are the details to avoid an
assumption of an algebraic foliation. Take a common coefficient field \(C_0\) for the curves.
The first curve defines a homomorphism on \(J_A\) with values in series and with prescribed
original constant term. In fact it satisfies every relation of the individual jet, by
substitution on the graph. The substitution assertion follows by the chain rule and uniqueness
along the parameter, comparing successive coefficients. Each nonzero element has nonzero initial
value. Extend this homomorphism to \(C_0\) by fixing a transcendence basis and lifting each
simple algebraic root with its original initial value.

The coefficients of \(J_A\) now map to series algebraic over \(C_0(t_1)\), and the same is true
on \(C_0\). Apply this coefficient substitution to the second curve, now in parameter \(t_2\).
The result has algebraic coordinates over \(C_0(t_1,t_2)\), since the individual algebraic
equations of the second curve survive the substitution. It still lies on the original recentered
graph by transitivity of Taylor translation. Repeat, using the same argument in several
parameters. At the origin the velocities are the chosen ones. A full-rank substitution into the
graph is injective on position-coordinate series in the \(m\) independent graph parameters. The
\(m+1\) algebraic position series satisfy a polynomial relation over \(C_0\), contradicting
nonalgebraicity after recentering. This proves \eqref{eq:14:4}.

Use \(W_P=D_P^\perp\) in this construction. In \eqref{eq:14:1} suppose first that \(E\) is
finite over the initial line, also finite over the final line. Then \eqref{eq:14:3} follows
directly. In ray space, take the span of all velocities obtained by the algebraic motions above
and arbitrary algebraic changes of direction through the moving point. It is exactly the
annihilator of \eqref{eq:14:2}. Indeed ordinary phase velocities identify with the velocities of
the mirror point and the pencil direction by transverse incidence, and the condition is
precisely that the point velocity belong to \(D_P\).

In using a velocity of a point, evaluation of the line variation at it differs from this
velocity only by a multiple of \(u\). The quotient by \(\langle u\rangle\) is injective on the
tangent hyperplane. The algebraic ray correspondence lifts all such motions algebraically to
rays over the output. The output position and jets are algebraic along the motions by
\eqref{eq:14:1}, and satisfy the graph identities by the phase chain rule. All denominators are
nonzero at the generic center and finite separable sheets lift uniquely there. Hence the
annihilator is carried into the corresponding output annihilator. Reversing gives equality.

\subsection{Descent through an algebraic ray map}\label{sub:14:2}

Let \(E_0\subset E\) be finite over the initial and final line fields, with \(\Phi\) given by
this algebraic correspondence. Assume it is symplectic on locally oriented unit rays, as are
products of reflections by Section~\ref{sec:9}. We show first that under \eqref{eq:14:1} the
final position is algebraic over \(E_0(J_A)\). This argument uses only free incidence and graph
identities. It will also work with finite dependence over each individual free product in place
of equality.

Notice the order of specializations when this descent is combined with
Sections~\ref{sub:15:2}--\ref{sub:15:3} below: here we specialize first to a generic ordinary
tangent of the nonalgebraic mirror \(A\), whose tangent ray is still generic in full ray space,
so the full background \(E\) (including \(G\)) specializes regularly and can be discarded after
descending algebraicity to \(E_0(J_A)\). Only afterward, in
Sections~\ref{sub:15:2}--\ref{sub:15:3}, do we specialize an algebraic mirror \(M\) to ordinary
grazing (which restricts the ray to a proper divisor). At that second grazing place only the
two-mark algebraic field \(E_0=HH'\) and the descended finite extension are retained, without
specializing the original background \(G\).

Apply Section~\ref{sec:3} at a generic ordinary tangent to \(A\). We exclude rank \(m-1\) of the
final limiting position. In that event the image hypersurface of rays would be locally the set
of lines through a smooth formal submanifold of dimension \(m-1\) in projective space. Indeed
the limiting point map has this rank at the generic center, and for fixed point the ray
directions have the full dimension \(m\) by immersion of the tangency hypersurface. The
constant-rank calculation here is just the formal inverse function argument of
Section~\ref{sec:2} in any regular projective chart. If necessary take the generic Taylor center
in the residue parameters.

On such a ray hypersurface the characteristic curves, meaning integral curves of the kernel of
the restricted symplectic form, are algebraic locally, as are \emph{all jets of the ray
hypersurface along each such curve}. Here are direct verifications.

\begin{enumerate}
\item At a generic finite center \(q\), use \(q\) as the point of the line and \(v\) as the unit
direction. The primitive of the symplectic form on these variables is \(v\cdot dq\). Keeping
\(q\) fixed, vary \(v\) on the intersection of the unit quadric with the affine plane
prescribing \(v\cdot e\) for all tangent vectors \(e\) to the center submanifold. This is a
smooth curve at a generic direction, since the direction is outside the tangent subspace. Its
velocity is null for the restricted form and thus gives the characteristic. The jets follow by
implicit differentiation in line incidence, using only the fixed submanifold jets at \(q\) and
the varying direction. More explicitly the parametrization by center and direction is immersive
of codimension one. Inverting one full minor recovers each graph derivative rationally in these
data.
\item If the generic projected point is at infinity, the unit direction varies on a hypersurface
of the unit quadric, and the base point of the line is free modulo direction. In the
perpendicular base-point convention the characteristic keeps the direction fixed and translates
the base point along the normal of this hypersurface within the quadric. This follows
immediately from \(dv\wedge dq\), with the coordinate pairing understood. The jets are again
algebraic along the motion.
\end{enumerate}

Transport this curve and its hypersurface jets back by the algebraic symplectic map. All are
algebraic over the curve parameter with constant coefficients allowed. The incoming hypersurface
is ordinary tangency to \(A\). Its conormal recovers \(P\) and the tangent plane by the rank-one
description. Its jets recover the individual graph jets of \(A\) rationally. Indeed, project to
the marked point from the conormal field on the hypersurface and invert any rank \(m\) minor in
the graph coordinates, differentiating the remaining coordinate successively. Ordinary tangency
guarantees this rank by the full tangent-incidence parametrization. Thus we have constructed a
motion allowed in Section~\ref{sub:14:1}. Its position velocity is a nonzero multiple of the
chosen tangent direction. In fact with the contact as base point, changing the unit direction by
the normal \(N\) and the base point by \(c u\) annihilates the restricted form. Differentiating
\(N\cdot u=0\) requires
\[
c\,(d_u N)\cdot u=-N^2 ,
\]
so \(c\ne0\). The incoming tangent direction is generic on the entire tangent hyperplane of the
individual jet. Its possible values span that hyperplane, contradicting \eqref{eq:14:4}. This
also works for \(m=1\).

Thus the limiting position has rank \(m\) and marks the transported conormal. Its graph is
determined by the transported tangency hypersurface and has ordinary tangency there. For the
latter fact, the marked incidence into the tangent bundle of this graph has rank \(2m-1\)
already on projecting to the ray. Its dimension is \(2m-1\), so it is locally full, and a
vanishing normal curvature in the chosen direction would give a nonzero kernel on projecting to
the ray. The calculation is the one in Section~\ref{sec:3} with the implication reversed. We can
again recover the entire graph jet by differentiation of the marked point.

In the generic grazing expansion use the individual first graph jet (all orders), tangent
direction and chosen algebraic optical data as initial coefficients. All coefficients of the
transported limiting graph just described are algebraic over these data. The final position near
grazing must satisfy the restored graph equation by the Taylor formula of Section~\ref{sec:3}.
Since the root is ordinary double at zero, all its Puiseux coefficients are algebraic over the
same initial data. For instance, take the graph coordinate along the line, prepare the incidence
equation to degree two in that coordinate and use the quadratic formula. One may do this at the
generic residue center. The coefficients of the successive \(w\)-terms use just the recentered
initial jets, the chosen tangent directions and algebraic branches of \(E_0\). No element of an
additional transcendence basis of \(E/E_0\) is needed.

For clarity on the last dimension argument, choose this additional basis independently at the
tangent incidence and Taylor transport it with the line. Since the limiting position \(Q_0\) is
regular at the generic tangent center and the initial basis values are algebraically independent
over the base field of tangency data, the transported basis remains algebraically independent
over the power-series fraction field of the tangency parameters and hence also over its
algebraic closure, which contains the field generated by \(E_0(J_A)\) and the final position in
the expansion. A cleared polynomial relation of lowest order in the transverse parameter would
contradict independence of the initial basis values, since their coefficients there are
algebraic over the independent tangency data.

One can either use Taylor series in the other tangential variables or take their generic center
before expanding. In the former case take also the lowest total degree in those increments after
the transverse order. As the final position was algebraic over \(E(J_A)\), it is algebraic over
\(E_0(J_A)\). Its derivatives give all individual jets there in a finite extension.
Interchanging the ends gives the other inclusion up to finite extension. The proof of
\eqref{eq:14:3} in Section~\ref{sub:14:1} only needs algebraic lift of motions and works
unchanged with these finite extensions.

\subsection{The infinite-dimensional case for arbitrary optics}\label{sub:14:3}

Here take the relative Kähler vector space \(V=\Omega_{F/E}\), with covariant differentiation
given by Lie differentiation along the phase derivatives. For a derivation \(D\) preserving
\(E\) this sends \(df\) to \(d(Df)\), and obeys the Leibniz rule. The coordinate phase
derivatives commute on \(V\). Their changes of basis have coefficients in \(E\), so they act on
\(V\) by those same changes of basis. In particular there is no term from differentiating a
change-of-basis coefficient in a relative differential.

At the individual field with graph coordinates \(X\), define
\[
U_A=\ker\left(\Omega_{J_A/\mathbb C}\longrightarrow J_A^m\right),
\qquad df\longmapsto (\partial_{X_i}f)_i .
\]
The graph contact forms \(\theta_I=df_I-\sum f_{I+e_i}\,dX_i\) span it, and Lie differentiation
along the graph coordinates sends each to \(\theta_{I+e_i}\). Under a free incidence the natural
map
\[
F\otimes_{J_A} U_A\simeq V
\]
is an isomorphism. Indeed in the ray chart \(X=b+a f_0\), one takes the individual differentials
modulo \(dX_i-a_i df_0\), since the pencil coordinates are fixed over \(E\). Freeness gives
exactly this presentation by the tensor product and localization. The imposed relations project
isomorphically onto the \(m\) graph-coordinate directions by transversality. On the contact
forms the phase connection is the pullback by \(X\) of the graph connection. The extra term in
the Lie derivative with a variable multiplier is zero on a form annihilating the graph
derivatives. This also follows by differentiating the formula for \(\theta_I\).

We include the symbol argument to make precise what is used about differential modules. Filter
\(U_A\) by the spans of \(\theta_I\) of order at most \(j\), starting at zero order. The
associated graded vector space is a cyclic graded module over the symmetric algebra of the graph
tangent space. The symbols of differentiation act by raising the order by one, since derivatives
of coefficients only contribute lower terms. Let \(Z_A\) be the common zero set in the graph
cotangent space, over an algebraic closure, of the annihilator of this module. If \(J_A\) has
infinite transcendence degree, \(Z_A\) contains a nonzero vector. Otherwise the radical of the
homogeneous annihilator contains all coordinate symbols, so suitable powers of each annihilate
and the graded module is finite-dimensional. This would make \(U_A\) finite-dimensional,
contrary to the differential dimension formula for field extensions in characteristic zero
(differentiate a transcendence basis).

Apply the induced filtration on \(V\). It is the filtration by phase derivatives of the
order-zero generator since the graph position has full phase rank. The phase symbol set is
exactly
\[
(d_{\mathrm{ph}}X)^t Z_A .
\]
Indeed the graded action factors through the surjection on symmetric algebras induced by the
differential of the position map, with extension of coefficients to \(F\). The analogous
statement holds for the other marking. To compare the filtrations in common phase coordinates,
each is within a fixed shift \(s\) of the other in both directions. This follows by expressing
each cyclic generator by finitely many derivatives of the other and applying the Leibniz rule.

If a homogeneous symbol of degree \(p\) annihilates the first associated graded, an operator
with that symbol takes each filtered space of index \(j\) into index \(j+p-1\). Its \(N\)-th
power therefore takes the second space of index \(j\) into the second space of index at most
\(j+Np-N+2s\). For \(N>2s\) this proves that the \(N\)-th power of the symbol annihilates the
second graded module. The two zero sets coincide by symmetry. These arguments take place in
finitely many symbol variables and do not presume finite dimension of the whole jet field.

Take \(W_P\) to be the inverse image in ambient covectors of the linear span of \(Z_A\) on the
graph tangent space. This is a real rational rule on real labels by the same invariance argument
as in Section~\ref{sub:14:1}, and has dimension at least two. Its phase image is exactly
\eqref{eq:14:2}, since the unique extension of a graph covector killing \(u\) is obtained by
adding a multiple of the normal. Taking spans in the equality of symbol sets gives
\eqref{eq:14:3}. This completes the two constructions.

\section{Changing the first intervening choice}\label{sec:15}

\subsection{The configuration and the two choices}\label{sub:15:1}

Use the marking and label convention in Section~\ref{sec:2}. Write \(m=d-1\). Suppose the path
\[
A\ M\ U\ B
\]
has nonalgebraic ends and middle field \(E\) with
\begin{equation}\label{eq:15:1}
F=E(J_A)=E(J_B),
\end{equation}
both adjunctions free over \(E\). Here \(M\) is a single nonlinear mirror, or one nonzero power
of a single quadric. Denote its incoming ray by \(L_-\) and its outgoing ray by \(L\). The right
remainder \(U\) has field \(G\), containing \(L\). Let \(H\) be the field of the marked
\(M\)-step, so \(E=GH\). Put \(K=\mathbb C(L)\). Assume the following.

\begin{itemize}
\item For a nonalgebraic \(M\) the adjunction of its marking to \(G(J_B)\) over \(K\) is free.
\item For an algebraic \(M\) there is a distinct choice of the step, read backwards from \(L\),
conjugate over \(G\). In this case the change extends fixing the \(B\)-data because \(B\) is
free over \(G\). We assume that freeness also in the nonalgebraic case.
\end{itemize}

These hypotheses will be applied only at a first dependence, using the shorter path assertions.
The argument is local and does not assume any monodromy of nonalgebraic mirrors.

Take the original and another choice \(H,H'\) over the same \(L\), with the rest \(U,B\)
unchanged. For nonalgebraic \(M\) take the second copy freely over the entire field. For
algebraic \(M\) use the indicated conjugate. Let \(L_+\) be the input ray for the new choice.
Write \(A'\) for the contact on \(L_+\) obtained from \eqref{eq:15:1} with the new choice. This
marking has the same label as \(A\). Indeed the substitution is an isomorphism of the respective
fields over \(G(J_B)\) and respects phase differentiation in the common ray. Under finite
extensions this is uniqueness of the lifted derivatives, and in free products it follows from
the individual graph identities. In
\begin{equation}\label{eq:15:2}
\widetilde E=GHH',\qquad
\widetilde F=\widetilde E(J_A)=\widetilde E(J_{A'})
                             =\widetilde E(J_B)
\end{equation}
all three markings are individually free over \(\widetilde E\). For the finite change this
follows by regularity of each free incidence and base extension. In the nonalgebraic case, the
additional free product with \(H'\) over \(K\) on the first side, or \(H\) on the other,
preserves the tensor injections by associativity and localization. These abstract products need
not be assumed to have no new constants. Only the original individual fields require the Taylor
rank criterion. In particular the direct tangency proof of Section~\ref{sec:3} applies to
\eqref{eq:15:2}, since its two separate free products and the independence of a background
transcendence basis have been given here, without using a first-integral test in the new field.

The two different uses of the middle should be distinguished. In one comparison the
\emph{entire} middle is fixed. In the other only its right-hand part is fixed, so that the first
step can be changed. The lines change as follows.
\[
\begin{array}{ccccc}
   A & L_- &\xrightarrow{\ \ M\ \ }& L &\xrightarrow{\ U\ }\ L_B \quad B\\
   A'& L_+ &\xrightarrow{\ \ M'\ \ }& L &\xrightarrow{\ U\ }\ L_B \quad B
\end{array}
\]
Here \(L_B\) is the ray of the last marking, and \(M'\) uses the other choice on the common ray
\(L\). Read the upper arrow forward and the lower one backward. All data of \(U,B\) cancel from
this optical comparison. They may still occur as coefficients in the algebraic identification of
\(A,A'\). This is why Section~\ref{sec:14} treats extra parameters in the algebraic case, and
why Sections~\ref{sub:15:4}--\ref{sub:15:5} below check the residue fields in the nonalgebraic
case.

\subsection{The same choices near ordinary grazing}\label{sub:15:2}

We describe a formal place of the two choices. Use a generic ordinary nonisotropic tangent to
\(M\). For a quadratic power, choose its initial order and write \(n\ge1\) for its number of
advances, so reversal of the root order gives its inverse. For any other step set \(n=1\).
As noted in Section~\ref{sub:14:2}, when \(M\) is algebraic this grazing ray lies on a proper
divisor of ray space. In that case descent to \(E_0=HH'\) has already been performed at a
generic tangent of \(A\) (whose ray is generic), so at grazing of algebraic \(M\) only \(E_0\)
and the descended finite extension are used, without specializing the original background \(G\).

At a recentered ordinary tangent there is a double cover of the ray space selecting the nearby
contact. Use coordinates \((x,w)\) on this cover in which the ray has coordinates \((x,z=w^2)\),
with \(x\) along tangency. One way to produce them is to take the incidence equation on the ray,
solve its derivative for the critical position and center the position there. The remaining
dependence on the position increment is a square times a unit, absorbed by a square root of the
unit. The critical value is a smooth defining equation of tangency since a perpendicular shift
of the ray changes this value to first order. All formal constructions take place over a
coefficient field enlarged algebraically as necessary. Write \(T\) for reflection at the marked
point followed by selecting the \emph{other} near contact on the reflected ray.

On this cover \(T\) is regular, fixes \(w=0\) pointwise and has the form
\begin{equation}\label{eq:15:3}
x_1=x+w c(x)+O(w^2),\qquad w_1=w+O(w^2),\quad c(x)\ne0 .
\end{equation}
To see the sign, the normal component of unit incidence is a local parameter times a unit.
Reflection at the marked point negates it. The two roots on the same ray exchange that parameter
to first order with a minus sign. For the displacement of the ray the first-order motion is a
nonzero change of direction along the normal at fixed contact to first order in the evaluation
of the line difference. It is the characteristic of the tangency hypersurface, by the symplectic
calculation of Section~\ref{sec:14}. In particular \(T^j\) has first displacement \(j c\) for
each positive integer \(j\). Restricted to rays with a chosen root off grazing all the maps are
symplectic in oriented local coordinates.

The map \(L_-\mapsto L_+\) in \eqref{eq:15:2} is represented by \(T^{2n}\) near this tangency.
For one step, the two marks on \(L\) are the reflected contact and the second near hit, so this
is just two successive reflections. For a quadric power the two root choices at the middle cut
are the two inverse advances of length \(n\), giving the stated power. The representations have
the required generic fields for the following reasons.

\begin{itemize}
\item For a nonquadric algebraic mirror the ordered pair of distinct contacts on the middle line
has one irreducible generic field, by double transitivity or directly by the two-point chord
parametrization. The two neighboring contacts give this generic field since the direction of
their small displacement ranges over an open chart of all tangent directions and the first
position varies freely. This is the same independent-increment calculation as at the end of
Section~\ref{sec:3}. For a quadric the ordered cover is already the one-mark cover.
\item For nonalgebraic \(M\) the two near hits on \(L\) give the independent product of their
individual jet fields, by that same calculation including recentering. This realizes precisely
the free two-incidence product used in \eqref{eq:15:2}. Indeed from the first incidence the
second height is transcendental by the independent positions of dimension \(d\), while the line
through the first position adds only \(m\). Equivalently the product has, at all sufficiently
large finite truncations of individual dimensions \(h_1,h_2\), dimension \(h_1+h_2\), the free
two-incidence dimension. The background \(G\) may be taken with independent relative
transcendence basis at grazing, because the tangent line of \(M\) is generic in full ray space.
Its Taylor-transported basis remains independent even over both near contacts by the
lowest-order argument in Section~\ref{sec:3}.
\end{itemize}

For the second assertion, any algebraic choices of background compatible at the generic cut lift
by Taylor substitution. The freedom of the individual incidence over the ray field ensures that
such a construction embeds the specified compositum. Each identity in \eqref{eq:15:2} uses only
finitely many derivatives.

We use the following implication of \eqref{eq:15:3}. If a regular formal submanifold, a formal
ideal, or a regular subbundle in the tangent or cotangent bundle of the cover is invariant under
\(T^j\) for a nonzero integer \(j\), it is invariant under \(T\). For ideals use the maps on
finite Taylor quotients centered at a point on \(w=0\). They are unipotent since the linear part
is unipotent, as are its symmetric powers. An invariant subspace for a nonzero power of a
unipotent operator is invariant under the operator, by the finite binomial polynomial for the
root with eigenvalue one. Passing to all Taylor orders proves the assertion since formal ideals
are closed in the maximal-ideal topology. For subbundles apply this to the corresponding
total-space ideal at zero in the fiber. The lifted map again has unipotent linear part. For a
formal distribution one may use either its annihilator or its tangent subbundle.

\subsection{A marked subspace through the grazing place}\label{sub:15:3}

Suppose now either \(M\) is algebraic or \(J_A\) has infinite transcendence degree. In both
cases use \eqref{eq:15:2} and Section~\ref{sec:14}, with \(Q,Q'\) the positions on \(A,A'\). We
have
\begin{equation}\label{eq:15:4}
d(T^{2n})^{-t}\mathcal W(Q,L_-)=
                          \mathcal W(Q',L_+).
\end{equation}
The differentials in this display are on the ray spaces, on regular sheets. In the algebraic
case use the descent of that section with \(E_0=HH'\), omitting \(G\) in the grazing
construction. We need only algebraicity of \(Q'\) and its jets over \(E_0(J_A)\), and their
individual freedom over \(E_0\). In the other case \(G\) is retained. The choice of \(W\) is the
same for the two occurrences of the label.

We first check that a generic transverse \(Q\) can be used at the grazing place. Let \(P\) be
the limiting point of \(M\). Take \(Q\) on its tangent line with a new independent scalar
parameter, and independent individual jets of \(A\) over this position. For nonalgebraic \(M\)
the tangent ray is generic, so the assertion follows at once. For algebraic \(M\) the position
\(Q\) is generic in the whole ambient space. Indeed varying the point along the tangent
hyperplane to \(M\) and then varying that hyperplane with nonzero second form gives the full
rank, using a generic displacement from the point of contact. There is a transverse choice. The
tangent directions from generic \(Q\) to a nonlinear algebraic mirror cannot all lie in a
hyperplane through \(Q\).

Otherwise all components of the direction hypersurface would be that hyperplane. At their
generic contacts the normals of the viewing hypersurface are exactly the tangent hyperplanes to
\(M\) through \(Q\), by the rank-one conormal formula. These would thus all be the same. But the
general hyperplane section of the dual variety corresponding to \(Q\) cannot consist of a single
point. For a curve this would give degree one by generic reducedness, and a linear dual curve
cannot be the dual of a nonlinear hypersurface. Generic components give ordinary tangencies here
by the ordinary tangent incidence parametrization (the exceptional incidences have smaller total
dimension). Therefore we can choose a generic component with \(Q\) transverse to \(A\), with its
full individual field and with all the required independent parameters.

In both cases the input incidence is correctly embedded by the grazing expansion. Over the
middle grazing data the height and a basis of the remaining \(A\) jets over position retain the
full relative transcendence degree in residue. When \(M\) is nonalgebraic, this independence can
be taken already over the initial coefficient field of its single tangent jet, tangent direction
and background, hence also over the field of the two near contacts expanded in \(w\). For the
algebraic case the same statement holds with its tangent data.

In detail, use the independent position parameter along the line and a transcendence basis of
the graph jets over position. A polynomial relation of least transverse order among their series
would contradict independence in residue. This is still true on adjoining arbitrary Laurent or
Puiseux coefficients algebraic over the original middle tangent parameters, without the new
input data. The remaining algebraic choices give the required field by the free incidence
property, or by equality of dimensions on finite truncations. These basis arguments require no
finite bound on the jets.

At \(w=0\) the projection of \(Q'\) cannot have differential rank \(m-1\). The proof of
Section~\ref{sec:3} applies to the rays \(L_+\) here, whose hypersurface at zero is tangency to
\(M\). That alternative would mark the conormal by a point of rank \(m-1\), whereas its unique
mark is \(P\), of rank \(m\). With rank \(m\) the final graph is regular in the sense of the
Taylor formula there. If tangent, its point is \(P\), and its recentered limiting graph is the
recentered \(M\) by equality of positions and full graph rank on the divisor. The final position
would be either of the two nearby contacts on that graph.

Each has a series with coefficients determined just by the middle grazing data, by
\eqref{eq:15:3}. This contradicts freeness, since the \(A'\)-height is transcendental over the
middle, but algebraic over the middle with the free input data. The independent input basis in
the preceding paragraph would stay independent over the middle with this height, a
contradiction. The same argument works when the middle consists of \(G,H,H'\), all expanded
using coefficients independent of that basis. In particular the limiting \(Q'\) differs from
\(P\) and is transverse.

Take any generic nonzero input covector of \eqref{eq:15:4}. In the coordinates \((x,z)\) of
\eqref{eq:15:3} its components can be taken regular, varying only by \(O(w^2)\) at fixed \(x\),
since the input graph is transverse. Identify it with a tangent vector by the symplectic form.
The derivative of \(T^{2n}\) on the ray, written at \(z=w^2\), has the form
\begin{equation}\label{eq:15:5}
I+O(w)+\frac{V(x,w)\otimes dz}{2w},
     \qquad V(x,0)=2n(c(x),0).
\end{equation}
If the limiting vector has nonzero \(dz\)-component its image tends projectively to the
characteristic of the grazing hypersurface of \(M\). Equivalently the image conormal tends to
the conormal marking \(P\), impossible by \eqref{eq:15:4} and \(Q'_0\ne P\). Hence the component
vanishes at zero, and is \(O(w^2)\). Formula \eqref{eq:15:5} now gives the original covector in
the limit, so
\[
Q'_0=Q_0.
\]
The input position has rank \(m\) along the grazing divisor. Indeed a loss of rank would make it
the mark of that divisor by the same evaluation argument, whereas \(Q_0\ne P\). Thus the two
actual recentered graph germs agree at this place by the Taylor formula, and \(Q'\) is the
transverse continuation of the same graph as \(Q\) on the new ray.

Consequently \eqref{eq:15:4} expresses invariance of a single formal cotangent subbundle under
\(T^{2n}\). Pull it back to the cover for this purpose. Its rank does not drop at zero since no
nonzero covector in it is a multiple of \(dz\), by the different marked points. The chosen
subspaces are rational in finitely many individual jets, generic at the center, and use the same
rational rule on the identical graph germs. By unipotence it is invariant under \(T\) itself. In
particular the \emph{single} reflection at \(M\) sends every nonzero input
covector in \eqref{eq:14:2} to a rank-one covector. This holds on the
generic incidence with a free \(A\) position, by the embeddings above.

We shall also use what \eqref{eq:15:5} says at grazing itself. Let \(u_0\)
be the unit tangent direction at \(P\), and \(n_P\) a unit normal. Then
\begin{equation}\label{eq:grazing-orthogonality}
 \xi\cdot n_P=0
 \qquad(\xi\in W_{Q_0}\cap u_0^\perp).
\end{equation}
Indeed, vanishing of the \(dz\)-component of the symplectic dual says that
the covector annihilates the characteristic. The latter turns the line
about \(P\) with velocity proportional to \(n_P\). Evaluating at
\(Q_0=P+\ell u_0\) gives a nonzero multiple of
\(\ell\,\xi\cdot n_P\), with \(\ell\ne0\). The assertion for generic
covectors extends to the whole subspace by linearity.

\subsection{The finite-dimensional case with nonalgebraic first step}\label{sub:15:4}

Now suppose \(M\) is nonalgebraic and \(h_A=\operatorname{trdeg}J_A<\infty\) over \(\mathbb C\).
We have \(h_B=h_A\), since the common relative dimension in \eqref{eq:15:1} is \(h_A-m=h_B-m\).
The main issue is to prove an identity of graphs when the two choices of \(M\) coalesce.
Meromorphicity of the switched contact by itself would not identify the graphs.

First take the incidence \(H\) at grazing over the common ray \(L\), with the jets of \(M\) and
the tangent direction generic. The ray is algebraically generic, by Section~\ref{sec:3}. Denote
the tangent field by \(T_M^0\) and take
\[
E^0=T_M^0 G,\qquad F^0=E^0(J_B)
\]
in the residue. Here \(G\) is chosen with independent relative transcendence basis over the
common ray and any compatible algebraic sheets. The incidence of \(B\) on the far side of \(G\)
is taken freely even over \(E^0\), possible by regularity. In particular
\(\operatorname{trdeg}_{E^0}F^0=h_B-m\).

Use the marked chart of Section~\ref{sec:3} on \(L\) at \(M\), with transverse variable
\(\nu=1-\nabla f_M\cdot a_L\), where \(a_L\) is the slope vector. The coefficient field at this
step is \(F^0\). Keep the marked point and free slopes fixed and Taylor transport \(G,J_B\)
along the line. This realizes the original field in \(F^0((\nu))\) by freeness of \(H\) over
\(G(J_B)\) and the coefficient-field argument there. The middle coefficients alone belong to
\(E^0\). The input \(L_-\) is obtained by reflecting \(L\) about the marked tangent. At
\(\nu=0\) it gives the ordinary tangent hypersurface of \(M\), of rank \(2m-1\) in the tangent
parameters. Off that divisor it has full phase rank. The two choices on \(L\) use the marked
point and the second near point of the same graph.

The limiting position of \(A\) is regular and transverse. The rank \(m-1\) alternative is
impossible by the unique conormal marking \(P\) of rank \(m\). With rank \(m\), tangency would
again give precisely the \(M\)-graph, so the two possible near hits on \(L_-\) have coefficients
determined just by the middle. As in Section~\ref{sub:15:3} this contradicts transcendence of
the \(A\)-height over \(E\), using now the independent basis of \(B\) in residue. Thus the
limiting graph is transverse, with every derivative regular in a suitable graph chart.

Write \(J_A^0\) provisionally for the field of the limiting \(A\) position and graph
derivatives. Every coefficient of the \(A\) data in \(\nu\) belongs to \(E^0(J_A^0)\). Indeed
the Taylor formula of Section~\ref{sec:3} has restored the entire graph, and now the line
intersects it transversely. The coefficients of the position follow by simple implicit solution
and those of the jets by graph translation. In this argument one may take tangential derivatives
at the generic point as in the coefficient-field construction there. The inverse rational
identification in \eqref{eq:15:1} now shows that
\[
E^0(J_A^0)=F^0 .
\]
For one inclusion the coefficients already lie in \(F^0\). For the other, expand each element of
\(J_B\) at the original marking as a rational expression in \(E,J_A\) and take its constant
term. A denominator of positive order is allowed, since the numerator and denominator have
coefficients in \(E^0(J_A^0)\) and the divisor order is finite.

Consequently the limiting incidence has full dimension \(h_A-m\) over \(E^0\). This proves its
freeness over the middle residue. More precisely, before inverting any jet denominators take the
algebra over the ray field generated by the \(A\) contact and its individual graph derivatives.
After base change to \(E^0\) it is a domain by regularity of the individual incidence. All
polynomial relations specialize. A nonzero kernel of evaluation would strictly lower
transcendence degree. Even with infinitely many generators one need only retain a finite
subalgebra containing a nonzero kernel element and lifts of an entire transcendence basis of the
image, possible because \(h_A\) is finite. We have proved in particular that every nonzero
individual denominator is invertible at this generic residue.

Now switch the two near \(M\) roots on \(L\). This substitution fixes the ray and the \(G,J_B\)
data. On the full series it is given by Taylor translation of the marked point and free slope
coordinates and by changing \(\nu\) to \(-\nu+O(\nu^2)\), with identity on residues. Applying it
to the expression for \(A\) over \(G,J_B,H\) gives precisely the expression for \(A'\) with
\(H'\) in place of \(H\). The two contacts are therefore on the \emph{same} recentered
\(A\)-graph. Indeed the translation of \(A\) along all tangential variables is the graph
translation by its differential identities. The expansion in \(\nu\) above is also on that
graph. Applying the switch changes its center by a formal increment with zero constant term, so
the graph remains the same by composition of Taylor expansions.

In particular use \eqref{eq:15:2} to express \(A'\) rationally in \(A,H,H',G\) instead. Every
coefficient of the resulting Laurent calculation is now an identity over the free transverse
\(A\) incidence on the tangent ray with background \(E^0\). The two near marks \(H,H'\) have the
expansions of Section~\ref{sec:3} with coefficients in \(T_M^0\). The background uses just
\(G\), and \(A\) is followed on \(L_-\) by transverse implicit solution from its residue. These
are identities at the \emph{generic} tangent of \(M\). They do not yet imply regularity at a
further tangency.

\subsection{The intersection of two ordinary folds}\label{sub:15:5}

Choose ordinary generic tangencies of \(A\) and \(M\) over \emph{one generic ray}, with
independent relative transcendence bases and any compatible algebraic sheets. Both tangent
families dominate line space. Assume their conormals on ray space are linearly independent
there. Use the corresponding recentered formal mirror germs. We will prove that a single
reflection in \(M\) carries the local tangent-line hypersurface of \(A\) into itself, with the
choice near the given grazing. This is stronger than the rank test.

Let \(D_A,D_M\) be local smooth discriminant coordinates in ray space as in
Section~\ref{sub:15:2}, with vanishing sets the two tangent hypersurfaces. Complete these to
formal coordinates, using the conormal independence. On the input ray \(L_-\) take the two
contacts by
\[
D_A=a^2,\qquad D_M=w^2 .
\]
The joint cover is a regular formal power series ring \(R\) in \(a,w\) and the remaining
independent coordinates, over an enlarged coefficient field. Use the \(M\)-advance twice to
construct \(L\) and \(L_+\) and the two marks of \(M\). The background \(G\) is transported by
the middle ray \(L\), regular at the generic center. Thus the switched formula for \(Q'\) using
\eqref{eq:15:2}, with \(Q\) the initial \(A\) point, gives a quotient of elements
of \(R\). We check below that its denominator is nonzero in \(R\).

The distinction between two fields matters here. For instance
\(\sqrt{a^2+w}=a+w/(2a)+\cdots\) exists over
\(\mathbb C((a))[[w]]\), whereas \(a^2+w\) has odd valuation at its own
prime in \(\mathbb C[[a,w]]\). We have to obtain the switched coordinate
in \(\operatorname{Frac}R\) first. We shall use a completion only to check
the equation it satisfies.

Here is the dimension count behind the substitution. At the joint center, for finite jet
truncations of dimensions \(h_A,h_M\) and a background subfield of dimension \(g\) including its
ray, the specified initial data have dimension
\[
(h_A+m-1)+(h_M+m-1)+g-4m .
\]
The new independent fold variables recover two more dimensions, giving the full dimension for
the two transverse incidences and the background. For this count use incidence angles in the
rational graph charts, which are units times the two fold variables (normalization is
unnecessary). A relation of lowest total degree would contradict independence of their leading
linear forms over the joint residue. Already on \(w=0\), varying \(a\) restores the full
dimension for the one transverse \(A\) incidence with the \(M\) tangent data. Initial data here
involve the ray of \(G\) after the first reflection, equal to the input at \(w=0\). On this
divisor the required product is integral since \(A\) is free over the ray, and the background
and the tangent sheet are chosen as in Section~\ref{sub:15:4}.

If a tangent sheet correlates algebraically with the background, one can arrange exactly the
given sheet when carrying out Section~\ref{sub:15:4}, by taking the \(M\) contact freely over
the rest before specializing it. The relative dimension for \(B\) at that step is unchanged
since it is a free incidence over the final ray. Consequently the meromorphic coefficient
identities of Section~\ref{sub:15:4} apply at the generic point of \(w=0\) in the present chart.
In particular denominators of the switched expression that were nonzero as Laurent series there
are still nonzero. Reflection and the second near solution use only regular formal operations on
the \(M\) double cover. These dimension and coefficient arguments use finite subsets when a
field has infinitely many jets.

\begin{lemma}[Coefficient-field independence on the joint fold divisor]\label{lem:joint-fold-coeff}
Let \(\theta\) be the graph-coordinate and free-slope increments of the \(M\) mark on the middle
line \(L\), so that \((\theta,\nu)\) are regular coordinates on the \(M\) cover (with
\(\nu\) cutting out the same smooth divisor as \(w\)), and put
\(D(\theta,\nu)=D_A(L_-(\theta,\nu))\) and
\[
R=\mathbb C'[[\theta,\nu,a]]/(a^2-D(\theta,\nu)),\qquad
k_1=\operatorname{Frac}(R/(\nu)),
\]
over the enlarged coefficient field \(\mathbb C'\). Choose a relative transcendence basis of
\(G\) over the middle ray and a relative transcendence basis of the transverse \(A\) incidence
over its own ray \(L_-\). The following statements hold.
\begin{enumerate}
\item There is an embedding \(R\hookrightarrow k_1[[\nu]]\) fixing \(\theta\) and lifting the
selected residue root \(a\).
\item After restoring the parameter \(a\) on the divisor \(\nu=0\), the two chosen relative
transcendence bases are jointly algebraically independent in \(k_1\) over the translated \(M\)
tangent data, and remain jointly independent in \(k_1((\nu))\) over the field generated by the
two nearby \(M\) contacts \(H,H'\).
\item Consequently, the meromorphic coefficient identities of Section~\ref{sub:15:4} apply in
\(k_1((\nu))\), including when the original rational expression in \eqref{eq:15:2} has a pole at
the closed double-tangent center.
\end{enumerate}
\end{lemma}

\begin{proof}
Passing from the marked input line to the marked middle line at the same \(M\) contact is an
involution, regular also at grazing, so \((\theta,\nu)\) are regular coordinates and \(\nu\)
differs from \(w\) by a unit. By linear independence of the conormals, one partial derivative of
\(D(\theta,0)\) in \(\theta\) is a unit, so \(D(\theta,0)\) is a smooth parameter. Division by
the distinguished polynomial \(a^2-D(\theta,\nu)\) makes \(R\) free with basis \(1,a\) over
\(\mathbb C'[[\theta,\nu]]\). Since \(1\) and \(a\) are linearly independent modulo \(\nu\)
over \(\operatorname{Frac}(\mathbb C'[[\theta]])\), lifting the simple residue root \(a\) over
\(k_1\) defines a homomorphism \(R\to k_1[[\nu]]\) fixing \(\theta\), which is injective by
examining the least \(\nu\)-order of any element written in the basis \(1,a\).

At the closed double-tangent center alone, finite jet truncations have dimension one smaller
than on the divisor \(\nu=0\), so independence cannot be tested at the closed center. On
\(\nu=0\), however, restoring the parameter \(a\) restores the contact angle of \(A\) (whose
leading term is a unit times \(a\)) and hence the full transverse \(A\)-incidence dimension over
its ray \(L_-\), while the \(M\) tangent data and \(G\) are chosen as in Section~\ref{sub:15:4}.
Thus the relative transcendence basis of \(G\) over the middle ray and the relative
transcendence basis of the transverse \(A\) incidence over its own ray are jointly independent
in \(k_1\) over the translated \(M\) tangent data.

In the embedding \(R\hookrightarrow k_1[[\nu]]\), the series for \(H,H'\) use only the
translated \(M\) tangent data in their coefficients, and the two-point calculation of
Section~\ref{sec:3} applies with that slope parameter and fixed marked point on \(L\). A
nontrivial polynomial relation among the two relative bases over the two-contact field in
\(k_1((\nu))\) would, at lowest \(\nu\)-order, contradict their joint independence in \(k_1\).
To make the substitution explicit, clear the denominators in a
coordinate of \(Q'\) in \eqref{eq:15:2}, writing it as \(p/q\) in finitely
many regular chart entries of \(H,H',G,J_A\). Evaluate these entries
in \(R\) by the two near \(M\) solutions, the middle-ray translation
and the selected \(A\) root, respectively. Composition with
\(R\hookrightarrow k_1[[\nu]]\) gives exactly the Laurent calculation
of Section~\ref{sub:15:4}. Indeed the residual choices there agree,
and transport in \(\nu\) is unique by the simple-root and Taylor
identities over \(k_1\). The independence just proved and the free
products with \(G\) and the input incidence preserve every nonzero
denominator on these sheets. Thus the image of \(q\) is nonzero in
\(k_1((\nu))\), hence already in \(R\). Localization gives the desired
coordinate in \(\operatorname{Frac}R\), with the asserted Laurent expansion.
\end{proof}

In this completion along \((w)=(\nu)\) with the other variables in the coefficient fraction
field, the contact \(Q'\) must therefore be the near point of the \emph{given} \(A\) germ on
\(L_+\). We justify carefully the required square-root conclusion. Along \(L_+\) take an affine
coordinate \(s\) of the contact, centered at the common initial \(A\)-point. The equation of
this graph along a variable ray near the center is a unit times a monic quadratic in \(s\), by
formal preparation at the ordinary tangency. Its discriminant is a unit times \(D_A\).
Equivalently the quadratic can be obtained by taking the two formal solutions on the square-root
cover and forming their symmetric functions, which are even in its parameter.

The switched contact satisfies this \emph{polynomial} over the \(w\)-adic completion. Indeed on
\(w=0\) its constant term in \(w\) is the selected \(A\) contact, which is simple over the
fraction field in the other variables, and the transverse Taylor solution is the unique lift of
that root. This uses the recentering identity along the formal \(A\)-graph. It does not
substitute a meromorphic coordinate into a power series at a pole. Since the root lies in
\(\operatorname{Frac} R\), the polynomial identity holds in that field. The unit has a square
root after allowing algebraically closed coefficients. Integral closedness of \(R\) gives
\begin{equation}\label{eq:15:6}
D_A(L_+)=h^2,\qquad h\in R .
\end{equation}

Write \(S=\mathbb C'[[\theta,\nu]]\) for the single \(M\) cover.
The output ray uses only the two \(M\) steps, so \(D_A(L_+)\in S\).
Write \(h=h_0+a h_1\) in the free \(S\)-basis \(1,a\) of \(R\).
Modulo \(\nu\) we have \(h^2=a^2\) in the domain \(R/(\nu)\). Thus
\(h\equiv\pm a\) there, and \(h_1\equiv\pm1\bmod\nu\) by the same
basis. In particular \(h_1\) is a unit. Comparing coefficients of \(a\)
in \eqref{eq:15:6} gives \(2h_0h_1=0\), so
\[
                D_A(L_+)=D_A(L_-)\,h_1^2 \quad\text{in }S .
\]
Thus \(T^2\) preserves the principal ideal of the \(A\)-tangency on the
single cover. By the unipotence argument of Section~\ref{sub:15:2},
\(T\) preserves it as well.

\begin{itemize}
\item The symplectic pairing of the conormals at the original double tangent is zero. This
follows at once by differentiating the invariant equation in the root parameter of \(M\). In
affine notation, if the marks are distinct, it says that the two normals are orthogonal, because
the characteristic of the second tangency changes the direction by its normal about its mark,
which evaluated at the first mark gives the distance factor times the product of the normals.
\item At an ordinary generic \(A\) tangency with a free transverse \(M\) hit, the single
reflection carries its conormal to a rank-one covector. Indeed vary \(w\) with \(a=0\) to get
this statement at a regular ray of the tangent hypersurface, using the transported conormal of
the same \(A\) germ. This fills the full algebraic incidence for the rank-one identities.
Indeed, at the chosen joint center the \(A\) and \(M\) tangency data were independently generic
over the common ray, and \(w\) restores the remaining dimension. The \(M\) incidence is regular
over the line field, so its product with the individual \(A\) tangent data has no other generic
component.
\end{itemize}

If no pair of independent conormals can be selected, each mirror has exactly the same single
possible tangent flag over a generic line. Indeed independent relative choices and all conjugate
choices are permitted, and a projective conormal determines the whole flag. The flag is
therefore rational in the line. This last possibility is treated separately in
Section~\ref{sec:17}. A square in the series field in one variable alone would be insufficient.
The meromorphic identity on the joint cover is essential.

\subsection{If the two generic flags coincide}\label{sub:15:6}

In the last case of Section~\ref{sub:15:5} write \(q(L),H(L)\) for the rational flag and
\(\mathcal D\) for the hyperplane distribution it defines on ray space. The incidence of the
position, first derivative and a tangent direction has dimension precisely \(2m\), since it is
birational to ray space by this flag formula. Thus the first derivative is algebraic over the
position, and all subsequent derivatives follow rationally from the first jet. Indeed one
differentiates the finite separable first-jet equations in the graph directions. The two labels
coincide, since their first-jet images do, and the graph derivatives on this field are the
unique lifts of the prescribed derivatives of the position. In particular both individual fields
have dimension \(d\).

The distribution \(\mathcal D\) is integrable at a generic ray. Each actual formal hypersurface
of tangent lines is an integral hypersurface, and their initial rays are algebraically generic.
The bracket obstruction therefore vanishes identically. More explicitly, choose an affine ray
chart with the distribution spanned by \(\partial_{x_i}+b_i\partial_y\) for \(2m-1\) variables
\(x_i\). Brackets vanish since they are vertical and must be tangent along each such
hypersurface. The commuting formal flows give local coordinates \((x,z)\) with
\(\mathcal D=\ker dz\). At an ordinary tangency of \(M\), the formal hypersurface of tangent
lines is the leaf \(z=0\). Its mark is the map \(q\) there, of differential rank \(m\) on that
leaf.

Use \eqref{eq:15:2} and apply Section~\ref{sec:3} to \(A,A'\), with the two choices of \(M\) and
the background. At an input tangency of \(A\) this says the image distribution by \(T^2\) has
rank-one conormal. The output is either the rank \(m-1\) case of that lemma or ordinary graph
incidence with a limiting tangency. To see that it is the latter, take the near-contact
representation of the two \(M\) choices as in Section~\ref{sub:15:2}. It has the full generic
data, since the input \(A\) tangent jets are rational in their ray and impose no other
condition. Use the leaf coordinate \(z\) as discriminant for \(M\), absorbing a unit into \(w\).
The images of the leaves \(w^2=\text{constant}\) have parametrizations
\[
x\longmapsto T^2(x,w)
\]
projected to rays. At \(w=0\) this is the original parametrization of the tangent hypersurface,
still immersive. Hence its conormals are regular projectively at zero, and so are their unique
projective marks by the rank-one formula. The limiting mark is \(q\) on the leaf, of rank \(m\)
in \(x\). This rank persists generically by a nonzero minor. Therefore the rank \(m-1\)
alternative in the application of Section~\ref{sec:3} is impossible. In particular the output
graph jet is regular in the tangency specialization at \(A\) and the output line is tangent to
it.

The marked output flag is precisely \((q(L_+),H(L_+))\). The rational identities of the
individual tangent flags specialize because the graph jets are regular in an appropriate chart
and the output ray is generic. To check this in any such chart, clear the line denominators and
write the identities on tangent directions with one component eliminated by the nonzero normal
entry. They are polynomial identities on the individual graph jets, with no requirement to
invert an exceptional first-jet discriminant.

The ray is generic by the free middle data in \eqref{eq:15:2}. Thus \(T^2\) sends \(\mathcal D\)
to itself. On the cover its lift off \(w=0\) is \(\ker dw\), regular across zero. The unipotence
argument gives the same conclusion for \(T\). This proves the single-step rank-one condition
also in the coincident-flag case and gives the stronger invariance of a fixed direction field
needed in Section~\ref{sec:17}. The separate conclusion about the specialization at \(A\),
before replacing \(T^2\) by \(T\), will also be used there.

\section{Classifying the single reflection at a free position}\label{sec:16}

The two cases from Section~\ref{sec:15} have different input covectors, but both lead to the
optical equation of Section~\ref{sub:9:2}. We prove the needed classifications here. In both
cases \(A\) is nonalgebraic. Use \(Q,N\) at \(A\) and \(P,n,S,F_P\) at \(M\) as in
Section~\ref{sec:2}, with \(n\) unit and \(r=\operatorname{rank} S\ge1\). All incidence
calculations are at generic positions with the indicated jet fields.

Use coordinates at \(P\) with last axis \(n\), writing the chord direction and an ambient
covector as
\[
u=(v,1),\qquad w=(\alpha,b),\qquad b=-\alpha\cdot v.
\]
If the conormal with mark \(Q\ne P\) and covector \(w\perp u\) is carried to a rank-one conormal
by reflection at \(P\), then
\begin{equation}\label{eq:16:1}
S(\alpha-bv)=\lambda\alpha.
\end{equation}
This conclusion uses only the linearized reflection, not algebraicity. In the two cases here
\(v\) is generic over the individual data at \(P\). With \(b\lambda\ne0\), \(\lambda\) is not an
eigenvalue of \(S\), by projecting on the corresponding real orthogonal eigenspace. Then
\begin{equation}\label{eq:16:2}
1=v^t(\lambda-S)^{-1}S v,\quad
\alpha\in\operatorname{im} S,\quad
\lambda\alpha^t S^{-1}\alpha=\alpha^2+b^2,\quad
v_{\mathrm{im}}=\frac{1}{b}(\alpha-\lambda S^{-1}\alpha).
\end{equation}
Inverses of \(S\) are on its image. For fixed generic \(v\) this gives only finitely many
possibilities for the projective covector in this case.

We will need the dimension of the family of these covectors. The first
equation in \eqref{eq:16:2} is a nontrivial rational equation in
\(\lambda\), since its right side tends to zero at infinity. Once
\(\lambda\) is chosen, \(\alpha/b=-(\lambda-S)^{-1}Sv\).
Conversely, put \(\zeta=\alpha/b\). Then
\[
 \lambda=\frac{1+\zeta^2}{\zeta^t S^{-1}\zeta},
 \qquad v_{\mathrm{im}}=\zeta-\lambda S^{-1}\zeta .
\]
The denominator is generically nonzero. Indeed
\(v^t(\lambda-S)^{-1}Sv=1\) has simple roots at generic \(v\) away
from its poles. To check this, clear the distinct nonzero eigenvalue
denominators. At \(v=0\) the resulting monic polynomial has exactly
those distinct eigenvalues as roots. The derivative of the rational
function in \(\lambda\) at a root off the poles is
\(-v^t(\lambda-S)^{-2}Sv=-\zeta^t S^{-1}\zeta\).

Over the algebraic closure of the \(M\) data, \(v_{\mathrm{im}}\) has
\(r\) independent coordinates. Thus each choice of \([\alpha:b]\)
has transcendence degree \(r\) and fills the projectivization of
\(\operatorname{im}S+\langle n\rangle\). The corresponding hyperplanes
through \(P\) form the projective tangent space \(\mathbb T_x\) to the
actual Gauss image of \(M\) at its tangent hyperplane \(x\). Their common
annihilator is the homogeneous flat \(F_P\).

\subsection{A subspace marking a transverse contact}\label{sub:16:1}

This is the situation of Section~\ref{sub:15:3}. The full individual jets at \(P,Q\) are
independent, and we have a real subspace \(W_Q\) of covectors of dimension at least two,
containing \(N\), defined by the individual jet of \(A\). For every \(w\in W_Q\cap u^\perp\) the
reflected conormal has rank one. At the grazing place we have in addition
\eqref{eq:grazing-orthogonality}. We show that \eqref{eq:2:2} holds in
some order.

Choose generic \(w\) in the indicated intersection. This is an irreducible linear choice, so the
alternatives below are generic identities. The direction \(u\) is free over the \(M\) jet since
\(Q\) projects dominantly. It is also free over the \(A\) jet. For an algebraic \(M\) central
projection from the generic position \(Q\) is dominant and for a nonalgebraic \(M\) this is
immediate.

\subsubsection*{Vanishing multiplier}

If \(\lambda=0\), \eqref{eq:16:1} says that \(w-bu\) belongs to \(\ker S\). Thus
\[
W_Q\cap (Q-P)^\perp\subset
          V=\operatorname{dir}F_P+\mathbb C(Q-P).
\]
Move \(P\) on its flat while holding \(Q\) fixed. The right side stays fixed. The vectors
\(Q-P\) so obtained span \(V\). The restriction of \(W_Q\) to \(V\) must have rank at least two.
Otherwise some nonzero member of \(W_Q\) annihilates \(V\), and belongs to \(V\) by the
inclusion just proved, impossible by nondegeneracy over the real generic field. Consequently the
hyperplanes on the left span \(W_Q\), so \(N\in V\), as required.

\subsubsection*{Vanishing normal component}

If \(b=0\), then
\begin{equation}\label{eq:16:3}
n\in W_Q^\perp+\mathbb C(Q-P).
\end{equation}
For each fixed generic \(Q\) all infinitesimal rotations around \(Q+W_Q^\perp\) are therefore
tangent along \(M\). We need that conclusion with the possibly different flat \(F_Q\) of
constant tangent hyperplane of \(A\).

Here are details for formal mirrors. Let \(\mathfrak g\) be the linear space of affine
infinitesimal Euclidean isometries tangent along \(M\), regarded as a subspace of affine fields
over the constants. It commutes with independent coefficient extension, by the linear tangency
identities in the independent \(M\)-jet, and is closed under brackets by tangency. Choose an
orthogonal frame of \(W_Q\) on an algebraic extension. The generators of rotations in its
coordinate two-planes about \(Q\) belong to \(\mathfrak g\) after extension, as do their
derivatives in \(Q\), by linearity of its defining equations over the constants. For any varying
connected rotation \(R\) in this space about \(Q\), the infinitesimal field \((dR)R^{-1}\)
belongs to \(\mathfrak g\).

To see this, first take one coordinate rotation. In the exponential series its logarithmic
derivative is a sum of the derivative of the generator and iterated brackets with the generator,
allowing the angle to vary as well. Thus all Taylor coefficients lie in the same space. The
conclusion extends to generic angles by rationality in the half-angle parameter, and to products
by the product rule and invariance under conjugation by the generators' flows. Equivalently one
can use the generic product of coordinate rotations and Taylor expansion at the identity. The
logarithmic derivative condition is algebraic on the rotation group and its tangent bundle and
therefore persists at special products.

Write \(R_Q\) for reflection in the \(A\) tangent hyperplane. Its differential of motion
\((dR_Q)R_Q^{-1}\) is tangent along \(M\) as well. Indeed at a fixed test point \(p\) one can
realize \(R_Q p\) by a connected rotation of the kind just treated, depending on \(p,Q\).
Compose \(R_Q\) on the right with a hyperplane reflection through \(Q\) with normal in \(W_Q\)
perpendicular to \(p-Q\). This latter reflection fixes \(p\), and a nonisotropic such normal can
be chosen locally by the real generic condition and \(\dim W_Q\ge2\). Differentiate at fixed
\(p\), and evaluate at \(p=R_Q^{-1}P\) after differentiating. The value of the resulting
velocity at \(P\) is tangent by membership of the connected rotation's logarithmic derivative in
\(\mathfrak g\). The test is legitimate for generic \(P,Q\), since a generic chord does not have
zero projection on \(W_Q\), which contains the normal of \(A\). This proves the asserted
tangency without assuming that any two graphs with the same label are identical.

Now vary \(Q\) along \(A\). The resulting fields are, up to a nonzero scalar, rotations about
\(Q\) in the planes of the normal and each vector of the image of its shape operator. Their
brackets generate all rotations fixing \(F_Q\) pointwise. Hence the analogue of \eqref{eq:2:2}
holds with names reversed.

\subsubsection*{Nonzero multiplier and normal component}

Suppose \(b\lambda\ne0\). The finiteness of the possible projective covectors forces
\(\dim W_Q=2\). Represent the two-plane by a nonzero decomposable skew matrix \(\omega_Q\), so
that
\[
w\sim\omega_Q u .
\]
The plane is algebraic over the position \(Q\). Indeed, for two independent generic choices of
\(M\) jet, the resulting projective vectors are algebraic over these jets and \(Q\), by
\eqref{eq:16:2}. They span \(W_Q\), because each chord direction is generic over the \(A\)-jet
and the two choices are independent. A transcendence basis of the two extra jet fields stays
independent over the full \(A\)-jet. Thus each normalized Plücker coordinate of \(W_Q\) is
algebraic over \(Q\) alone.

Hold the \(M\)-jet fixed and put \(Q=P+t u\) for generic \(u=(v,1)\) and independent \(t\). The
projective vector \(\omega_Q u\) is independent of \(t\) on an algebraic branch, by the
finiteness in \eqref{eq:16:2}. As \(t\to0\) the projective plane \(W_Q\) has a limit defined
algebraically over \(P\), independent of the free direction. When \(P\) is generic in ambient
space this follows by simple algebraic continuation. When \(P\) is the generic point of an
algebraic hypersurface, the \(t\)-valuation on \(\mathbb C(Q)\) is exactly its divisorial
valuation by transverse incidence. The residues of ratios of minimal-order Plücker entries are
algebraic over the hypersurface field, by finiteness of the extension or the initial term of
their algebraic equation normalized at that valuation. Take a representative \(\omega_0\) of
this limiting plane. Since \(u\) is free, \(\omega_0 u\ne0\). Thus \(w\sim\omega_0 u\).

The plane represented by \(\omega_0\) is defined over the algebraic
closure of the \(M\) data. Thus \([w]\) lies on a fixed projective line
over that field. By the dimension calculation following \eqref{eq:16:2}
this forces \(r=1\).

Now use the ordinary grazing place of Section~\ref{sub:15:3}. Work with
an unscaled chord direction, regular and nonzero at grazing. On the
transverse incidence \eqref{eq:16:2} gives
\[
 W_Q\cap u^\perp\ \subset\ \operatorname{im}S+\langle n\rangle .
\]
This inclusion specializes. The \(M\) jet is still generic, so the right
side has constant dimension two. On the left the kernel of evaluation
on the direction stays a line because \(N\in W_Q\) is transverse even
at the limit. Equivalently one can use a basis of \(W_Q\) and solve for
the coefficient of \(N\) before taking residues. No denominator from
the chart \(u=(v,1)\) occurs in the inclusion.

At the limit \(u_0\) is tangent and \(u_0^t S u_0\ne0\). Thus the
one-dimensional image of \(S\) is not perpendicular to \(u_0\), and
the only line in the right side perpendicular to \(u_0\) is
\(\langle n_P\rangle\). This contradicts
\eqref{eq:grazing-orthogonality} since \(n_P^2=1\). It also covers the
plane, where the shape operator already has rank one.

\subsection{A single conormal at tangency}\label{sub:16:2}

Here both \(M\) and \(A\) are nonalgebraic. Use Sections~\ref{sub:15:5}--\ref{sub:15:6}. At a
generic tangent of \(A\), with \(M\) freely marked on the tangent line, \eqref{eq:16:1} holds
with \(w=N\). We show that the symmetry criterion holds in one order, or the two mirrors descend
to a common active plane with the same single rational tangent flag on each generic line.

We spell out the incidence used to vary the positions. On the product of the two jet varieties
the one constraint is
\[
                   y(P)=0,
\qquad y=\text{tangent hyperplane at }Q .
\]
Use the actual Gauss germs when differentiating and write \(Y\) for the Zariski closure of the
hyperplanes \(y\). The \(A\)-tangent incidence is generic over ray space, and the single regular
\(M\) incidence over that space gives an integral product. One may take \(A\) data first and
\(P\) generic in its hyperplane, with individual \(M\) jets over \(P\). This is just choosing
the direction in the tangent plane freely, choosing the position along it and then the remaining
jets. Conversely for generic \(M\) data the directions \(v\) are generic, by dominance of the
\(A\) tangent family. All generic hyperplanes of \(Y\cap P^\perp\) occur. Indeed in the
incidence of \(y\in Y\) and ambient \(P\in y\) one has generic \(y\) and a free point of its
hyperplane.

Lifting the generic points to the jets imposes no further condition on these position
parameters. To see that no desired component is lost, a proper exceptional set of \(y\)'s in
\(Y\) gives smaller total dimension by the hyperplane fibers, and likewise a proper fixed
exceptional position set cannot contain the generic hyperplanes. For the lift, one can take
generic \(A\) data over \(y\) and independently generic \(M\) data over \(P\) in any compatible
algebraic extensions. The line is generic by the first description and the regular incidence
product gives the stated identities. These statements can be checked at finite jet orders. In
particular the case distinction in \eqref{eq:16:1} is made on one integral generic incidence.

If \(\lambda=0\), the vector \(N-bu\in\ker S\) pairs with \(N\) to give \(N^2\ne0\). Thus \(y\)
cuts the flat \(F_P\) transversely. We obtain
\[
N\in\operatorname{dir}F_P+\mathbb C(Q-P)
\]
for independent jets, as in Section~\ref{sec:9}. To detail the release of the constraint, use
the Gauss germ coordinates of Section~\ref{sec:2}. The jet of \(M\) consists rationally of this
germ and the position on its flat. The flat coordinates are freely variable over the germ data.
The one constraint on that position is solved by a transverse affine coordinate on the flat.
Hence it imposes no relation on the generic Gauss germ data and the \(A\) jet. Equivalently the
constrained incidence has codimension one and its fibers over the latter data have exactly the
dimension of the flat minus one. The displayed span is unchanged on moving within the flat. This
gives interchange.

If \(b=0\), all the hyperplanes of \(Y\cap P^\perp\) annihilate the vector \((n,0)\) in
homogeneous coordinates. They span the cut hyperplane in the linear span of \(Y\), by the
hyperplane-section argument of Section~\ref{sub:9:3}. Here \(P\) is even a generic ambient
point. Thus \((n,0)\) is in the span of \(P\) and the annihilator of \(Y\). The latter
annihilator lies in the homogeneous flat \(F_Q\), since it annihilates the actual Gauss map and
all first derivatives. This gives the symmetry with names reversed for independent \(P,Q\),
since the condition involving just \(Y\) and the \(M\) data no longer uses any chosen \(Q\).

\subsubsection*{Reduction of the remaining case}

Suppose \(b\lambda\ne0\). Then \(y\in\mathbb T_x\), with \(x\) the tangent hyperplane to \(M\)
at \(P\). Equations \eqref{eq:16:2} show that as \(v\) varies these hyperplanes fill
\(\mathbb T_x\). Consequently
\[
Y\cap P^\perp=\mathbb T_x
\]
on the generic section, of projective dimension \(r\). In particular \(Y\) is the entire
projective linear space \(\Pi\) of dimension \(r+1\) spanned by it. Indeed its dimension is
\(r+1\) and the section spans the hyperplane cut in its span. This fixed dual space also
contains the tangent hyperplanes \(x\) of \(M\). Since the normal coordinates are real, the
common reduction to the quotient by the annihilator of \(\Pi\) is defined over the reals. The
formal mirrors are pulled back from hypersurfaces on this projective quotient of dimension
\(r+1\). In particular the actual Gauss rank of \(A\) is at most \(r\). At \(P\) the kernel flat
of \(M\) is the projective fiber of this quotient, since its annihilator is \(\Pi\cap P^\perp\).

\subsubsection*{Rank at least two}

Assume \(r\ge2\). Fix a generic \(y\) and a generic point \(P\in y\) with the individual jets of
\(M\). The projection of \(Q\) to the active quotient lies on a single line through the
projection of \(P\) specified by \eqref{eq:16:2}. This line is determined by \(y\) and the \(M\)
data alone. In fact \(\lambda\) is determined by the third formula of \eqref{eq:16:2}, and the
kernel component of the chord direction is killed by the projection.

The projected position \(Q\) is algebraic over \(y\). To verify this take two generic choices of
\(P\) in the hyperplane, with the \(M\) data, independently of the \(A\) data over \(y\). The
projected positions of the two \(P\)'s are generic in the projected hyperplane, of dimension
\(r\ge2\). They are not collinear with the projected \(Q\) by this independence. Thus the two
prescribed lines recover the latter point by intersection. The auxiliary independent choices do
not lower transcendence degree over \(y\). This proves algebraicity.

It implies that the \emph{actual} Gauss rank of \(A\) is \(r\). Indeed its projected position
has actual differential rank \(r\) on the formal graph, and differentiation of the algebraic
position equations bounds that rank by the Gauss rank. The latter is at most \(r\), as already
noted. Its formal dual is therefore a hypersurface germ of dimension \(r\) in \(\Pi\), with
nondegenerate second fundamental form. For example the pairing with the projected position is
represented by the nonsingular matrix in \eqref{eq:2:1}.

In the hyperplane \(\mathbb T_x=\Pi\cap P^\perp\), use the normal coordinates \((\alpha,b)\)
above. On the actual dual germ through \(y\), cut by this hyperplane, the function
\begin{equation}\label{eq:16:4}
\frac{\alpha^2+b^2}{\alpha^t S^{-1}\alpha}
\end{equation}
is constant. Here the jet at \(P\) is held fixed. Indeed for a tangent variation \(\delta y\)
within the section, the differential of the quotient is proportional to
\[
(\alpha-\lambda S^{-1}\alpha)\cdot\delta\alpha
              +b\,\delta b .
\]
By \eqref{eq:16:2} this is proportional to \(\delta y(Q-P)\), with homogeneous displacements
understood, and both \(\delta y(P)\) and \(\delta y(Q)\) vanish. The second equality is the
Gauss incidence identity on the actual \(A\)-graph. This reasoning holds along the recentered
section, which is transverse in the dual germ since the projected \(P\) differs from the
projected \(Q\), and all the generic jet identities hold on its Taylor expansion. More
explicitly one may first recenter at independent jets subject to the single incidence equation,
then solve that equation for one \(A\)-graph coordinate with nonzero partial, keeping the \(M\)
jet fixed.

Polynomial identities in the incidence field continue under this substitution because the
incidence is locally the generic hyperplane equation in free position data, with simple
algebraic lifts on chosen finite truncations. Alternatively apply the tangent combinations of
graph derivations killing the incidence equation, obtained by implicit differentiation. They act
on its local ring near the generic center and hence differentiate the quotient identity to all
orders.

It follows that the generic hyperplane sections of this formal dual through its center are
quadric germs. The equation obtained from \eqref{eq:16:4} has nonzero differential there, since
the displayed differential is proportional to the nonzero projected chord evaluated on forms
through \(P\). The genericity here is with respect to \emph{all} hyperplanes of \(\Pi\) through
\(y\), since \(P\) was a generic point of \(y\) even with the individual \(A\) jet fixed.

We recall why these sections force a quadric. Recenter in affine graph coordinates on the dual
hypersurface. In every generic tangent direction the plane spanned by that direction and a
generic complementary direction cuts a conic, by further generic linear section. Alternatively,
and to include the case \(r=2\), use the following argument with the planes through the generic
point. On a graph \(Z=f(X)\) through zero with horizontal tangent, the restriction to a plane
spanned by \((v,0)\) and \((w,1)\) is determined by
\[
z=f(tv+zw).
\]
For all generic \(v,w\) this is a conic, since the plane lies in generic hyperplanes of the kind
just proved. This follows by first choosing a generic hyperplane and then a generic two-plane
within it, the flag space projecting dominantly to two-planes. In particular the coefficients
\(z_j\) of \(t^j\) obey the conic identities. We give the elementary coefficient check in the
next paragraph, since conicity of a single section does not identify its ambient quadric.

At \(w=0\) we have \(z_2=B(v,v)/2\) and \(z_3=C(v,v,v)/6\) with \(B,C\) the second and third
derivatives. A regular conic graph with \(z_2\ne0\) satisfies \(z=z_2t^2+a t z+b_0 z^2\).
Comparing orders three through five gives
\[
z_5 z_2^2-3z_3 z_4 z_2+2z_3^3=0 .
\]
The identity extends to \(w=0\) by polynomial dependence of these coefficients on the plane. On
setting \(B(v,v)=0\) it gives \(C(v,v,v)=0\). Since \(B\) has rank at least two and is
square-free, the cubic is divisible by this quadratic. This reasoning is at the generic jet and
holds at all generic recenterings. The differentiated graph argument in equations
\eqref{eq:6:2}--\eqref{eq:6:3} and the following integration, now makes the dual a quadric. The
projected graph itself is then the dual quadric, by the full Gauss rank and the incidence
equations. Its pullback is algebraic, contradicting the nonalgebraic label of \(A\). Constant
extension in this calculation is harmless by the recentering rank criterion.

\subsubsection*{Rank one}

If \(r=1\), the fixed plane \(\Pi\) gives exactly the Euclidean or spherical active plane
described in Section~\ref{sub:6:7}. Both mirrors descend to nonalgebraic curves there. A
generic line projects isomorphically to its active line, so two distinct points on it have
distinct projected points. On a shared generic tangent, the two ambient normals are parallel.
For the Euclidean case both belong to the active two-space and are perpendicular to the active
direction. For the spherical case they are perpendicular in the active three-space to the
two-dimensional linear space representing the active line. They are nonisotropic at generic
choices.

If any two independently chosen tangent flags on that line were different, their marks would
have to be distinct, since their normals are parallel. Their conormals would be independent,
with \emph{nonzero} symplectic pairing. This contradicts Section~\ref{sub:15:5}. Thus only the
coincident rational flag of Section~\ref{sub:15:6} can occur. It is excluded in
Section~\ref{sec:17}.

This concludes the geometric alternatives. In the case of a marked subspace or of two
independent generic tangent flags, a surviving pair must be interchangeable by the symmetry of
Section~\ref{sec:2}. The coincident-flag alternative has been reduced to a two-dimensional
calculation.

\section{The common tangent flag in an active plane or sphere}\label{sec:17}

We treat the last possibility of Section~\ref{sub:16:2}. The two mirrors have the same
nonalgebraic label, with a common active Euclidean plane or a projective plane with the unit
sphere as local cover. We work with active lines, meaning ordinary lines or great circles up to
reversal. Their projective line space is a plane in either case. The common label determines a
rational center \(Y(L)\) on each generic active line. At a generic tangency the center is the
actual tangency point.

To justify passage to the quotient, the position along the fiber of the active projection is
free over the active curve jet, by moving on that fiber at a fixed active position. The graph is
locally the full pullback of the active curve. This gives the product assertion at generic jets
just as for the flat in Section~\ref{sec:2}. A generic ambient line over the active line
projects isomorphically onto it, and each active flag would give its own unique lift on that
line, with the corresponding hyperplane pulled back.

The single rational flag of Section~\ref{sec:15} thus forces a unique generic active one,
rational by separability. The conormal hyperplane on ambient rays is exactly the inverse image
under projection of the pencil direction with center \(Y(L)\). This follows by differentiating
the projected line at the marked point. The active reflection is independent of passive data, so
Section~\ref{sub:15:6} implies that its derivative preserves this rational direction field.

\subsection{The mirror and propagation equations}\label{sub:17:1}

Write \(K=0\) for the plane and \(K=1\) for the unit sphere. Work in a local orthonormal frame.
The rational center map on the line plane has dominant image, since the nonalgebraic position is
generic in the active plane. At a generic position \(P\) there are finitely many, say \(r\ge1\),
unramified choices of tangent line parameterized by the inverse images of \(P\). They are actual
choices of jets of the label by the birational flag description. Indeed every generic line is
the tangent of the generic jet, and the rational tangent center recovers the first jet, which
determines all higher ones. Their directions are nonisotropic with nonzero geodesic curvature,
since the original real nonalgebraic graph has these properties at the generic point.

Locally write one tangent as \(t\) with angle \(\beta\), normal \(n=Jt\) (positive quarter
turn), and
\[
\nabla_t t=k n,\qquad \nabla_n t=w n .
\]
The notation uses covariant derivatives. Directional derivatives of the angle are taken in a
frame parallel at the evaluation point. In particular
\begin{equation}\label{eq:17:1}
[t,n]=-k t-w n,\qquad n k-t w=k^2+w^2+K.
\end{equation}
The second identity follows by applying the curvature commutator to \(t\), with
\(R(t,n)t=-K n\). The integral curves in direction \(t\) give the actual formal curve jets by
the graph differentiation identities.

For a line through \(P\) use a unit direction \(u\) of angle \(\alpha\), and write
\(c=\cos(\alpha-\beta),\ s=\sin(\alpha-\beta)\). Define the rational function \(F_P(\alpha)\) by
expressing the center projectively as
\[
Y(L)=[F_P P+u].
\]
For the Euclidean case use homogeneous position and direction vectors, the latter with final
entry zero. On the sphere use the unit position vector in three-space and its tangent unit
vector. Thus \(F_P\) is the inverse signed distance in the plane, or the cotangent of the signed
arc on the great circle. It is odd under reversal of \(u\).

The pencil through the center consists to first order of variations satisfying
\(d\alpha=s F_P(\alpha)\,d\ell\) for a contact displacement \(t\,d\ell\). In this formula the
angular derivative is measured by parallel transport. Indeed project the variation of the center
formula onto the perpendicular to \(u\) within the tangent plane. The component of \(t\) there
is \(-s\). Reflection replaces \(s\) by \(-s\), and the reflected angle has derivative
\(2k\,d\ell-d\alpha\). Hence preservation of the pencil direction is exactly
\begin{equation}\label{eq:17:2}
F_P(\alpha)-F_P(2\beta-\alpha)=\frac{2k}{s}.
\end{equation}
The identities hold on all tangent sheets by algebraic continuation of the generic jet
identities. Moving the base point along the geodesic in direction \(u\) with the line fixed
gives
\begin{equation}\label{eq:17:3}
\nabla_u F=F^2+K ,
\end{equation}
where the direction argument is parallel transported. This follows by the two distance formulas,
or by differentiating the projective expression.

The poles of \(F\) on the unit conic away from its two ends are precisely the chosen tangent
directions, with simple residues \(k_j\) at the chosen oriented angles \(\beta_j\). In fact the
center reaches \(P\) at each such direction. For the signed short displacement \(l\) toward the
center the angle there, compared along the geodesic, is the varied angle \(\alpha\), so
differentiation at tangency gives \(dl/d\alpha=1/k_j\). The opposite residues follow by
reversal. The rational center map has only finitely many points of indeterminacy and a generic
pencil misses them. At an isotropic end the pole order is at most one. The vector \(u\) has a
simple pole there, and a pole of higher order in \(F\) would assign the variable generic point
\(P\) as center of its isotropic line, impossible as \(P\) varies along that line. Here the line
is a generic member of an isotropic component, so the center map is defined there. Consequently
\begin{equation}\label{eq:17:4}
F=\sum_{j=1}^r
    \frac{k_j}{\sin(\alpha-\beta_j)}
            +\rho\cdot u .
\end{equation}
Indeed the remaining rational function on the unit conic has at most simple poles at zero and
infinity in the exponential angle coordinate, and oddness removes the constant term.

Reflection in each chosen direction permutes the other pole directions modulo \(\pi\) by
\eqref{eq:17:2}. The directions are equally spaced. To see this translate one to zero on the
complex angle cylinder modulo \(\pi\). Products of reflections generate the translations by
twice the other directions, a finite cyclic group since it preserves the finite nonempty set.
The set contains this group and is a union of cosets within its inverse image under doubling,
allowing at most two cosets. Thus all angle differences are constant and equally spaced.

If \(r\ge3\), comparison of the other residues in \eqref{eq:17:2} gives opposite curvatures at
the two neighbors \(\beta\pm\pi/r\), with orientations taken as written. But their sum is
\(2\cos(\pi/r) k\), by the equality of the angle derivatives as one-forms of the local
orthonormal frame. This is impossible. The last term of \eqref{eq:17:4} must itself be invariant
under each reflection. Indeed the proper fractions of \eqref{eq:17:4} left after \eqref{eq:17:2}
have no finite poles and vanish at both ends. Thus \(\rho=0\) with two directions, and
\(\rho=h t\) with one.

\subsection{The two possible frames}\label{sub:17:2}

In \eqref{eq:17:3} the variations of \(c,s\) under parallel transport are
\(s(ck+sw),-c(ck+sw)\). The following calculations work algebraically on the generic jet. The
real structure can be used throughout since a real choice of \(t\) is available on a dense set
of real sheet data, and the other direction, if present, is perpendicular. Alternatively work
over the real closure of the original ordered formal field and choose orientations there.

With \emph{two directions} the formula is \(F=k/s-w/c\). Equations \eqref{eq:17:1},
\eqref{eq:17:3} give
\[
t k=-3kw,\qquad n w=3kw.
\]
For example after clearing \(s^2c^2\) the equation is
\[
(t k+3kw)c^3s-(n w-3kw)s^3 c+(n k-t w-k^2-w^2-K)s^2c^2=0.
\]
Put \(z=t w\). Commuting the derivatives on \(k\) gives
\[
t z=-2w(2K+2k^2+2w^2+3z).
\]
Along the curve use arc length primes and lift the position to the vector \(P\) of the plane or
sphere formula. Then \(P''=-K P+k n\), \(n'=-kP'\). With \(X=k^{-1/3}P\), differentiation gives
\[
X'''+pX'+qX=0,\quad
p=K+k^2-3w^2-3z,\quad q=3w(2K+k^2+2w^2+2z).
\]
The above derivative equations give \(p'=2q\). Therefore the curve is a projective conic. In
fact the three independent products of a basis of solutions of \(y''+(p/4)y=0\) solve the
displayed third-order equation by differentiation, and are independent by taking normalized
initial conditions. Hence the projective lift is a linear image of their Veronese
parametrization. The original lift has independent position, velocity and second derivative
since \(k\ne0\). All of this works formally by ordinary series recursion. Such a conic
contradicts nonalgebraicity.

With \emph{one direction} use \(F=k/s+h c\). Comparing coefficients in \eqref{eq:17:3}, then
using \eqref{eq:17:1}, yields
\begin{equation}\label{eq:17:5}
\begin{aligned}
t k&=k(2h-w),& n k&=k^2+K-hw,\\
t h&=h(h+w),& n h&=-hk,\qquad t w=-w(h+w).
\end{aligned}
\end{equation}
For a nonzero \(h\) the commutator on \(h\) gives \(n w=kw\). The commutator on \(k\) gives
\[
C=-2\big((h-w)(K-hw)-3hk^2\big)=0.
\]
But \(n C-k C=16 k h(K-hw)\), implying \(K=hw\), incompatible with \(C=0\). If \(h=0\),
commuting the derivatives on \(k\) gives \(n w=kw-2Kw/k\). On \(w\), the expression
\((tn-nt+kt+wn)w\) now equals \(-6Kw^2/k\). In positive curvature \(w=0\), and \(k\) is constant
on the curve. The vector \(kP+n\) is then constant along it, giving a circle. This excludes the
spherical case.

In the flat case \eqref{eq:17:5} and \(n w=kw\) make \(a=w/k\) constant in both directions. The
point
\begin{equation}\label{eq:17:6}
O=P-\frac{a t-n}{(1+a^2)k}
\end{equation}
is fixed, since the derivatives of the subtracted term in directions \(t,n\) are \(t,n\),
respectively. These constants are real by the generic real structure, and the expressions are
unchanged under reversal of the chosen tangent frame. If \(a=0\) the leaf is a circle. The
remaining fields are the logarithmic spirals with center \(O\) and nonzero real rate \(a\). The
case is genuine at the level of the direction calculation. We return to \eqref{eq:15:1} to
exclude it.

\subsection{The switched differential identity}\label{sub:17:3}

For an active ray of unit direction \(u=(\cos\alpha,\sin\alpha)\), put \(p=(Ju)\cdot(P-O)\) with
any point \(P\) on it. Use the closed form
\[
\eta=dp/p-a\,d\alpha .
\]
It is rational on unoriented lines by reversal invariance, with \(d\alpha=u_1du_2-u_2du_1\).
Pull it back to the individual jet of the common label on the \emph{active tangent ray}, calling
the result \(\mu\). It is nonzero by dominance of that tangent map and vanishes on graph
motions. Indeed on this tangent ray \(p=-1/((1+a^2)k)\) by \eqref{eq:17:6}, and its logarithmic
derivative along \(t\) is \(ak\) by \eqref{eq:17:5}, while the angular derivative is \(k\). The
other fiber directions are passive. The same symbols with subscripts denote forms at the
corresponding individual markings. We work with Kähler differentials over \(\mathbb C\).

In the original path of Section~\ref{sec:15} let \(F_0=G(J_B)\). The whole field \(F=F_0 H\) is
regular of relative dimension one over \(F_0\), since the first intervening \(M\) is free over
\(U,B\) and has individual dimension \(d\). The form \(\mu_M\) is a basis in relative
differentials. In fact, fixing \(F_0\), the position of \(M\) moves along the common ray \(L\),
and the individual jet field is finite separable over position. The kernel of \(\mu_M\) on it is
the tangent hyperplane of the graph, which is transverse to this movement. Consequently
\[
\mu_A-c_0\mu_M\in F\otimes_{F_0}
                      \Omega_{F_0/\mathbb C}
\]
for some \(c_0\in F\). The coefficient is constant. Use the commuting phase derivatives at
\(L\), which preserve \(F_0\). By Cartan's identity, Lie differentiation along each kills both
forms because they are closed and annihilate these derivatives. Reducing the differentiated
relation modulo the base gives the assertion, since the original path has constant field
\(\mathbb C\).

Moreover \(\mu_A-c_0\mu_M\) itself comes from \(\Omega_{F_0/\mathbb C}\). Write it in a basis of
differentials of a transcendence basis of \(F_0\) with coefficients in \(F\). Since it is
closed, differentiating and comparing the terms containing one relative variable forces every
coefficient to be algebraic over \(F_0\). This is immediate by completing to a transcendence
basis of \(F\). Regularity puts all the coefficients back in \(F_0\). Thus, switching \(M\) over
\(F_0\) in \eqref{eq:15:2}, we obtain
\begin{equation}\label{eq:17:7}
\mu_A-c_0\mu_M
     =\mu_{A'}-c_0\mu_{M'} .
\end{equation}
No statement about the constants of the enlarged switched field is needed.

Now use the tangency specialization of \(A\) from Section~\ref{sub:15:6}. It made \(A'\) tangent
as well, with the same rational flag on \(L_+\). Upon restriction to this divisor
\eqref{eq:17:7} becomes
\begin{equation}\label{eq:17:8}
\eta(L_-)-c_0\mu_M
          =\eta(L_+)-c_0\mu_{M'}.
\end{equation}
Indeed the positions and tangent jets used in all the forms are regular at this place and the
signed offsets of the relevant tangent lines are nonzero generically. For a direct
justification, apply any derivative of the residue field, extended to the coefficient field of
the Puiseux calculation and applied coefficientwise fixing the transverse parameter. Taking
constant coefficients gives exactly the differential identity on the residue field. Formula
\eqref{eq:17:8} involves just the two independent marked contacts on \(L\), which stayed generic
since the entire tangent jet of \(A\) is rational in \(L_-\).

Vary the first of those two contacts along fixed \(L\), leaving the other fixed. This is a field
derivation in the independent scalar position on that line, extended algebraically to the
individual jets. It can be used on \eqref{eq:17:8} by separability. The right side vanishes. It
remains to compute the ratio on the left. Take the active incoming ray to have direction angle
\(\alpha_-^{*}\) corresponding to the \emph{fixed common ray} \(L\), so reflection at \(M\)
takes it to \(L_-\), with angle \(\alpha_+^{*}\). This is the reversed traversal. Write
\(v=\alpha_-^{*}-\beta\), \(\alpha_+^{*}=\beta-v\), and choose \(\gamma\) with \(\cot\gamma=a\).
By \eqref{eq:17:6} the offsets are proportional to \(\sin(\gamma\pm v)/k\) with constants of
proportionality independent of the variation. Their logarithmic differentials give
\[
\begin{aligned}
        \eta(L)&=\mu_M+f(v)\,dv, &
        f(v)&=-\frac{(1+a^2)\tan v}{1+a\tan v},\\
        \eta(L_-)&=\mu_M+g(v)\,dv, &
        g(v)&=-\frac{(1+a^2)\tan v}{1-a\tan v}.
\end{aligned}
\]
Here \(\eta(L)=0\) on the variation. The angle \(v\) varies, because the directional derivative
of \(\beta\) along the active ray is \(k(\cos v+a\sin v)\ne0\) generically. The required ratio
on this variation is therefore
\[
\frac{f-g}{f}
     =\frac{-2a\tan v}{1-a\tan v}.
\]
It is nonconstant for \(a\ne0\). This contradicts \eqref{eq:17:8}, which requires it to equal
\(c_0\). The last direction field is excluded.

\section{Joint induction and return to the billiard table}\label{sec:18}

We now bring the preceding arguments together. All mirrors are real in the differential-field
sense of Section~\ref{sec:2}. The coefficient field of the polynomial relations is
\(\mathbb C\), with the original phase derivations having just these constants. All generic
manipulations of the marked path itself are rational in its original formal fraction field.
Algebraic choices on other sheets and Taylor expansions at grazing are used to infer identities
and do not have to describe physical orbits.

\subsection{The joint induction}\label{sub:18:1}

As in Section~\ref{sec:12} represent a path by single nonlinear nonquadrics (including
nonalgebraic mirrors) and single nonzero powers of quadrics. Move affine hyperplanes to a final
isometry. A word is reduced if no sequence of the allowed interchanges admits cancellation of
identical consecutive marks or merger of powers of the same quadric. We use the interchangeable
algebraic pairs in Section~\ref{sec:9}, the same confocal construction for conics in dimension
two and the formal symmetry criterion of Section~\ref{sec:2}. They are all label properties with
reversible transports. Only adjacent pairs with distinct labels are interchanged. Every
subinterval in every such ordering of a reduced word is reduced. The number of letters counts a
nonzero quadric power as one, regardless of the exponent.

\pagebreak[4]
\begin{theorem}[Reduced paths]\label{thm:reduced}
The following hold at either end of every reduced word.

\begin{enumerate}
\item Each nonalgebraic end contact is free over the field of the remaining path. That is, it
adjoins its free incidence on the shared line, with transcendental position on that line.
\item The four algebraic-choice and kernel assertions of Section~\ref{sub:12:2} hold with the
conventions of Section~\ref{sub:13:4}.
\end{enumerate}
\end{theorem}

These assertions concern open paths, without imposing that they close. An empty path has just its line field. For a single nonalgebraic mark the height is transcendental over the line field
by its free pencil and the nonalgebraicity of the individual position (see Section~\ref{sec:4}).
The other single-step assertions are precisely the individual ones in the algebraic and free
transfer arguments.

\subsubsection*{Dependency of the field assertions}

Here is how to read the length induction in Section~\ref{sec:12} after the extension of
Section~\ref{sec:13}. Denote the current length by \(N\), the number of letters after grouping
each single-quadric power. A splitting field is taken at the shared cut, over the indicated
field of marked letters, and \emph{before} adjoining the new end to that field. An algebraic end
of degree \(e\) contributes a single root of a full \(S_e\) polynomial or of the residual
\(S_{e-1}\) polynomial if one accessible repetition is already marked. The sign character in
either case is the restriction of the same original discriminant. In the table, ``shorter''
allows every ordering of the indicated interval by the allowed interchanges.

\begin{center}
\begingroup
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.25\linewidth}
    >{\raggedright\arraybackslash}p{.215\linewidth}
    >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Step at length \(N\)} &
\textbf{Input at this length} &
\textbf{Other input} \\
\midrule
Freeness of a nonalgebraic end &
None &
Shorter end assertions on the paths with one or both ends removed, and the comparison in Sections~\ref{sec:14}--\ref{sec:17} \\
\addlinespace[3pt]
Disjointness at two algebraic ends &
None &
Splitting for each individual end over the middle (length \(N-1\)). Propagation, transfer, descent and retained splitting-field comparisons internal to the middle (length at most \(N-2\)) \\
\addlinespace[3pt]
Splitting at an algebraic end &
Disjointness for the two ends &
Shorter splitting (length \(N-1\)), or when the opposite end \(C\) is nonalgebraic, regularity of \(E_{IC}/E_I\) (length \(N-1\)) preserving the full splitting field \(N_M\) over \(E_I\) \\
\addlinespace[3pt]
Kernel from a first nonquadratic algebraic incidence &
Disjointness and splitting (already proved at length \(N\)) &
Marked and ray kernels for the suffix (length \(N-1\)), and the residual cubic or quartic tests \\
\addlinespace[3pt]
Kernel from the input ray &
The preceding steps &
Shorter ray kernel, including after changing the order of the suffix \\
\bottomrule
\end{tabularx}
\endgroup
\end{center}

For example, in the comparison of the two algebraic ends, each individual end group over the
middle uses splitting at length \(N-1\), whereas retaining the splitting field of an internal
letter while adding the other internal letters, together with transfer and descent across the
middle, uses only \emph{subintervals of the middle} (length at most \(N-2\)). By contrast, the
marked-kernel calculation at the very first position uses disjointness on the full word of
length \(N\), and is invoked strictly after disjointness and splitting at length \(N\) have been
proved. In the nonalgebraic end argument, the comparison changes one choice over the fixed right
remainder. It does not assume that all the choices of the whole word vary independently.

\subsubsection*{Proving freeness at the present length}

Suppose the assertions are known for shorter words. We prove assertion 1 at the present length
\emph{before} using assertion 2 at this length. If the last nonalgebraic mark had algebraic
height over the preceding path and the first letter were algebraic, deleting the first letter
would leave the same dependence, by finiteness over the shortened field. Thus the ends are
nonalgebraic, say \(A,B\). Let \(E\) be the field of the intervening word, with its two rays.
Each end individually is free over \(E\) by shorter assertion 1. By Section~\ref{sec:4},
\begin{equation}\label{eq:18:1}
E(J_A)=E(J_B).
\end{equation}
For completeness the composite is first finite over both free products. If adjoining \(A\) after
\(B\) were free, the two free incidences would join freely in either order by the tensor-product
rule, contrary to dependence of \(B\). Any distinct conjugate of a finite end over the other
product would now give two separately free, but jointly dependent, markings at a common ray. The
common-ray lemma rules that out. This proves \eqref{eq:18:1}. An empty middle is likewise
impossible since the ends would coincide and cancel.

Write the intervening word as \(M U\). If \(M\) is nonalgebraic it is free over the field of
\(U B\) by shorter assertion 1. If it is algebraic, shorter assertion 2 gives a different
conjugate of its marked choice over the field of \(U\). For a nonquadric of degree \(e\ge3\)
there are \(e\) or \(e-1\) choices according as there is no available repetition or there is
one. For a power of a quadric there are two choices by reduction. They remain available when
adjoining \(B\), since \(B\) is free over \(U\) by shorter assertion 1. Thus every hypothesis of
Section~\ref{sub:15:1} holds.

We give the exact division of cases in that argument.

\begin{itemize}
\item If \(M\) is algebraic, its two conjugate choices give an algebraic change of rays. The
algebraic-motion argument and descent in Section~\ref{sec:14} apply to the corresponding two
copies of \(A\). If instead the individual jet field of \(A\) is infinite-dimensional, the
relative differential argument there applies even for nonalgebraic \(M\). In either situation
Section~\ref{sub:15:3} gives the subspace condition for one reflection of \(M\).
Section~\ref{sub:16:1} forces interchangeability of \(A,M\).
\item Otherwise the individual field of \(A\) has finite transcendence degree and \(M\) is
nonalgebraic. Sections~\ref{sub:15:4}--\ref{sub:15:6} use the two near contacts on \(M\). If the
generic tangent flags can be different, the two ordinary folds give the single-step conormal
condition. If not, the coincident flag defines a rational hyperplane distribution preserved by
the derivative of reflection. Section~\ref{sub:16:2} gives interchangeability, except possibly
for the common active plane or sphere with a single tangent flag. Section~\ref{sec:17} excludes
that possibility, including the logarithmic spiral case by switching the closed-form relation
over the original right remainder.
\end{itemize}

In either event we can use the order
\begin{equation}\label{eq:18:2}
M'\ A'\ U\ B,
\end{equation}
where primes now denote \emph{transported} marks in the interchanged order, not conjugates in
Section~\ref{sec:15}. For a power of a quadric, move \(A\) across its constituents successively.
The field of the pair and the outside rays are unchanged, and its labels are unchanged.

There is a point about shortening \eqref{eq:18:2} when \(M\) itself is transcendental. Let
\(F_0\) be the field of \(U B\), and let \(L\) be the ray between the original \(M\) and \(U\),
also between the new \(A'\) and \(U\). By \eqref{eq:18:1} the new \(A'\) contact belongs to the
field of the original \(M\) and \(F_0\). If \(M\) is algebraic this is finite over \(F_0\),
contradicting shorter assertion 1 on \(A' U B\). If \(M\) is nonalgebraic, its original mark on
\(L\) is free over \(F_0\). So is the new \(A'\) mark on \(L\), again by shorter assertion 1.
These marks are distinct. Indeed the labels are distinct and equal positions as phase functions
would give equal recentered jets by the graph identities and submersivity. By the common-ray
lemma of Section~\ref{sec:4} the two marks must therefore be jointly free over \(F_0\),
contradicting the field inclusion. This completes the proof of assertion 1.

Now apply Section~\ref{sub:13:4}, using the newly proved assertion 1 for this length and only
shorter results for all induction inputs. In its internal order one proves disjointness at
opposite algebraic ends first, then the algebraic first-letter splitting, then the marked and
line kernels. This proves assertion 2 and closes the joint induction.

\subsection{Closing the path}\label{sub:18:2}

\begin{proof}[Proof of Theorem~\ref{thm:formal}]
For a fixed affine isometry \(g:X\mapsto OX+t\) include the action
\[
u\cdot X-(Ou)\cdot gX=-(Ou)\cdot t
\]
on a ray of unit direction \(u\). This is independent of the chosen point on the ray, telescopes
under composition, and agrees with the original action at a tangent reflection. Hence pushing
fixed isometries to the end by conjugation preserves action. Each cancellation and merger
preserves it. For the symmetry interchange the product of affine tangent isometries is
unchanged, and Section~\ref{sec:9} proved preservation for the confocal interchange,
independently of the path induction.

For a word whose final isometry need not be trivial, the constancy on an oriented identity also
follows directly. For at least one reflection, differentiate the action in the formal path
theorem. The terms with \(dP_i\) vanish by the reflection law, and the coefficients of each
intermediate \(du_i\) are parallel to \(u_i\). Thus
\[
d\mathcal A=P_1\cdot du_0-g(P_q)\cdot d(Ou_q).
\]
On an identity the two direction differentials are the same and the two displayed points differ
by a multiple of \(u_0\). Hence this differential is zero. An isometry alone preserving all
oriented lines must already be the identity.

Suppose there is a formal identity of oriented rays with nonzero constant action. Push the fixed
reflections to the end and perform allowed reductions until no further one is possible, using
the order changes needed to enable them. This process terminates, since each reduction decreases
the number of letters. The resulting path with its final fixed isometry has the same identity
and action. By the joint induction, its input line kernel on square classes is the span of the
available quadric determinants. This includes the empty path, whose kernel is zero.

The class \(\iota\) of a squared direction vector is nonzero on the initial line field. In an
affine direction chart it is represented by \(1+\sum a_i^2\), with a simple isotropic divisor,
or two simple components in the plane. Each nonempty sum of distinct quadric determinants has an
odd tangent prime different from those isotropic directions, by a generic real tangent. Thus
\(\iota\) does not belong to the kernel. But a nonzero action recovers the square root as in
Section~\ref{sec:1}, a contradiction.
\end{proof}

\begin{corollary}[Identities on unoriented lines]\label{cor:unoriented}
If a regular formal path followed by a fixed Euclidean isometry is the
identity on unoriented lines, every reduction to a reduced word leaves
the empty word and the identity isometry. Conversely, a reduction to
this pair gives an identity on oriented lines with zero action.
\end{corollary}

\begin{proof}
The converse follows from preservation of the oriented line and action.
For necessity we use only the two end assertions at the final length.

Let \(D\) be the first letter, and let \(E\) be the field of the suffix. If the return is the
original unoriented line, both lines bounding \(D\) belong to \(E\). The outgoing one is part of
the suffix data and the incoming one is the image of the suffix's last ray under the fixed
isometry.

\begin{itemize}
\item For a single nonquadratic reflection, the bounding lines are distinct at the generic
point. At fixed contact a freely varying transverse direction is generically not normal. The
intersection would therefore give the contact rationally over \(E\). This contradicts either
freeness of the nonalgebraic mark or the fact that the algebraic sheet has degree \(e\) or
\(e-1\), with \(e\ge3\).
\item For a power of a quadric use the ordered cover of Section~\ref{sec:8}, reading from the
shared cut. Both choices of order occur as conjugates over \(E\), by full quadratic splitting
and reduction. Write \(T\) for the advance, \(J\) for exchange and \(\pi\) for the underlying
ray. If the other bounding line belongs to \(E\), its two values under the conjugation agree.
The shared ray and its mark have the generic ordered field, so this is the rational identity
\[
\pi T^n=\pi T^nJ=\pi T^{-n},\qquad n\ne0 .
\]
Consequently \(\pi T^{2n}=\pi\), and the group of the quadratic cover gives \(T^{4n}=1\). This
contradicts the differential on the good diagonal from equation \eqref{eq:8:2}. Its \(j\)-th
power maps \((x,p)\) to \(((1-j)x+jp,-jx+(1+j)p)\), which is never the identity for nonzero
\(j\) in characteristic zero.
\end{itemize}

Thus the reduced path would have to be empty. A fixed isometry preserving every generic line is
the identity, since it fixes a generic point as the intersection of two such lines through it.
\end{proof}

\subsection{From the collision section to the flow}\label{sub:18:3}

We first explain how the assertions on the collision section transfer to the unit interior flow. The collision section has finite measure by compactness of the smooth boundary and
bounded covector fibers. The regular billiard map and its inverse preserve the canonical
measure. Indeed with successive boundary points \(P,Q\), unit direction \(u\) along their chord
and tangential covectors \(\eta_P,\eta_Q\) at the two collisions, one has
\[
d|Q-P|=\eta_Q\,dQ-\eta_P\,dP .
\]
At \(Q\) the incoming and reflected covectors have the same tangential restriction. Taking the
exterior derivative gives preservation of the canonical two-form and hence of its volume.
Reversibility gives a bijection after removing the null sets of singular iterates in both time
directions.

On this invariant full-measure section the flight length is strictly positive. Almost every
state of length at least \(1/j\) returns infinitely often to this same measurable set, in either
time direction, by recurrence in finite measure. Taking all positive integers \(j\) shows that
the sums of successive lengths diverge in both time directions almost everywhere. In particular
finite-time accumulations of impacts need not be admitted as an additional positive-measure type
of periodic motion.

A unit interior state with regular previous collision is parametrized locally by that section
and the elapsed time in the open flight interval. This is a smooth coordinate change by
transversality. A previous tangency gives a null set by the tangent-line parametrization with
one additional parameter along the line. Boundedness ensures a backward line reaches the
boundary. Thus section null sets suspend to null sets of interior states, by the product measure
theorem and countable smooth charts. Every regular periodic flow trajectory (a periodic
trajectory with a finite itinerary of transverse collisions in a period and no intervening
boundary contact) crosses the section at a periodic state. The suspension of a smooth hypersurface of the section is locally a smooth
hypersurface in the flow chart. Thus it suffices to prove the asserted cover on the section. The
excluded grazing and finite-time collision-accumulation trajectories form a null exceptional set
in phase space. No hypersurface cover or Hausdorff dimension bound is asserted for any
arbitrarily extended flow on that exceptional set. For the measure assertion at all nonzero
speeds include the speed as one more positive scalar parameter. Zero velocity is itself a null
set.

\subsection{Order of contact and dimension of the periodic set}\label{sub:18:4}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:periodic}]
At a regular fixed point of \(B^q\), an identity of Taylor series would
give an oriented line identity by Section~\ref{sub:1:1}. At the center,
\(\mathcal A=\sum_i\ell_i>0\), contradicting Theorem~\ref{thm:formal}.
This applies also when the itinerary traverses a shorter orbit several
times. For an interior state of such a trajectory, a time return equal to
the identity to all orders would also give the collision-map identity by projecting along the
flow in a regular flight chart. Nothing in the argument bounds the order uniformly in the
period. Theorem~1 of \cite{Callis} gives arbitrarily high finite orders.

It follows that the entire regular periodic set on the collision section lies in a countable
union of smooth hypersurfaces. To see this, choose countably many coordinate patches for each
iterate. At a zero, select a component \(g\) of \(B^q-\mathrm{id}\) and a multi-index of minimal
positive order with nonzero derivative there. Write the index as \(\beta+e_i\). Then the point
belongs to
\[
\{\partial^\beta g=0,\quad \partial_i\partial^\beta g\ne0\},
\]
a smooth hypersurface of the chart. The family is countable even after taking the union over
\(q\). Each hypersurface is Liouville null, as is its suspension. Thus the Hausdorff
dimension of the regular periodic set is at most \(2d-3\) on the collision section and at most
\(2d-2\) on the unit interior phase space by the flight charts.

These bounds are attained. In the unit ball write the state as \((x,-\sin\phi\,x+\cos\phi\,t)\)
for an orthonormal pair \(x,t\), with \(0<\phi<\pi/2\). A flight of length \(2\sin\phi\)
followed by reflection rotates the frame by \(2\phi\) in its plane and keeps \(\phi\) fixed, by
direct substitution. At \(\phi=\pi/3\) all these states have period three. The frame family has
dimension \((d-1)+(d-2)=2d-3\), and its flow suspension has one more dimension. The derivative
of the position after three steps with respect to \(\phi\), at that value with the initial frame
fixed, is \(6t\).
\end{proof}

\subsection{Exterior rays returning to their line}\label{sub:18:5}

The same formal obstruction applies to regular rays that suffer a positive finite number of
specular reflections and then travel on the same oriented line as before the first reflection.
This is the line condition in Plakhov's invisibility question as formulated by Glutsyuk
\cite[\S5.4, Definition~5.23 in the arXiv text]{GlutsyukFour}.
Invisibility further requires escape after the last hit. We allow smooth pieces,
distinct successive hits and ordinary positive flights between them, without imposing that the
ray has returned to its initial location at a positive time. Even locally on an assigned
sequence of smooth pieces, the set of such rays is null in oriented line space.

Indeed with input and output direction \(u\), first and last points \(P_1,P_k\), and unit
directions \(u_i\) and positive distances \(\ell_i\) between successive hits, the action is
\[
\sum_{i=1}^{k-1}\ell_i-u\cdot(P_k-P_1)
     =\sum_{i=1}^{k-1}\ell_i(1-u\cdot u_i).
\]
For \(k=1\) a transverse reflection cannot have the same output direction. For \(k\ge2\) the
first summand is strictly positive. The first and last positions are on the same oriented line,
so the closing interval \(P_kP_1\) with signed length \(u\cdot(P_1-P_k)\) gives exactly the
cyclic action of Section~\ref{sec:1}. A return with identity Taylor series is therefore
excluded, and the same countable hypersurface argument applies. This uses measure on all
oriented lines, so it gives no obstruction on a single prescribed direction.

\clearpage
\appendix
\refstepcounter{section}\label{sec:A}
\section*{Appendix \thesection.\enspace Uniform and optimal orders of return}
\addcontentsline{toc}{section}{Appendix \thesection. Uniform and optimal orders of return}

Only Theorem~\ref{thm:formal} is needed from the field argument.

\begin{theorem}[Uniform finite order]\label{thm:uniform}
For \(d\ge2,\ q\ge1\), let \(N_*(d,q)\) be the least positive integer
bounding the order of vanishing of \(B^q-\mathrm{id}\) at all its regular
zeros on all bounded smooth Euclidean tables in dimension \(d\).
Then \(N_*(d,q)\) exists and is computable. The same bound works for
\(C^{N_*(d,q)+1}\) boundaries. In particular the fixed set is null at
this regularity. No growth estimate in \(q\) is asserted.
\end{theorem}

The argument uses the differential equations for a polygon of contacts. Compare Glutsyuk and
Kudryashov~\cite[\S2]{GK} for the description by a distribution with rank conditions. We must control \emph{individual jets}, whose centers may vary or degenerate completely as
the order increases. A compactness argument on the real geometric configurations alone would not
suffice. We first obtain an upper bound \(N(d,q)\) allowing independent
contacts. A separate realization argument then gives the least bound
\(N_*(d,q)\), including itineraries that visit the same point more than once.

\subsection{The finite test}\label{sub:A:1}

Put \(m=d-1\). For \(j=1,2,\ldots\), use as unknowns the coefficients of polynomials of total
degree at most \(j\) in \(2m\) variables \(s\), with values
\[
P_i\in\mathbb R^d,\quad \ell_i\in\mathbb R
     \quad(1\le i\le q),\qquad
u_i\in\mathbb R^d\quad(0\le i\le q),\qquad
a,b\in\mathbb R^m .
\]
Here \(P_{q+1}=P_1\), and \(u_0\) is the incoming unit direction at \(P_1\). Require through
degree \(j\)
\[
\begin{aligned}
    u_i^2&=1 &&(0\le i\le q),& u_q&=u_0,\\
    P_{i+1}-P_i&=\ell_i u_i &&(1\le i\le q),\\
    u_{0,k}&=a_k u_{0,d},&
    P_{1,k}&=b_k+a_kP_{1,d} &&(1\le k\le m).
\end{aligned}
\]
Require through degree \(j-1\)
\[
n_i\cdot\partial_{s_l}P_i=0,\qquad
n_i=u_{i-1}-u_i,\qquad 1\le i\le q,\quad 1\le l\le 2m .
\]
Finally at zero impose
\[
u_{0,d}\ne0,\qquad \det d_s(a,b)\ne0,\qquad
\ell_i>0,\quad n_i^2>0,\quad \operatorname{rank} d_s P_i=m
                            \quad(1\le i\le q).
\]
Call the resulting condition \(T_j(d,q)\). It is a finite system of polynomial equations and
strict inequalities with integer coefficients. Use the sum of the squares of the minors of size
\(m\) to require rank at least \(m\). The normal equation at zero already implies the other
inequality.

A smooth regular orbit whose return agrees with the identity through order \(j\) supplies such
data. Choose a last axis with \(u_{0,d}\ne0\), and take Taylor polynomials in initial ray
coordinates. In the closing flight the actual next hit agrees with \(P_1\) through order \(j\),
and the final direction agrees with \(u_0\) through that order. The rank assertions follow from
transverse incidence and reversibility. The same construction requires only a \(C^{j+1}\)
boundary along the orbit, since each reflected ray then depends \(C^j\)-smoothly on the input.

A simultaneous solution by real formal series is impossible. At each position take
\(m\) independent coordinates of \(P_i\) and complete them to formal parameters by the inverse
function theorem. Since the differential of \(P_i\) has rank at most \(m\) by the normal
equation, its remaining coordinate depends only on the selected \(m\) coordinates. This gives a
real formal mirror at that position. Its normal is proportional to \(n_i\), and
\(u_{i-1}\cdot n_i=n_i^2/2\). Thus each intersection is transverse and the reflection law holds.
The initial line parameters are independent coordinates and the last line with its orientation
equals the first. The formal path theorem excludes this since the action at zero is
\(\sum_i\ell_i>0\).

\subsection{Specializing a differential ring to real Taylor series}\label{sub:A:2}

We give the argument moving from unbounded orders to one simultaneous real solution. It is
important here that all the differential equations are autonomous, with rational coefficients.
In particular the test only requires the line parameters to have full rank. Their origin is free
to change.

\begin{lemma}[Real specialization]\label{lem:real}
Let \(F\) be an ordered field of characteristic zero with finitely many commuting derivations
\(D_1,\ldots,D_l\), without any order assumption on the derivations. For finitely many entries
\(f_i\in F\) put
\[
R=\mathbb Q[f_{i,\alpha}: i,\alpha],\qquad
f_{i,\alpha}=D^\alpha f_i,\qquad \alpha\in\mathbb N^l .
\]
Given finitely many elements of \(R\) with specified strict signs in \(F\), there exists a ring
homomorphism \(\varphi:R\to\mathbb R\) preserving those signs. It need not be injective.
\end{lemma}

For a countable system of equations, real solvability of every finite subsystem alone does not ensure a simultaneous real solution. Here we use the differential structure of the ring.

\begin{proof}
Order the entries lexicographically by \((|\alpha|,\alpha,i)\). Each has only finitely many
predecessors and applying a common derivative increment preserves strict order. Call an entry
dependent if algebraic over the field of earlier entries. For such an entry choose a polynomial
equation over the earlier ring with nonzero derivative \(S\) in the dependent entry at the given
values. This is possible by separability after clearing denominators. Differentiating the
equation with any positive multi-index \(\gamma\) gives
\[
S f_{i,\alpha+\gamma}
  =\text{a polynomial in entries preceding } f_{i,\alpha+\gamma}.
\]
Indeed only placing the entire derivative on a single occurrence of the dependent entry reaches
that rank. Thus for each \(i\) the set of dependent multi-indices is upward closed. It has
finitely many minimal members by Dickson's lemma. For a direct argument, any infinite sequence
of natural numbers has an infinite nondecreasing subsequence, so extracting in each of the
finitely many coordinates excludes an infinite antichain.

Take equations for just these finitely many minimal entries. Choose \(b_0\) large enough to
include all of them, all the corresponding coefficients and nonzero derivatives, and all the
sign tests among expressions of order at most \(b_0\). Let \(R_0\) be the ring of entries
through that order localized by inverting the product \(S_*\) of the chosen derivatives, using 1
for the empty product. Then
\[
R[1/S_*]=R_0[\text{all independent entries of order }> b_0] .
\]
This is a polynomial ring over \(R_0\). Generation follows by the differentiated equations in
increasing order. Algebraic independence of the listed variables follows by taking the last
occurring entry of any alleged relation, or by induction over finite lists. Here independent
means transcendental over the field of all predecessors.

The finite type ring \(R_0\) has a real point satisfying all the prescribed strict signs. Indeed
it has a presentation with finitely many polynomial equations by the Hilbert basis theorem.
Those equations and signs are realized in a real closure of \(F\), hence over \(\mathbb R\) by
the theory of real closed fields. Extend the point to the polynomial ring by assigning, for
example, zero to its remaining free variables. Restricting gives the required \(\varphi\).

Now use
\[
h\longmapsto
\sum_{\alpha}\varphi(D^\alpha h)
                   \frac{s^\alpha}{\alpha!}
\quad(h\in R).
\]
By the multivariate Leibniz formula this is a differential homomorphism to real formal series,
with ordinary coordinate derivatives there. It preserves every differential equation over
\(\mathbb Q\) satisfied by the entries in \(F\) and the indicated strict signs at zero. In
particular the procedure does not require mapping the entire ordered field into the reals.
\end{proof}

\subsection{Termination and a variant for signed paths}\label{sub:A:3}

Suppose arbitrarily large \(j\) admit solutions of \(T_j(d,q)\). Take a sequence of such
solutions with orders tending to infinity and pad the higher coefficients by zeros. Pass to a
diagonal subsequence along which each rational polynomial in the countably many coefficient
slots has eventually constant sign in \(\{-1,0,1\}\). This is possible by successive infinite
subsequences for the countably many polynomials. In the ring of these polynomial expressions
modulo eventual equality along the subsequence, every nonzero element is eventually strictly
positive or eventually strictly negative. This gives an ordered domain. In its ordered fraction
field the coefficient slots now specify formal series satisfying every required equation
exactly, since each coefficient comparison is a fixed polynomial eventually equal to zero.

Use as \(F\) the fraction field of those formal series in the sense of the full series ring over
the ordered coefficient field. Order it by an iterated Laurent series embedding with positive
infinitesimal variables, so a nonzero constant term controls the sign of a series. Take the
series of the unknowns as the finitely many \(f_i\) with formal phase derivatives. The
equalities are differential identities in this field. The strict tests at zero, writing
nonvanishing as positivity of a square, give the corresponding strict signs in \(F\). The
specialization just proved therefore gives a real formal solution. This contradicts the formal
path theorem.

Consequently the following algorithm terminates for every input. Test
\(T_1(d,q),T_2(d,q),\ldots\) for real feasibility by quantifier elimination for real closed
fields. Return the first infeasible index as \(N(d,q)\). The algorithm concerns a finite list of
coefficients at each stage. No assertion of practical running time is made. This establishes the
uniform order claim, and for this particular iterate even \(C^{N(d,q)+1}\) regularity suffices
for the null assertion. Since this argument uses only the visited smooth pieces, it
also excludes a positive-measure family of regular \(q\)-gons on
\(C^{N(d,q)+1}\) pieces. This gives the billiard implication in
\cite[Conjecture~5]{GK} at that regularity, without a general analytic
realization theorem for distributions.

The same argument gives an order bound for an arbitrary transverse
\(q\)-reflection path followed by an isometry, at an oriented line return
with nonzero action. Include a constant orthogonal matrix \(O\) and a
constant vector \(t\) among the unknowns, replace the two closing
conditions by
\[
 Ou_q=u_0,\qquad P_1-(OP_q+t)=\ell_q u_0,
\]
and replace positivity of the individual flights by
\(\sum_i\ell_i\ne0\) at the center. Keep all the rank and normal tests.
The closing scalar is signed. The sum is exactly the action by telescoping.
The derivatives of \(O,t\) are zero, a condition preserved by the Taylor
homomorphism. Thus the modified search terminates by Theorem~\ref{thm:formal}.
It applies, in particular, to the line returns in Section~\ref{sub:18:5}.

\subsection{Which finite jets occur on a table?}\label{sub:realization}

Fix \(j\ge1\). We now test agreement through order \(j\) on an actual
table. The test \(T_j\) was only necessary. In particular it neither
identifies the jets at repeated vertices nor tests for an earlier hit.

Choose a partition of the \(q\) visits into distinct vertices. Use a point
and an orthonormal frame at each vertex, with last vector the inward normal.
In that frame assign a polynomial graph of degree at most \(j+1\), with
zero value and gradient at the origin. Every visit in a block uses the
same graph. Impose the following conditions.
\begin{enumerate}
\item Consecutive vertices, including the last and first, are distinct.
Every open edge misses all the vertices. Use positive lengths and unit
directions along the edges, and impose specular reflection, with strictly
negative incoming and strictly positive outgoing normal component at
each visit.
\item Compose the chosen transverse intersection and reflection branches
through degree \(j\) in the initial oriented line coordinates. Require
the output line with its orientation to agree through that degree.
\end{enumerate}
This is a finite real decision problem. Excluding an intervening vertex
uses only a scalar segment parameter. For the second test use the line
chart of Section~\ref{sub:1:4} at the first edge, choosing a nonzero
direction component. At each encounter the constant intersection is
prescribed. Each successive homogeneous part of the intersection
parameter solves a linear equation with coefficient the nonzero normal
component. The reflected vector uses the gradient of the graph through
order \(j\). All divisions are by units, and one may keep the unit
direction by choosing the initial normalization with its prescribed
sign. Equivalently one can compare the normalized final direction and
line intercept directly. Thus quantifier elimination applies to each
of finitely many partitions and charts.

Conversely these data are realizable. Around the distinct vertices take
disjoint small balls missing all nonincident edges. At a vertex, in the
chosen coordinates \((X,z)\), each incident half-edge pointing away
from it satisfies \(z\ge c|(X,z)|\) for some common \(c>0\).
Put a small closed round obstacle below the tangent plane, tangent at
the vertex and contained in the ball. On its upper cap replace the
height near zero by the prescribed polynomial, using a smooth cutoff
to interpolate to the original cap. Both heights are \(O(|X|^2)\)
for the fixed obstacle, so a sufficiently small modification stays
below all incident half-edges except at the vertex. It also stays
above the lower cap and agrees with the original sphere off a smaller
patch. The obstacle is still a smooth closed ball up to diffeomorphism.
Remove all these obstacles from a large open ball enclosing them and
the polygon. The remainder is connected for \(d\ge2\), and all the
prescribed edges are first flights. Transversality and compactness of
their middle portions give the same local branches for nearby rays.
This proves sufficiency even for self-intersecting itineraries.

Return the first \(j\) for which the test fails for every partition.
It occurs by \(N(d,q)\). Failure means every regular return differs
from the identity by that order, and every smaller successful test
gives a genuine counterexample to a smaller bound. Necessity uses only
\(C^{j+1}\) regularity. This proves Theorem~\ref{thm:uniform}. The
convention of a positive bound gives \(N_*(d,1)=1\) vacuously.

\subsection{Exact orders for short returns}\label{sub:short}

\begin{proposition}\label{prop:short}
For every \(d\ge2\) we have \(N_*(d,2)=1\) and \(N_*(d,3)=2\).
In the plane, order three occurs at an orbit of least period four.
\end{proposition}

\begin{proof}
For a variation of a unit ray at a point \(P\) write
\((Y,V)=(\operatorname{pr}_{u^\perp}\delta P,\delta u)\).
A flight of length \(x\) sends this pair to \((Y+xV,V)\).
At a contact with inward normal \(n\) let \(R\) denote tangent reflection
on vectors, and write \(\sigma=-n\cdot u_-=n\cdot u_+>0\).
Reflection sends the pair to
\[
                 (RY,RV+KRY),
\quad
 \langle K\operatorname{pr}_{u_+^\perp}X,
             \operatorname{pr}_{u_+^\perp}X'\rangle
       =2\sigma\langle d_X n,X'\rangle
\]
for tangent vectors \(X,X'\) at the impact. Indeed the point variation
is tangent, its two projections are related by \(R\), and differentiating
\(u_+=Ru_-\) contributes
\(2\sigma d_Xn-2(u_-\cdot d_X n)n\) besides \(RV\).
The contribution is perpendicular to \(u_+\), which gives the displayed
pairing. Projection of the tangent space is invertible by transversality.

Unfold by transporting the perpendicular spaces back by the successive
reflections. In these coordinates the reflection adds \(KY\) to the
second entry, with \(K\) transported to the initial space. On a two-bounce
orbit the reflections have the same linear part. Start with \((0,V)\),
\(V\ne0\), along a flight of length \(x\). If the return derivative
were the identity, the first entry at the opposite contact would be
\(xV\) by forward flight and \(-xV\) by backward flight, a contradiction.

Now take a triangle with consecutive side lengths \(x,y,z\), perimeter
\(L\), and middle vertex between sides \(x,y\). It is noncollinear by
transversality and positive travel. The product of its three linear
reflections fixes the first direction. It acts by \(-1\) on the line
perpendicular to that direction in the triangle plane and by \(+1\)
on the orthogonal complement of the plane. Denote this involution on
the perpendicular space by \(H\). If the return derivative is the
identity, the unfolded variation starting at \((0,V)\) must end at
\((0,HV)\). At the third vertex, propagation from the two ends gives
\[
        (x+y)V+xyK V=-zHV,\qquad
        K=-\frac{(x+y)\mathrm{Id}+zH}{xy}.
\]
Here \(K\) belongs to the middle vertex. On the in-plane line its
eigenvalue is \(-2\kappa/\sigma\), where
\(\kappa=-\langle d_e n,e\rangle\) for a unit in-plane tangent \(e\),
since the projection of \(e\) has length \(\sigma\). As
\(4xy\sigma^2=(x+y-z)L\), we recover the planar relation of
Wojtkowski~\cite[\S4]{Wojtkowski} and
Merenkov--Zharnitsky~\cite[Proposition~4.1]{MZ},
\begin{equation}\label{eq:triangle}
                        \kappa L=2\sigma^3 .
\end{equation}

If the return agreed through order two, \eqref{eq:triangle} would hold
to first order in \emph{every} variation. To justify this without a
family of periodic triangles, work modulo \(s^2\) along any smooth
variation of the initial state. The three flights close modulo \(s^2\),
and the derivative of the return is the identity modulo \(s^2\), by
the second-order hypothesis. The same holds at each cyclic starting
vertex by local conjugacy. The preceding linear calculation thus holds
over \(\mathbb R[s]/(s^2)\). The triangle plane is spanned by the first
two edges, whose Gram determinant is a unit, and each normal lies in it
by reflection, so the orthogonal decompositions used there still apply.

Keep the middle vertex fixed and vary the outgoing direction within
the original triangle plane. The incoming direction there is its fixed
reflection to first order. These two directions span the same plane,
so the normal curvature has zero variation. The perimeter is stationary
by the reflection law, whereas \(\sigma\) has nonzero derivative under
unit angular variation since incidence is neither normal nor grazing.
This contradicts \eqref{eq:triangle}.

For sharpness take an equilateral triangle of side one. At each vertex
prescribe \(K=-1\) in the triangle plane and \(K=-3\) on its orthogonal
complement, with no mixed terms. The pairing above prescribes a symmetric
second form, realized by Section~\ref{sub:realization}. The unfolded
one-step matrix on each component is
\(\left(\begin{smallmatrix}1&1\\ c&1+c\end{smallmatrix}\right)\).
Its cube is \(-\mathrm{Id}\) for \(c=-1\) and \(\mathrm{Id}\) for
\(c=-3\). Refolding gives the identity derivative.

Finally let \(J\) be a quarter turn and \(e_i=J^i(1,1)\). At the vertices
of a square use the arcs
\(P_i(t)=(1-t^2/4)e_i+tJe_i\), with the inward side facing the center.
For consecutive parameters \(a,b\) the next one is
\[
             -a+\tfrac12 b(a^2-b^2)+O(|(a,b)|^4).
\]
Indeed, with \(T=P_i'(b)\) and \(v=P_i(b)-P_{i-1}(a)\), the determinant
of \(P_{i+1}(s)-P_i(b)\) and \(2(v\cdot T)T-T^2v\) has
\(s\)-derivative \(-4\) at zero and value
\(2b(a^2-b^2)+O(|(a,b)|^4)\) at \(s=-a\).
Four steps give displacement
\((b,a)(b^2-a^2)+O(|(a,b)|^4)\) in these chord coordinates.
The realization above applies to the arcs. The four vertices are distinct.
\end{proof}

\subsection{A two-bounce orbit traversed twice}\label{sub:double}

The order for a multiple can be much higher than for the least period.
For four reflections on a two-bounce orbit the same two boundary jets
are used twice. Pairing the two visits to each graph reveals a dependence
on the dimension. Related calculations of planar twist coefficients
appear in Jin and Zhang~\cite{JZ}. Here the return derivative we need
to study is the identity and we impose no parity on either graph.

\begin{proposition}\label{prop:double}
Among two-bounce orbits in dimension \(d\), the largest possible order of
\(B^4-\mathrm{id}\) is
\[
             m_d=\begin{cases}
                 7& d=2,\\
                 5& d=3,\\
                 3& d\ge4 .
             \end{cases}
\]
In particular \(N_*(d,4j)\ge m_d\) for every \(j\ge1\).
\end{proposition}

\begin{proof}
Put \(n=d-1\). Scale the chord to length one and use graphs
\((x,f(x))\) and \((y,1-g(y))\), with \(x,y\in\mathbb R^n\) and
\(f,g\) vanishing through degree one. Subscripts on \(f,g\) denote
homogeneous parts. Write
\[
 V(x,y)=\sqrt{(1-f(x)-g(y))^2+|x-y|^2}.
\]
In cyclic order use parameters \(x_0=X+a,\ y_1=Y+b,\ x_2=X-a,\ y_3=Y-b\).
Every pair consisting of a lower and an upper vertex is joined once.
The quarter perimeter
\[
 \Phi=\tfrac14\sum_{\delta,\eta=\pm1}V(X+\delta a,Y+\eta b)
\]
is therefore even in \(a\) and in \(b\) separately.

\emph{Eliminating the centers.}
For given \(x_0,y_1\) the next two hits solve the stationary equations
at \(y_1,x_2\) successively, since \(V_{xy}(0,0)=-I\). Stationarity is
the reflection law on the branch under consideration. The equations
at \(y_3,x_0\) then hold through order \(k\) exactly when the next two
parameters agree with \(x_0,y_1\) through that order, by the same
successive implicit solutions. Thus identity through order \(k\) is
equivalent to solving all four equations through that order with
\(x_0,y_1\) free.

If the derivative is the identity, the Hessian has nullity at least
\(2n\). Put \(D=I-f''(0),\ E=I-g''(0)\). In \(X,Y,a,b\) its blocks are
\[
               \begin{pmatrix}D&-I\\-I&E\end{pmatrix},\quad D,\quad E .
\]
The nullity of the first is \(\dim\ker(ED-I)\), at most the smaller
of the ranks of \(D,E\). Hence \(D=E=0\).

Now \(\Phi_X=\Phi_Y=0\) uniquely determine \(X,Y\) as series of order
at least two in \(a,b\). Write \(\Psi(a,b)\) for the value there.
The remaining equations are precisely \(\nabla\Psi=0\). Elimination
works modulo any prescribed degree by invertibility of the center block.
The free parameters \(x_0,y_1\) have linear parts \(a,b\) on this solution.
Thus a first nonconstant term of degree \(2j\) in \(\Psi\) gives return
order \(2j-1\). Only even degrees occur.

\emph{The fourth-order test.}
Give \(X,Y\) weight two and \(a,b\) weight one. Put \(p=f_3,\ r=g_3\).
The weight-four part of \(\Phi\) is
\[
\begin{aligned}
  &-X\cdot Y-\nabla p(a)\cdot X-\nabla r(b)\cdot Y\\
  &\quad +|a|^4/8-f_4(a)+|b|^4/8-g_4(b)
             + |a|^2|b|^2/4-(a\cdot b)^2/2 .
\end{aligned}
\]
Indeed the terms of degrees two and three in \(V\) are
\(-x\cdot y\) and \(-p(x)-r(y)\), and squaring \(V\) gives the last
line after averaging. The leading center terms are
\(U=-\nabla r(b),\, W=-\nabla p(a)\). Hence the quartic in \(\Psi\)
vanishes precisely when \(f_4(x)=g_4(x)=|x|^4/8\) and
\begin{equation}\label{eq:cubic-pair}
 \nabla p(a)\cdot\nabla r(b)=(a\cdot b)^2/2-|a|^2|b|^2/4 .
\end{equation}
As a pairing of symmetric matrices \(aa^t,bb^t\), the left side has
rank at most \(n\). The right side corresponds under the trace pairing
to \(H\mapsto H/2-(\operatorname{tr} H)I/4\), since rank-one squares span.
Its eigenvalues on traceless and scalar matrices are \(1/2\) and
\((2-n)/4\), respectively. For \(n\ge3\) it has rank \(n(n+1)/2>n\). This proves
the upper bound in those dimensions. Taking \(f=g=|x|^2/2\) gives
order three.

\emph{Two transverse variables.}
For \(n=2\) the right side of \eqref{eq:cubic-pair} has rank two.
The values of each gradient must span \(\mathbb R^2\) as their arguments vary.
Averaging over the unit circle in \(b\) gives
\(\operatorname{avg}\nabla r(b)=0\). The quartic can indeed vanish.
Take \(p(x)=r(x)=(x_1^3-3x_1x_2^2)/6\) and the stated fourth parts.

To see why the next term survives, the degree-six part of \(\Psi\)
can be computed at \(X=U,\ Y=W\) since the weight-four part is
stationary there. With \(L=|x|^2+|y|^2,\ Z=x\cdot y\), the next terms
of \(V\), obtained by squaring, are
\[
\begin{aligned}
 V_4&=|x|^2|y|^2/4-Z^2/2,\\
 V_5&=-f_5(x)-g_5(y)+(L/2-Z)(p(x)+r(y)),\\
 V_6&=-f_6(x)-g_6(y)+L(|x|^4+|y|^4)/16+ZV_4 .
\end{aligned}
\]
In bidegree \((4,2)\) in \(a,b\) the result is
\[
 \frac{|a|^4|b|^2}{16}
 +\nabla_a\big(-f_5(a)+|a|^2p(a)/2\big)\cdot U
 +\frac{|a|^2}{2}\nabla r(b)\cdot W .
\]
Indeed \(V_3,V_4\) contribute only bidegrees \((6,0),(0,6)\) after averaging at this weight. The two gradient terms are the surviving linear center
corrections from \(V_5\), and \(ZV_4\) is odd in each variable.
Averaging in \(b\) on the unit circle leaves \(|a|^4/16\), proving
the sharp bound five.

\emph{One transverse variable.}
Now use \(f_i,g_i\) for scalar coefficients. Write \(A=a^2,\ C=b^2\),
\(t=6f_3,\ u=6g_3\). Vanishing of the quartic requires
\[
          f_4=g_4=1/8,\qquad tu=1,\qquad U=-uC/2,\quad W=-tA/2 .
\]
For clarity put \(\Phi_{[j]}\) for the part of degree \(j\) in
\(X,Y,A,C\), thus of weight \(2j\). Write \(v_{ij}=[x^iy^j]V\).
Starting with \(v_{00}=1\), twice each subsequent coefficient is the
corresponding coefficient in \(V^2\) minus the convolution of earlier
positive-degree terms. In \(\Phi\) the replacement for \(x^iy^j\) is
\begin{equation}\label{eq:mean}
 \sum_{2h\le i,\,2s\le j}\binom{i}{2h}\binom{j}{2s}
 X^{i-2h}Y^{j-2s} A^h C^s .
\end{equation}

Since \(\Phi_{[2]}\) is stationary at \((U,W)\), the cubic part in \(A,C\) of \(\Psi\) is \(\Phi_{[3]}(U,W,A,C)\). Its coefficients at \(A^3,A^2C\)
from \eqref{eq:mean} are
\[
 \tfrac1{16}+\tfrac{t^2}{24}-f_6,\qquad
 \frac{120f_5-13t}{48t}.
\]
The other two follow by exchanging \(A,C\), \(f,g\) and \(t,u\). For
example the contributions to \(A^2C\) are \(-1/8\) from \(v_{23}\),
\(5(f_5-t/12)/(2t)\) from \(v_{50}\) and \(1/16\) from \(v_{42}\).
For the cubic to vanish we must therefore take
\[
 f_5=13t/120,\qquad f_6=1/16+t^2/24,\qquad
 g_5=13u/120,\qquad g_6=1/16+u^2/24 .
\]

It suffices to compute \emph{one} mixed coefficient at the next order.
The corrections of degree two in \(A,C\) are \(X_2=\partial_Y\Phi_{[3]}\)
and \(Y_2=\partial_X\Phi_{[3]}\) at \((U,W,A,C)\). Using \eqref{eq:mean} gives
\[
 X_2=-tA^2/24+uAC/4-uC^2/8,\qquad
 Y_2=-tA^2/8+tAC/4-uC^2/24.
\]
The part of \(\Psi\) of degree four in \(A,C\) is \(\Phi_{[4]}(U,W,A,C)+X_2Y_2\).
The center correction contributes \(-X_2Y_2\) in \(\Phi_{[2]}\) and
\(2X_2Y_2\) in \(\Phi_{[3]}\). For \(\Phi_{[4]}\) the contributions to
\(A^2C^2\), in rows \(h=0,1,2\) and columns \(s=0,1,2\) of \eqref{eq:mean},
are
\[
\begin{pmatrix}
 -1/64&1/8&-5/32\\
 1/8&-9/16&37/96\\
 -5/32&37/96&-185/576
\end{pmatrix}.
\]
Indeed the required indices are \(i=2h+2-s,\ j=2s+2-h\), so no
coefficient of either graph beyond degree six enters. The sum is
\(-55/288\). Adding \(23/288\) from \(X_2Y_2\) gives
\[
                         [A^2C^2]\Psi=-1/9 .
\]
Thus the order cannot exceed seven. For equality take \(t=u=1\) and
the degree-six polynomials just obtained. All the graph pairs above are realized
by Section~\ref{sub:realization}. Iteration multiplies the leading
nonzero displacement of a map tangent to the identity by the number
of iterates. This proves the last assertion.
\end{proof}

In the plane, the differentiability orders \(N_*(2,q)+1\) supplied by
Theorem~\ref{thm:uniform} are unbounded in \(q\) by
Callis~\cite[Theorem~1]{Callis}. For \(q=4\), this bound is at least eight by
Proposition~\ref{prop:double}, whereas four derivatives suffice for nullity by
Glutsyuk and Kudryashov~\cite[Theorem~2]{GK}.

\begin{question}[Uniform finite regularity]\label{q:uniform-reg}
For each \(d\ge2\), does there exist an integer \(k=k(d)\ge2\) such that, for
every bounded domain \(\Omega\subset\mathbb R^d\) with \(C^k\) boundary, the
set of regular periodic states on the collision section has Liouville measure
zero?
\end{question}

\subsection{Near returns and tubes around exact returns}\label{sub:estimates}

Write \(N=N_*(d,q)\). On any compact subset of the regular domain of
\(B^q\) the measure of points with return distance at most \(\epsilon\) is
\[
O\big(\epsilon^{1/N}\big)
  \qquad(\epsilon\downarrow0).
\]
Here use any smooth Riemannian distance on the section. The implicit constant can depend on the
table, the iterate and the compact subset. Near each fixed point a component of the coordinate
difference has some pure directional derivative of order \(k\le N\) bounded away from zero,
by choosing a nonzero value of its homogeneous derivative polynomial and shrinking the chart.
Take finitely many such boxes covering the fixed points in the compact set. Off them the return
distance is bounded below.

On an interval in this direction let the component have magnitude at most
\(C\epsilon\) on a set of length \(l>0\). Choose \(k+1\) points in that set with pairwise
separations at least \(h=l/(2k+2)\), excluding intervals of length \(2h\) successively.
The divided difference formula gives an absolute \(k\)-th derivative bounded
at some intermediate point by \(k!(k+1)C\epsilon/h^k\). Hence \(l=O(\epsilon^{1/k})\).
Integration proves the estimate. It is local away from grazing.

The tube around the exact fixed set satisfies a different estimate.
For \(E=\operatorname{Fix}(B^q)\cap C\), with \(C\) compact in the regular
domain, one has
\begin{equation}\label{eq:tube}
      \operatorname{vol}\{x:\operatorname{dist}(x,E)<\epsilon\}
                         =O(\epsilon).
\end{equation}
In particular \(E\) has finite \((2d-3)\)-dimensional Hausdorff measure.
For related local measure estimates for smooth zero sets see
\cite{BBH}. Here a grid argument also works at the finite regularity of
Theorem~\ref{thm:uniform}.

Near each zero choose a component \(g\) of the displacement with a
nonzero \(k\)-th directional derivative. Take a basis sufficiently close,
vector by vector, to that direction, so every mixed derivative of order
\(k\) in this basis is nonzero throughout a small closed coordinate box.
This is possible by continuity of the symmetric \(k\)-linear derivative.
Subdivide the box into \(l^n\) closed boxes, \(n=2d-2\).
Only \(O(l^{n-1})\) meet \(g=0\). Indeed, each coordinate grid line has
at most \(k\) zeros by Rolle's theorem. Hence the boxes with a zero on
an edge satisfy the bound. In any remaining box all vertex values have
the same strict sign. If the box contains a zero, some first partial
derivative vanishes somewhere in it, since otherwise coordinatewise
monotonicity puts both extrema at vertices. Apply induction to these
\(n\) partial derivatives, with \(k\) decreased by one. At order zero
the function is nowhere zero.

Taking \(l\) comparable to \(1/\epsilon\) and enlarging the selected
boxes by distance \(\epsilon\) gives \eqref{eq:tube} by a finite cover.
The same covers give the Hausdorff measure bound. The exponent one is
sharp by the ball example. In contrast, for the square above all points
in a disk of radius \(c\epsilon^{1/3}\) about the orbit, for sufficiently
small fixed \(c>0\), have return distance at most \(\epsilon\). Thus
an \(O(\epsilon)\) estimate for approximate returns would fail even at least period four. For the
two-bounce example of Proposition~\ref{prop:double} the same disk
argument gives a lower bound of order \(\epsilon^{2/7}\) for the fourth iterate.

\clearpage
\paragraph{Computational checks.}
The proofs above are analytic and algebraic. The accompanying scripts
test finite examples of sheet permutations, polynomial identities, local
reflections and truncated jets. In particular the square example is
checked by iterating in chord coordinates and by testing closure in the polygon
equations. Direct reflection through degree seven checks planar examples from
Proposition~\ref{prop:double} independently of perimeter elimination.
The tests neither certify the field arguments nor run the general decision procedure.

\paragraph{Formal verification (\(d\ge 2\), \(N=N_*\)).}
In Lean~4, \texttt{Ivrii.Formal.Uniform.all\_spec} proves zero optical action
for full transverse formal identities on oriented lines with a final isometry
(Theorem~\ref{thm:formal}), the dynamical theorem (Theorem~\ref{thm:periodic})
and the uniform finite-order theorem without additional hypotheses,
establishing the cubic norm and quartic sign tests, algebraic transfer, both
quadric power-norm assertions, nonalgebraic transfer and freeness at
nonalgebraic ends of reduced paths.
For bounded smooth Euclidean domains in every dimension \(d \ge 2\), each
positive collision iterate \(q\) has finite-order nondegeneracy at every
regular fixed point, with a computable least positive uniform bound \(N(d,q)\)
that also gives detection and fixed-set nullity on the section for
\(C^{N(d,q)+1}\) boundaries.

Lean proves nullity, countable smooth hypersurface covers and sharp Hausdorff
dimension bounds \(2d-3\) and \(2d-2\) for the regular periodic set on the
cosine-weighted collision section and its unit-speed suspension in interior
phase space with induced surface measure, respectively, and proves phase-space
nullity of grazing and finite-time collision accumulation in both time
directions.
Identification with a separately defined continuous-time flow, comparison with
other Liouville normalizations and the spectral deduction of the two-term Weyl
law are outside these results.

A scan of 1,608~project source files found no \texttt{sorry}, custom axioms or
\texttt{native\_decide}, and the logs record two Lean replays of 1,422~modules
each and a successful Rust \texttt{nanoda\_bin} check of 107,591 declarations
exported from 13~roots whose only axioms are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, Lean~4 formalization, and manuscript drafting.

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}

\bibitem{BBH}
T. Beck, S. Becker-Kahn and B. Hanin,
\href{https://doi.org/10.1007/s00526-018-1406-y}{\emph{Nodal sets of smooth functions with finite vanishing order and \(p\)-sweepouts}},
Calc. Var. Partial Differential Equations \textbf{57} (2018), no.~5, Paper No.~140.

\bibitem{Callis}
K.~G. Callis,
\emph{Absolutely periodic billiard orbits of arbitrarily high order},
\href{https://arxiv.org/abs/2209.11721}{arXiv:2209.11721} (2022).

\bibitem{Fierobe}
C. Fierobe,
\href{https://arxiv.org/abs/2107.01888}{\emph{Projective and complex billiards, periodic orbits and Pfaffian systems}},
Ph.D. thesis, \'Ecole Normale Sup\'erieure de Lyon, 2021.

\bibitem{GlutsyukFour}
A. Glutsyuk,
\href{https://doi.org/10.1007/s12220-016-9679-x}{\emph{On 4-reflective complex analytic planar billiards}},
J. Geom. Anal. \textbf{27} (2017), no.~1, 183--238.
\href{https://arxiv.org/abs/1405.5990}{arXiv:1405.5990} (2014).

\bibitem{Commute}
A. Glutsyuk,
\href{https://doi.org/10.2140/pjm.2020.305.577}{\emph{On commuting billiards in higher-dimensional spaces of constant curvature}},
Pacific J. Math. \textbf{305} (2020), no.~2, 577--595.

\bibitem{GlutsyukIntegral}
A. Glutsyuk,
\href{https://doi.org/10.4171/JEMS/1027}{\emph{On polynomially integrable Birkhoff billiards on surfaces of constant curvature}},
J. Eur. Math. Soc. \textbf{23} (2021), no.~3, 995--1049.

\bibitem{GK}
A. Glutsyuk and Y. Kudryashov,
\href{https://doi.org/10.3934/jmd.2012.6.287}{\emph{No planar billiard possesses an open set of quadrilateral trajectories}},
J. Mod. Dyn. \textbf{6} (2012), no.~3, 287--326.

\bibitem{Ivrii}
V.~Ya. Ivrii,
\href{https://doi.org/10.1007/BF01086550}{\emph{Second term of the spectral asymptotic expansion of the Laplace--Beltrami operator on manifolds with boundary}},
Funct. Anal. Appl. \textbf{14} (1980), no.~2, 98--106.

\bibitem{Jandhyala}
V. Jandhyala,
\href{https://doi.org/10.5281/zenodo.25166118}{\emph{No five-reflective complex analytic planar billiards, and Ivrii's conjecture for period five}},
preprint, 2026.

\bibitem{JZ}
X. Jin and P. Zhang,
\href{https://doi.org/10.1088/1361-6544/ac7701}{\emph{Birkhoff normal form and twist coefficients of periodic orbits of billiards}},
Nonlinearity \textbf{35} (2022), no.~8, 3907--3943.

\bibitem{MZ}
S. Merenkov and V. Zharnitsky,
\href{https://doi.org/10.1088/0951-7715/25/7/1947}{\emph{Hausdorff dimension of three-period orbits in Birkhoff billiards}},
Nonlinearity \textbf{25} (2012), no.~7, 1947--1954.

\bibitem{Rychlik}
M.~R. Rychlik,
\href{https://doi.org/10.4310/jdg/1214443290}{\emph{Periodic points of the billiard ball map in a convex domain}},
J. Differential Geom. \textbf{30} (1989), no.~1, 191--205.

\bibitem{SV}
Yu. Safarov and D. Vassiliev,
\href{https://doi.org/10.1090/mmono/155}{\emph{The Asymptotic Distribution of Eigenvalues of Partial Differential Operators}},
Translations of Mathematical Monographs, vol.~155,
Amer. Math. Soc., Providence, RI, 1997.

\bibitem{Shmalo}
Y. Shmalo,
\href{https://doi.org/10.5281/zenodo.25157693}{\emph{Periodic billiard polygons on rational disk images and Schottky doubles}},
preprint, 2026.

\bibitem{Vorobets}
Ya.~B. Vorobets,
\href{https://doi.org/10.1007/BF02110371}{\emph{On the measure of the set of periodic points of the billiard}},
Math. Notes \textbf{55} (1994), no.~5, 455--460.

\bibitem{Weinreich}
M. Weinreich,
\href{https://doi.org/10.1016/j.aim.2025.110674}{\emph{Algebraic billiards in the Fermat hyperbola}},
Adv. Math. \textbf{483} (2025), Paper No.~110674.

\bibitem{Wojtkowski}
M.~P. Wojtkowski,
\href{https://doi.org/10.4310/jdg/1214455290}{\emph{Two applications of Jacobi fields to the billiard ball problem}},
J. Differential Geom. \textbf{40} (1994), no.~1, 155--164.

\end{thebibliography}
\end{document}